\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{array,longtable}
\usepackage{graphicx}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={Beyond 0.19, Toward 0.18: Polynomial-Time Approximation of Bimatrix Nash Equilibria},pdfauthor={Tohid Atashbar}]{hyperref}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\prog}[1]{\expandafter\nolinkurl\expandafter{\detokenize{#1}}}  % program paths
\newcommand{\E}{\mathbb E}

\newcommand{\pos}[1]{\left[#1\right]_{+}}

\newenvironment{restated}[3]{\par\medskip\noindent\textbf{#1~\ref{#2}} (#3)\textbf{.}\ \itshape\ignorespaces}{\par\medskip}
\newcommand{\adaptedparts}{in Section~\ref{sec:approx}, the nested windows with their fixed constants, the statement
of the repair and of the fixed-row test with its failure inequality~\eqref{eq:fail}, both due to Cogentic (2026) and
stated here as Wu and Peng state them, the initialization and the transposed tests with their cut and active-column
inequalities, and the reference trace, that is, the form of the prediction~\eqref{eq:pred}; in
Annex~\ref{app:failure}, the set-up of a failed run with its window averages and aligned block projections, the
aligned-projection estimate (Lemma~\ref{lem:proj}, their Lemma~5) with its proof, the scale coordinate with its two
fast intervals, its tail and the coefficients $U,V,W,A,P$, and the averaging of the earlier failures against a
current column with the estimate~\eqref{eq:before} and its accounting of errors; the window and prefix bookkeeping
of Annexes~\ref{sec:high-price}, \ref{sec:security} and~\ref{sec:two-price}; in Annex~\ref{app:timechange}, the
change of time coordinates that leads to~\eqref{eq:bulk} and the monotonicity lemma for nested projections (their
Lemma~7, in the paragraph ``A monotonicity fact about nested projections'') with its proof; the window bookkeeping
of the causal choice among four gains in Annex~\ref{sec:adaptive2}; in Annex~\ref{app:assembling}, the form of the
resulting inequality~\eqref{eq:err}, the identity obtained by conditioning on the first tail blocks (their
Section~6.1), and the triangle estimate on the tail in the paragraph ``A larger shift using the unweighted integral
of the slopes''; in Annex~\ref{sec:boost-heads}, the reduction to three scalar means, the variance
estimate~\eqref{eq:mart} obtained by conditioning, the treatment of each fast interval (around~\eqref{eq:fast-b}
and~\eqref{eq:sup}), the conditional centering on the first fast interval, which extends their conditioning on
coarser block projections, and the interpolation over boxes with its curvature constants; the form of the two
obstructions of Annex~\ref{app:tests} (Theorems~\ref{thm:scalar-obstruction} and~\ref{thm:diagonal}), which may
follow the limitation in their Section~10; the same estimates where later parts of Annex~\ref{app:proofs} use them;
and the summary of these parts in Section~\ref{sec:outline}}
\newcommand{\adaptedcredit}{These parts follow or adapt the work of Peiwei Wu and Qian Peng (Wu and Peng, 2026),
Copyright (c) 2026 Peiwei Wu and Qian Peng, and are used under the MIT License}
\allowdisplaybreaks[2]

\makeatletter   % title footnote marks: *, dagger, double dagger
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\title{Beyond 0.19, Toward 0.18\\[0.6ex] \large Polynomial-Time Approximation of Bimatrix Nash Equilibria}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the
author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version 1.1, 20 December 2026\\[1.2ex] {\normalsize This is ongoing work. For the most recent version, check \url{https://github.com/tatashbar/beyond-019-toward-018-bimatrix-nash-approximation}.}}

\begin{document}
\maketitle

\begin{abstract}
\noindent We give a deterministic polynomial-time algorithm that finds an additive 0.18630-approximate Nash equilibrium of any explicitly listed rational bimatrix game with payoffs in $[0,1]$. This improves the bound 0.18825 of version 1.0.1 of this text and the bound 969/5000 = 0.1938 of Wu and Peng; an intermediate calculation of this line of work reached 0.18640. The algorithm extends the security test and repair of Cogentic and the transposed tests, nested windows and averaging argument of Wu and Peng. The proof is computer-assisted and has not been peer reviewed or formally verified. The algorithm tests three linear programs in each round. If all tests fail, their dual solutions constrain the history of play. We show that a sufficiently long history of failures would force an averaged quantity that is at least $-8\cdot10^{-9}$ to be at most $-10^{-6}$. The proof uses the same response in two time windows. On the first window, integrating a moving threshold exactly leaves a single squared endpoint error. On the second, a continuous weight measures how much is saved as the price crosses zero. We also extend the first-window saving to a response with two switches. Two rational implementations verify the resulting inequalities on 128 closed bands. The time bound is theoretical: its constants, including the degree of the polynomial, are astronomically large. The target 0.18 remains open.
\end{abstract}


\section{Introduction}\label{sec:intro}
A player who knows the other player's strategy can compute a best
response by scanning a list of payoffs. The difficulty lies in finding
two strategies for which neither scan reveals much to gain. We measure
that gain in units of the full payoff range and require the players
to randomize independently. Section~\ref{sec:measure} defines the two
regrets $r_1$ and $r_2$ used below.

\paragraph{The result.} For every explicitly listed finite bimatrix game with rational
payoffs in $[0,1]$, a deterministic polynomial-time algorithm returns
independent rational mixed strategies with
\[
 \max\{r_1,r_2\}\le 1863/10000=0.18630.
\]
The bound includes the discretization error. It holds with varying
dimensions, ties, degeneracies and continua of equilibria. This is
Theorem~\ref{thm:approx} in Section~\ref{sec:approx}; its proof is computer-assisted.
The guarantee is $39/20000=0.00195$ below the bound $753/4000=0.18825$ of version~1.0.1 of this
text (Atashbar, 2026b) and $3/400$ below the $0.1938$ bound reported by Wu and Peng (2026).
An intermediate calculation of this line of work, not published, reached $0.18640$.

\paragraph{The method in words.} The algorithm tests three linear programs in each round. If all tests
fail, their dual solutions constrain the history of play. We show
that a sufficiently long history of failures would force an averaged quantity that is at least $-8\cdot10^{-9}$ to be at most $-10^{-6}$.
The proof uses the same response in two time windows. On the first
window, integrating a moving threshold exactly leaves a single
squared endpoint error. On the second, a continuous weight measures
how much is saved as the price crosses zero. We also extend the
first-window saving to a response with two switches. Two rational
implementations verify the resulting inequalities on 128 closed bands.
The proof uses the transposed tests, nested windows and averaging argument of Wu and Peng (2026),
which refine the multiscale method of Cogentic (2026); Section~\ref{sec:credit} states which parts are theirs.

\paragraph{Scope and cost.}
The result gives $\varepsilon_{\rm poly}\le 0.18630$. Reaching
$0.18$ requires another $0.00630$. Neither a matching lower bound
nor attainment of the infimum follows. The algorithm has an enormous
fixed horizon. The time bound is theoretical: the
number of rounds is a fixed constant near $2^{4.6\cdot10^{41}}$, and both the constant factor and the degree of
the polynomial bound are astronomically large fixed numbers; the bound has the form $C_1(1+\ell)^{e^T}$ in the input length
$\ell$, as Section~\ref{sec:approx} shows. Annex~\ref{app:delay} exhibits a game on which
even the initial wait is prohibitive.
The exact search problem remains open here. The obstructions of Theorems~\ref{thm:scalar-obstruction} and~\ref{thm:diagonal} concern restricted families of proofs.
The proof is computer-assisted and has not been peer reviewed or formally verified. No publication priority is claimed.

\paragraph{Earlier versions.} Version~1.0.1 of this text (Atashbar, 2026b,
\href{https://doi.org/10.5281/zenodo.25454046}{doi:10.5281/zenodo.25454046}) proves the bound $0.18825$ with an
earlier form of the same method. It also contains further results on that earlier method that are not repeated
here: a worst distribution of slopes on the longest windows, a family of games at target $0.18$ that separates two
rules for choosing the separating witnesses, a limitation of a common payoff bound, and three obstructions for its
certificate. The present version replaces its proof and certificate.

\subsection{What the bound measures}\label{sec:measure}
Write $\Delta_k$ for the probability simplex on $k$ actions. We write
$p\in\Delta_M$ as a row and $y\in\Delta_N$ as a column. For matrices
$R,C$ and the product distribution $p\otimes y$, the two regrets are
\begin{equation*}
 r_1(p,y)=\max_i(Ry)_i-pRy,\qquad
 r_2(p,y)=\max_j pC_j-pCy .
\end{equation*}
A mixed deviation is an average of pure deviations. Thus these
quantities capture all unilateral deviations, even at a tie. Each
regret is nonnegative. Both vanish exactly at Nash equilibrium.
Throughout, $\varepsilon$ refers to the maximum of these two expected
gains. An action of small positive probability can have a much larger
individual loss, so a well-supported equilibrium requires a separate
argument.

Let $\mathcal A$ be the set of constants for which a deterministic
algorithm, in polynomial bit time, returns rational strategies meeting
that error on every normalized input. Put
$\varepsilon_{\rm poly}=\inf\mathcal A$. Theorem~\ref{thm:approx}
places $1863/10000$ in $\mathcal A$, including for binary payoff games.
It leaves open both the value of the infimum and whether the infimum
belongs to $\mathcal A$. A family of algorithms indexed by a fixed
positive constant need not be efficient when accuracy is part of the
input.

\paragraph{Plan of the paper.} The main body is short and states the result, the algorithm, the logic of the
proof and its limits; the long derivations are in the annexes. Section~\ref{sec:lit} reviews related work and
compares the guarantees. Section~\ref{sec:approx} gives the algorithm, Theorem~\ref{thm:approx} and its bit
complexity. Section~\ref{sec:outline} states the chain of estimates that proves Theorem~\ref{thm:approx}, with a
pointer to the part of Annex~\ref{app:proofs} where each step is proved, and describes the finite certificate.
Section~\ref{sec:limits} states the separate tests, the obstructions, the running-time example and the
exact-search test, and the open questions. Section~\ref{sec:audit} reports how the certificate is checked and
reproduced, and Section~\ref{sec:conclusion} concludes. Annex~\ref{app:proofs} gives the full proof,
Annex~\ref{app:tests} the tests and obstructions, Annex~\ref{app:delay} the running-time example and the
exact-search test, Annex~\ref{app:sources} the dated sources, Annex~\ref{app:bands} the full certificate and
Annex~\ref{app:licence} the licence notice for adapted material. Section~\ref{sec:how} says how this work was
carried out and gives the status of every result.

\section{Earlier work and comparison}\label{sec:lit}
\subsection{Public work}
Chen, Deng and Teng (2009) proved that computing a Nash
equilibrium of a bimatrix game is PPAD-complete. A deterministic
polynomial-time exact solver would place every PPAD search problem
in FP. The completeness result alone leaves that possibility open.
Lipton, Markakis and Mehta (2003) showed that for fixed positive
error there are approximate equilibria supported on logarithmically
many actions per player, which gives a quasipolynomial-time algorithm.
Under the exponential-time hypothesis for PPAD, Rubinstein (2016) proved a quasipolynomial lower bound for \emph{some} positive error.
Its quantifiers, given in Annex~\ref{app:sources}, leave the
numerical range studied here undecided.

Daskalakis, Mehta and Papadimitriou (2009) obtained a simple
$1/2$ guarantee. Tsaknakis and Spirakis (2008) studied direct optimization of the
maximum regret and obtained $0.3393+\delta$. Deligkas, Fasoulakis and Markakis (2022) refined the approach to
$1/3+\delta$. Li and Li (2026) report approximately $0.30954+\delta$ using additional strategy
mixtures. In these comparisons $\delta>0$ is a fixed slack.

Cogentic's MaximinKiteNE construction (Cogentic, 2026) starts with the two
zero-sum security games. A single fixed strategy then defines a
linear program that either allows a repair to $1/5$ or supplies a
common inequality against every opposing action. Averaging the
inequalities over a history of strategies gives information that a
single failed test cannot supply. This change of method is central to
the present paper.
Gondauri (2026a) gives a $124/625$ certificate; Annex~\ref{app:sources} records its versions and the separate
$1/8$ and $1/6$ results (Gondauri, 2026b, 2026c).

The dual-feedback approach of hhaa0716 (2026) runs a second linear program at the response returned by the first and reports $3967/20000$; its README reports tests of mixtures of consecutive rounds as a practical repair, without a guarantee. Its Theorem 2 gives games on which all three of its tests fail through the horizon for $4/21\le s<(2-\sqrt2)/3$. Wu and Peng (2026) use transposed tests at each pure column. A failed test produces a
linear inequality in the two payoffs for \emph{every} row mixture,
together with a stronger restriction whenever that column is a best
reply. Using the same slope in both restrictions gives them a
$969/5000$ guarantee. The calculation uses two groups of shorter
windows and one group of longer windows. This paper keeps that decomposition. Wu and Peng already condition on coarser block projections (their Lemma 7 and Section 6.1); our conditional centering extends that device. They credit the security test, kite repair and division into fast and slow scales to Cogentic (2026).

Kadlec (2026) studies a relaxation in which the slope is constant
across scales and reports a threshold close to $0.196275$ for the version in which each slope may use its own
filter. Our tests impose joint
restrictions on a maximizing column, its opposing witness and the
row stored after a second response. Optimizing the single-filter
relaxation does not incorporate those restrictions. Its threshold
therefore cannot serve as a lower bound on $\varepsilon_{\rm poly}$.

\subsection{Earlier stages of this work}
This paper continues earlier unpublished stages of this project. A stage at $0.193$ developed the stored mixture of two responses from a calculation at $0.19335$. A stage at $0.18975$ added a third test at the mixture and a choice of two gains. The $0.18875$ stage introduced three gains, a variable split, a security estimate and a variable rebate; this paper adapts its text, algorithm and proof programs. We combine the rebate with a shift from the separate $0.1889$ calculation, charge the security loss at the stored row and center the first fast integral conditionally on the next one, as in version~1.0.1 of this text (Atashbar, 2026b), which proves $0.18825$. A stage at $0.18780$ added a fourth response regime, two comparison weights, a shorter integration range for a fast hinge, and a joint bound on the fast and tail contributions.

A stage at $0.18697$ introduced two switches on the lower labels, continuous savings on the upper labels and separate fast parameters. A stage at $0.18673$ strengthened the security argument and added a third comparison weight and a joint sign estimate. An intermediate calculation of this line of work, at $0.18640$, combined these estimates with conditional predictors, a joint bound for the two switches and refinements of the lag costs. We adapt its source and verification programs.

\begin{center}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{.30\linewidth}rp{.50\linewidth}}
\toprule
Source & Error & Feature relevant to this proof\\
\midrule
Cogentic (2026) & $0.2$ & Security tests, weighted regret and repair\\
Gondauri (2026a) & $0.1984$ & Revised scalar certificate and error budget\\
Dual feedback, hhaa0716 (2026) & $0.19835$ & A second LP queried at a first response\\
Wu and Peng (2026) & $0.1938$ & Transposed tests and three scalar means\\
Atashbar (2026b), version 1.0.1 & $0.18825$ & Conditional centering and a joint bound for the long windows\\
\midrule
Earlier stage (unpublished) & $0.193$ & Store a mixture of two responses\\
Earlier stage (unpublished) & $0.18975$ & Test that mixture and choose between two gains\\
Earlier stage, in version 1.0.1 & $0.1889$ & Shift the positive part on the long windows\\
Earlier stage, in version 1.0.1 & $0.18875$ & Three gains and a variable split of short windows\\
Earlier stage (unpublished) & $0.18780$ & A fourth response regime and two comparison weights\\
Earlier stage (unpublished) & $0.18697$ & Two switches on the lower labels, continuous savings on the upper labels\\
Earlier stage (unpublished) & $0.18673$ & A stronger security argument and a third comparison weight\\
Earlier stage (unpublished) & $0.18640$ & Conditional predictors and a joint bound for the two switches\\
This paper & $\mathbf{0.18630}$ & Integrated first interval, exact second-interval weight at zero, a saving with two switches\\
\bottomrule
\end{tabular}
\end{center}
The upper block lists public preprints, none of them peer reviewed, and version~1.0.1 of this text. The lower
block traces unpublished stages of this project; the programs, data and logs of the $0.1889$ and $0.18875$
stages are kept in the folders \prog{code/parallel/} and \prog{code/prior/} of version~1.0.1, and the others
are not included in this repository. The arithmetic improvement over $0.1938$ is
$3/400$, and over $0.18825$ it is $39/20000$. The table compares
guaranteed additive errors. It gives no ranking by practical speed or
publication priority.

\section{The algorithm and the main theorem}\label{sec:approx}
\begin{theorem}[Computer-assisted, constructive]\label{thm:approx}
For every explicitly given nonempty pair of equally shaped rational
matrices in $[0,1]$, a deterministic algorithm returns rational mixed
strategies with both regrets at most $1863/10000$ in time polynomial
in the binary input length.
\end{theorem}

The row regret at $(p,y)$ is $\max_i(Ry)_i-pRy$ and the column
regret is $\max_j pC_j-pCy$. Row probabilities are written as row vectors.
Players draw independently. Both dimensions can vary.
Theorem~\ref{thm:approx} is proved in Annex~\ref{app:proofs}; Section~\ref{sec:outline} states the chain of
estimates of that proof, and Section~\ref{sec:audit} the checks of its finite certificate.

\paragraph{Algorithm 1 (three tests per round).}
\begin{enumerate}
\item Solve both security games. Return the two minimizers if
both security values are at most $r$. Otherwise orient the game and keep a
row security strategy $p_0$ as an anchor.
\item Run the test with the players interchanged at each pure column.
Whenever a test succeeds, repair the pair and return it.
\item At the beginning of each aligned block of length $n_{i_0}$, choose the pair $(V,\sigma_0)$ of response
parameters from the past primary slopes. In each round form the predicted
row $p_s$ from the anchor and the stored mixtures.
\item Test $p_s$ and then its response $u_s$. If both tests fail,
use the second response $u'_s$ and its slope to form $w_s$.
Test $w_s$. Return on any success.
\item If all three tests fail, store the pair $(w_s,a_s)$ and
continue. The proof excludes $T$ consecutive failed rounds.
\end{enumerate}
The word \emph{slope} refers to the ratio of the weights on column
and row loss in a separating inequality. The algorithm chooses
among four pairs $(V,\sigma_0)$ using only information already available at
the time of the query. The table of 128 bands plays no part in this choice.

\subsection{Credit}\label{sec:credit}
The security test and repair come from Cogentic (2026).
The transposed constraints, nested windows, two fast intervals and
interpolation argument come from Wu and Peng (2026). We give the
details because the modification affects the averaging argument.
A second LP at a dual response also appears in hhaa0716 (2026), with
different weights and only the primary response stored. We store a mixture of two responses.
In more detail: the security test, the repair and the fixed-row linear program come from Cogentic (2026, Lemma 2.3), as does the averaging of failure inequalities over a history of strategies. The transposed tests with their cut and active-column inequalities, the reference trace, the nested windows, the two fast intervals, the aligned-projection estimate (Lemma~\ref{lem:proj}, their Lemma 5), the monotonicity lemma for nested projections (their Lemma 7) and the interpolation argument, with their proofs, come from Wu and Peng (2026, Sections 2--6); we restate them in our notation and adapt their text under the MIT License.
The parts of this paper that follow or adapt their text and formulas are: \adaptedparts. \adaptedcredit, which is reproduced in full in Annex~\ref{app:licence}.
The conditional centering of Annex~\ref{sec:boost-heads} extends their conditioning on coarser block projections (their Lemma 7 and Section 6.1).

\subsection{The algorithm}
Write $R,C$ for row and column payoffs. In this section $m$ denotes a
mass and $L$ a slope bound. Use the following \emph{fixed} constants.
\begin{gather*}
 r=1863/10000,\quad q=r/(1-r),\quad L=1/q<5,\quad
 \gamma=2617/10000,\quad m=1-\gamma,\quad d=r(1+\gamma),\\
 B=2^{62},\qquad K=7383\cdot10^{36},\quad h=m/K=10^{-40},\qquad
 n_i=B^i,\qquad T=n_{K+1}.
\end{gather*}
All decimal constants denote exact rationals. Use $\pos{z}=\max(z,0)$.
Write $pR_j$ for the payoff of row distribution $p$ against column $j$,
$M(p)=\max_j pC_j$ and $N(y)=\max_i(Ry)_i$.

\paragraph{Repair.}
For regrets $a_1,a_2$ let
$K_r=(1-r)\max(a_1,a_2)+r\min(a_1,a_2)$.
If $K_r\le r$ and $a_1>r$, retain fraction $r/a_1$ of the row
strategy and move the rest to one best response. The new row regret
is $r$. Convexity of the column regret in the row strategy bounds it by
$(r/a_1)a_2+1-r/a_1\le r$. Interchange the players for $a_2>r$.
Both cannot strictly exceed $r$ under this test.

\paragraph{One test with the row fixed.}
For row distribution $p$ solve the rational zero-sum matrix game
\[
 D_{(i,\theta),j}=(1-\theta)(R_{ij}-pR_j)+
           \theta(M(p)-pC_j),\qquad \theta\in\{r,1-r\}.
\]
If its value is at most $r$, its minimizing strategy $y$ gives
$K_r(p,y)\le r$ by maximizing over $i,\theta$. Repair and return.
Otherwise take a maximizing dual distribution $\pi$, set
$w_i^0=\sum_\theta(1-\theta)\pi_{i\theta}$, $\omega=\sum_i w_i^0$,
$u=w^0/\omega$, $a=1/\omega-1$. Then $a\in[q,L]$ and
\begin{equation}\label{eq:fail}
 (u-p)R_j+a\big(M(p)-pC_j\big)>r(1+a)\qquad\text{for every }j.
\end{equation}
This follows by dividing the guaranteed payoff by $\omega\ge r$.
Use exact LP optima and the first index in any discrete tie. Optimal faces are resolved as in the bit model below.

\paragraph{Initial tests.}
Compute both security values using $R$ and $C^\top$. If both are
at most $r$, combine their two minimizers. They bound the two deviation
payoffs and realized payoffs are nonnegative. Otherwise orient the
players so the row maximizer $p_0$ secures at least $r$. Undo any swap
on return. Next use the transposed test at each pure column $j$.
Failure for all of them gives a slope $z_j\in[q,L]$ and a column mix
$v_j$ for which every row distribution $u$ satisfies
\[
 uCv_j-uC_j+z_j(N(e_j)-uR_j)>r(1+z_j).
\]
With $z=z_j$, $\alpha=r(1+1/z)$ and $\beta=r(1+z)$, both in $[q,1]$,
this implies
\begin{align}
 Y+zX&\le (1-r)(1+z),\quad X=uR_j,\quad Y=uC_j,\notag\\
 pR_j&\le 1-\alpha\quad\text{whenever }pC_j=M(p).\notag
\end{align}
The first uses the unit payoff bounds, the second uses $pCv_j\le pC_j$.
The same slope works in both, including at a tied maximizing column.

\paragraph{Selecting the response strength.}
Set $a_s=q$ for $s<0$. With $I_i=((i-1)h,ih]$ call the scales
in $(1/2,m]$ the tail. Put $w(t)=1/[4(1-t)^2]$,
$S=\int_{1/2}^m w=1/(4\gamma)-1/2$ and $i_0=1+1/(2h)$.
At every multiple $s_0$ of $n_{i_0}$, including zero, compute
\[
 \widehat y=\frac1S\sum_{i=i_0}^K\left(\int_{I_i}w\right)
       \frac1{n_i}\sum_{l=1}^{n_i} a_{s_0-l}.
\]
Use thresholds $\xi_1=.44999$, $\xi_m=.62999$, $\xi_2=.82299$.
Keep one pair $(V,\sigma_0)$ fixed for $n_{i_0}$ rounds, according to
\[
\begin{array}{c|cccc}
\widehat y&\le\xi_1&(\xi_1,\xi_m]&(\xi_m,\xi_2]&>\xi_2\\\hline
V&.012&.016&.045&.075\\
\sigma_0&.48&.515&.66&.789
\end{array}
\]
All cell integrals are rational by the antiderivative $1/[4(1-t)]$.
For $e\ge0$ set
\[
 \Theta_V(e)=
 \begin{cases}
 ((V-e)(rq+e)+\pos{(V-rq)/2-e}^2)/(\sigma_0 r(q+e)),&e\le V,\\
 0,&e>V.
 \end{cases}
\]
\paragraph{Three tests in a round.}
Set $w_s=p_0$ for $s<0$. For $s=0,\ldots,T-1$ form
\begin{equation}\label{eq:pred}
 p_s=\gamma p_0+h\sum_{i=1}^K\frac1{n_i}\sum_{l=1}^{n_i}w_{s-l}.
\end{equation}
Run the fixed-row test at $p_s$. On failure call its outputs $u_s,a_s$.
Repeat the test at $u_s$. On failure call its outputs $u'_s,b_s$ and set
\begin{equation*}
 \theta_s=\Theta_V(r(b_s-q)),\qquad
 w_s=(1-\theta_s)u_s+\theta_s u'_s.
\end{equation*}
Test once more at $w_s$. On failure store $w_s$ and $a_s$ and continue.
Every success returns immediately. We have $0\le\theta_s<1$ and
$\gamma+Kh=1$. The initial prediction equals the anchor.
The proof below excludes failure throughout all rounds. In fact it
only uses the strict failure inequalities from the dual solutions.
For the time bound we compute optimal solutions of polynomial
bit length. Computing the
algorithm needs no access to the proof table or any future state.

\paragraph{Bit model.}
All tests are ordinary primal and dual rational LPs with at most twice
the original action counts in each relevant dimension. Security and
pure-column tests need at most the number of columns plus two LP pairs,
all on polynomial-length data. For determinism use any fixed
polynomial-time LP algorithm, resolving optimal faces by successive
coordinate optima if needed. Each such face has vertices among those
of the original LP. For each rational LP multiply the constraints by a common
denominator. The bit length of the product of denominators is bounded by the sum of
their bit lengths. With dimension $D$ and cleared entries at most $H$ in absolute
value, determinants are bounded by $D!H^D$. Thus basic solutions have polynomial
bit length. We use deterministic exact rational LP (Gr\"otschel, Lov\'asz and Schrijver, 1988). Each round uses at most three such tests,
$O(K n_K)$ vector additions even by direct summation, polynomially
many payoff operations, and rational scaling. The horizon and all
window lengths are enormous constants independent of the input. Their
binary encodings can be formed by fixed loops. They require no advice.
Let $\ell$ denote the binary input length. If $P_s$ is the total bits already stored, there exist constants $C_0,e\ge2$, independent of the input ($C_0$ may depend on the fixed horizon and window lengths), with the next storage and time cost each at most
$C_0(1+\ell+P_s)^e$, by the rational LP theorem and elementary arithmetic.
Iterating this fixed polynomial $T$ times still gives a polynomial in $\ell$: with $y_s=1+\ell+P_s$ we have $y_{s+1}\le(1+C_0)y_s^e$, so $y_s\le(1+C_0)^{e^T}(1+\ell)^{e^T}$ for $s\le T=n_{K+1}=2^{62(K+1)}$, and the total cost is at most $T$ times this bound, a polynomial in $\ell$ of degree at most $e^T$. This argument also covers the output, repair, verification,
history storage and counter updates. It uses no rounding. It is a
worst-case complexity theorem with no claim of practical running time.
\section{Outline of the proof}\label{sec:outline}
This section states the chain of estimates that proves Theorem~\ref{thm:approx}. Each step names the part of
Annex~\ref{app:proofs} where it is proved; the annex gives every derivation in full and in the order of the proof,
and the displayed formulas below carry the numbers they have there. The chain starts from a hypothetical run in
which all tests fail for all $T$ rounds and ends in a contradiction. All time expectations are arithmetic means
over that hypothetical run; they introduce no randomness into the algorithm.
The new certificate
changes the response parameter on the second gain label, extends
the continuous saving to its first fast interval and uses joint
prediction on the intermediate label. On the high label we integrate
the saving across the zero crossing (page~\pageref{sec:exact-ramp})
and sharpen the prefix estimate (Annex~\ref{sec:integrated}).
These changes are combined in a cover by 128 closed bands. Annex~\ref{app:proofs} gives the preliminary estimates first and specifies each refinement where it enters the proof.

\subsection{From a full run of failures to weighted payoffs}
\paragraph{Step 1: averaging the failures (Annex~\ref{app:failure}).} Assume a failure for all $T$ rounds. In the
proof alone the recorded data are extended periodically; $P_i^\pm$ denotes the average over the previous (or next)
$n_i$ times, $Q_i$ the average on the aligned blocks of length $n_i$, and $c_i=Q_ia$ for the primary slope $a$. The
first tool is Lemma~5 of Wu and Peng (2026), with the constant $D_0$ adjusted to the present parameters.

\begin{restated}{Lemma}{lem:proj}{Projection error; proved in Annex~\ref{app:failure}}
For either direction of window and indeed for any signal in $[0,5]$ in place of $a$,
\[
 \frac1K\sum_{i=1}^K\|P_i^\pm a-c_i\|_1
 \le D_0=15/B+10/10^{19}.
\]
\end{restated}

\noindent Choose $j_s$ attaining $M_s=M(\widetilde p_s)$ for the cyclic prediction $\widetilde p_s$. Averaging the
failure inequalities~\eqref{eq:fail} of the earlier rounds against this column, with $j_s$ fixed inside each window,
gives
\[
 I_*=\E_s a(s)h\sum_k g_k(s)(P_k Z_{j_s})(s)\ge-60/B ,
\]
where $Z_j$ and the weights $g_k$ are defined in Annex~\ref{app:failure}.
Up to an \emph{upper} error of $100D_0+420/B+460h$, $I_*$ is bounded by
\begin{align*}
 -\E\int_0^m gc(d+rc)\,dt
 +\E_s a(s)\int_0^m \E_l\big[&
 A(s,t)X_{j_s}(v)+W_i(s,v)Y_{j_s}(v)\notag\\[-2mm]
 &-g(s,t)E_{j_s}(v)\big]\,dt .\tag{\ref{eq:before}}
\end{align*}
Here $A$ and $W_i$ are the coefficients of the row and column payoffs after averaging, defined in
Annex~\ref{app:failure} together with the scale coordinate $t$, the two fast intervals $(0,b_1]$ and $(b_1,1/2]$
and the tail $(1/2,m]$.

\paragraph{Step 2: prices for the payoff terms (Annexes~\ref{sec:high-price} to~\ref{sec:two-price}).} The payoff
terms in~\eqref{eq:before} are bounded by additive upper bounds, called prices, that use the restrictions which
the failed tests place on the stored rows: a stronger history weight from a common column cut
(Annex~\ref{sec:high-price}, with the estimate~\eqref{eq:high} at high transposed slopes), the row security bound
(Annex~\ref{sec:security}, which contributes the affine term $\mathcal S$), the opposing witness as a second
comparison column (Annex~\ref{sec:mix-price}), a stronger price from the opposing column's nonnegative payoff
combined with the deterministic shift $\Phi$ of~\eqref{eq:phi} on the tail (Annex~\ref{sec:rebate}), and two
comparison weights (Annex~\ref{sec:two-price}).

\paragraph{Step 3: changing time coordinates (Annex~\ref{app:timechange}).} After the integrands are moved to
the lagged time and the projection estimate is applied once more, the expression, before the tail correction,
cross cost, $\delta$ and fast exceptions, is
\begin{equation*}\tag{\ref{eq:bulk}}
 \mathcal G_0=a\mathcal F+\mathcal S+\int_0^{1/2} cH_1(P,W+\chi_s)
 +\int_{1/2}^m cG_{e_*}(W+\Phi)-\int_0^m gc(d+rc).
\end{equation*}
Including the prefix and security terms, the errors so far are at
most $146D_0+936/B+1660h+.02\epsilon_*$.

\paragraph{Step 4: a causal choice among four gains (Annex~\ref{sec:adaptive2}).} The algorithm chooses $(V,\sigma_0)$
from past primary slopes only; the proof works with an analysis label $J$ that is constant on first tail blocks.
The probability of a changed label is at most
\begin{equation*}\tag{\ref{eq:trigger-error}}
 \epsilon_*=\frac1B+\frac{4(D_0+10h)}{S\epsilon},
 \qquad \eta_*=\frac{20hB}{S(B-1)}\le\frac{40h}{S}.
\end{equation*}
and the charge~\eqref{eq:tail-raw} pays for the signed tail correction at each lag.

\paragraph{Step 5: the assembled estimate (Annex~\ref{app:assembling}).} Combining~\eqref{eq:bulk} with the
preceding steps gives
\begin{align*}
 \E\mathcal G&\ge-\mathcal E,\qquad
 \mathcal G=\mathcal G_0+rJ_T+y(D_\delta+\Pi)-\psi(y)(x-y),
 \tag{\ref{eq:err}}\\
 \mathcal E&=500D_0+5000/B+8000h+
 2000\left(2/B+4(D_0+10h)/(S\epsilon)\right)<8\cdot10^{-9}.
 \notag
\end{align*}

\subsection{Further savings}
Annexes~\ref{app:assembling} to~\ref{sec:lowhinges} sharpen this bound by the following estimates.
Each is proved where it is stated, and Annex~\ref{sec:boost-heads} and Annex~\ref{app:conclusion} say where each
enters the scalar function $\mathcal H$ of Step~6.
\begin{center}\small
\begin{tabular}{>{\raggedright\arraybackslash}p{.17\linewidth}>{\raggedright\arraybackslash}p{.75\linewidth}}
\toprule
Where & Estimate\\
\midrule
Annex~\ref{app:assembling} & A larger shift using the unweighted integral of the slopes~\eqref{eq:tail-unweighted}; retaining slack near the start of the tail\\
Annex~\ref{sec:joint-discount} & A continuous saving for each lag, with the net charge~\eqref{eq:discount-final}; keeping the last switch line on the high label; an exact integral across the zero crossing (page~\pageref{sec:exact-ramp}); a two-sided saving on an initial interval (page~\pageref{sec:price-prefix})\\
Annex~\ref{sec:integrated} & Integrating the moving switch on the first interval; a variable threshold on the second fast interval\\
Annex~\ref{sec:tail-enhancement} & A residual tail saving and a weaker sufficient price test, with different fast parameters on the two intervals\\
Annex~\ref{sec:three-price} & A separate comparison weight on the tail\\
Annex~\ref{sec:fold} & Two slopes for the signed tail\\
Annex~\ref{sec:boost-heads} & Variance from the second fast interval~\eqref{eq:mart}; using the first interval to pay for the price; conditional centering on the first fast interval and a strict improvement when the chord changes sign~\eqref{eq:saving}; a bound using the mass of each sign error (page~\pageref{sec:forecasts})\\
Annex~\ref{sec:lowhinges} & Two fast hinges on the first two labels; a continuous saving with two switches on the second label (page~\pageref{sec:double-active}); joint prediction on the first interval (page~\pageref{sec:joint-prediction})\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Reduction to three scalars and the finite certificate}
\paragraph{Step 6: three scalar means (Annex~\ref{sec:boost-heads}).} Each fast interval is bounded through its mean,
by~\eqref{eq:fast-b} with the supremum~\eqref{eq:sup}, and the tail through its weighted mean. The bound
becomes an explicit scalar function $\mathcal H(x_1,x_2,y)$ of the two fast means $x_1,x_2$ and the weighted tail
mean $y$, with coefficients taken from the band that contains $y$. Within each band and each fixed centering
branch, $\mathcal H+\sum_i\Lambda_i z_i^2/2$ is convex in each coordinate of $z=(x_1,x_2,y)$ separately, so that
on a closed box of widths $s_1,s_2,s_3$
\[
 \sup\mathcal H\le\max_{\text{eight corners}}\mathcal H+
                    \tfrac18\sum_i\Lambda_i s_i^2.
\]
The rational bound on~\eqref{eq:sup} is substituted only at corners.

\paragraph{Step 7: the contradiction (Annex~\ref{app:conclusion}).} The steps above start from~\eqref{eq:before}, so
$\E\mathcal G^\circ\ge-\mathcal E$ directly. The expectation estimates for the fast intervals, the payment
and the tail yield $\E\mathcal G^\circ\le\E\mathcal H$. Both exact implementations certify, on every closed box,
an option whose corner maximum plus curvature allowance is at most $-10^{-6}$; hence $\mathcal H\le-10^{-6}$ for the
option chosen at each time. Therefore
\[
 -8\cdot10^{-9}<-\mathcal E\le\E\mathcal G^\circ
 \le\E\mathcal H\le-10^{-6},
\]
a contradiction. All averages are finite and all LPs exact.

\paragraph{What the certificate certifies.} The range of $y$ is covered by 128 closed bands,
given exactly in \prog{code/proof/bands.txt} and printed in Annex~\ref{app:bands}. Each row holds eighteen rational
fields (twenty on the first two labels) in the order of Table~\ref{tab:boost}: the upper endpoint of the band, the
fast weights, the hinge, price and history parameters and the split $b_1$. The four labels occupy rows 1--18,
19--39, 40--50 and 51--128, and the rows of each label cover its range: $[q,.45]$, $[.44998,.63]$, $[.62998,.823]$
and $[.82298,L]$. For every band the programs check the prices on closed slope intervals and
the bound $\mathcal H\le-10^{-6}$ on closed boxes that cover $[q,L]^2$ times the band, together with the elementary
inequalities listed at the end of Annex~\ref{sec:boost-heads}. Two programs written separately do this in exact
rational arithmetic: \prog{code/proof/certify.py} and \prog{code/proof/independent_sec.py}; the collector
\prog{code/proof/collect.py} requires one successful record per band from each. Both cover 34,854 scalar boxes with
maximum depth 18, and the largest upper bound, rounded up in billionths, is $-1005$ in band 61, against the required
$-1000$ (Section~\ref{sec:audit}). The programs do not check the reduction of Annex~\ref{app:proofs} itself:
both rely on that same reduction. They do not run the algorithm on a game.

\section{Tests, limits and open questions}\label{sec:limits}
This section states results that are proved or computed in Annexes~\ref{app:tests} and~\ref{app:delay}. None of
them is used in the proof of Theorem~\ref{thm:approx}.

\paragraph{Separate tests of the new estimates (Annex~\ref{sec:separate-tests}).} With band 60 fixed and
$(x_1,x_2,y)=(17195144/15159231,\,1,\,889/1000)$, the floor of $10^9$ times the scalar test before interpolation
is $61831$ and $77946$ for the two predictor cells with the five earlier first-interval choices, and $-45410$ and
$-29294$ with the integrated estimate of Annex~\ref{sec:integrated}. At
$(x_1,x_2,y)=(29/20,69/50,93/80)$ in the band with right endpoint $93/80$, only the combination of the four
tangents with the integrated mass passes ($-33451$; the other three combinations give $85788$, $2521$ and $17521$).
These test a fixed table and say nothing about the optimum after retuning its parameters.

\paragraph{Two earlier failed attempts (Annex~\ref{sec:failed-attempts}).} Both refer to the $0.18673$ stage of this
project. A first fit of band 15 at $r=.1866$ fails at one point by more than $2995\cdot10^{-9}$; with the final
row 15 held fixed, a lower bound on the scalar upper estimate is negative at $r=.18673$ and $.1866$ and positive at
$.1865$, $.186$ and $.18599$. A positive entry rules out the required uniform negativity of
that particular expression. The witness is a triple of proof variables and is not a
game that forces large regret.

\paragraph{Obstructions for fixed proof parameters (Annexes~\ref{sec:obstruction} and~\ref{sec:diagonal}).} The two
theorems below are restricted to the scalar test of this proof with the stated parameters. They impose no lower
bound on $\varepsilon_{\rm poly}$.

\begin{restated}{Theorem}{thm:scalar-obstruction}{Restricted to the scalar test; proved in Annex~\ref{sec:obstruction}}
Use $\gamma=.2617$. At $y=.435$ suppose we use the first-label
two-hinge bound of Section~\ref{sec:lowhinges} and the security
subtraction of Section~\ref{sec:security} with $\ell=.20\chi$.
No admissible choice of the parameters below can certify
uniform nonpositivity for any $0<r\le .186$.
\[
\begin{gathered}
 .30\le b_1<.50,\qquad 0<F_1\le .91,\qquad F_1\le F_2\le .985,
 \qquad 0\le\chi\le .02,\\
 \kappa\le .482,\qquad k_+\le .547,\qquad s_-\le .308,
 \qquad 0<V\le .001 .
\end{gathered}
\]
The conclusion holds even if all nonnegative price and variance
charges are removed, keeping the deterministic hinge integrals.
It concerns this proof method only.
\end{restated}

\begin{restated}{Theorem}{thm:diagonal}{Restricted counterexample; proved in Annex~\ref{sec:diagonal}}
Keep band 16's split, fast weights, first response parameters
$(V,\sigma_0)=(.012,.48)$, $\gamma$, and security charges.
On each interval allow $\kappa,k_+,s_-$ no larger than the
corresponding values of this row, subject to the two-switch conditions.
Allow any admissible $Q$, prices, covariance terms and predictors
in the same reduction. This class cannot prove uniform scalar
nonpositivity for $0<r\le .18605$.
\end{restated}

\paragraph{The running time (Annex~\ref{sec:delay}).} A game with four rows and three columns forces a large initial
delay for the literal algorithm, independently of all choices of optimal dual solutions: none of the three tests
succeeds in the first $B^{N_*}$ rounds, with $N_*=10^{37}-1$. This is a fixed delay of the specified
algorithm. It gives no asymptotic lower bound on other algorithms or
even on implementations that certify and skip runs of failures.

\paragraph{Exact search (Annex~\ref{sec:exact}).} Testing all pairs of candidate supports by rational linear
programs, in order of increasing total size, finds an exact equilibrium with polynomial bit time per candidate,
but on the games $A=I_d$, $B={\bf1}{\bf1}^\top-I_d$ this order makes $(2^d-1)^2$ calls on an input of size
$O(d^2)$. There is no uniform positive probability threshold for inferring exact supports. Annex~\ref{sec:exact}
also gives a binary family on which every map that meets the premises of the step cap of Wang (2026), started
from a pure strategy, keeps the larger regret at least $7/32$ for a number of steps that is superpolynomial in the
binary input length. These examples concern the stated
methods only.

\paragraph{Open questions.} The general $0.18$ guarantee is open; the gap from $1863/10000$ to $0.18$ is
$63/10000$. The value of $\varepsilon_{\rm poly}$ is not decided, nor whether that infimum is attained, nor
whether exact Nash equilibria of bimatrix games can be found in deterministic polynomial time.
\paragraph{What remains.}
The local tests isolate losses in the proof. They provide no game
on which a smaller regret guarantee is impossible.
A further improvement would need simultaneous bounds on all bands,
including any modified lag charges at their joins. The obstruction of Theorem~\ref{thm:diagonal} indicates one place where the current estimates need reexamination on the way to $.18$.

\section{Audit and reproducibility}\label{sec:audit}
This section reports how the finite certificate of Section~\ref{sec:outline} is checked and how it can be reproduced. The tests of the new estimates, the earlier failed attempts and the obstructions are in Annex~\ref{app:tests}.
\subsection{Checking the finite inequalities} The file \prog{code/proof/bands.txt} contains the exact inputs, including
the long fractions reproduced in Annex~\ref{app:bands}.
All inequalities in the two programs are accepted by rational arithmetic.
Floating point proposes a price but has no role in accepting it.
A failed proposal can force subdivision or an error. All intervals
include both endpoints. The root and its children are checked in
a finite recursion, so an uncovered limiting point cannot be lost.
With $D_0=15/B+10/10^{19}$ and $h=10^{-40}$ the total error
in \eqref{eq:err} is less than $8\cdot 10^{-9}$, well below the
required $10^{-6}$.

\paragraph{First implementation.}
The main verifier \prog{code/proof/certify.py} checks the sequence of bands,
the constants and the scalar boxes. For the function defining
$\mathcal E_*(t)$ it locates a maximizer by 22 derivative bisections
and bounds the maximum by a tangent on the last bracket.
Indeed $N(e)$ is nonnegative, nonincreasing and concave on $[0,V]$.
The function $e/(q+e)$ is nonnegative, increasing and concave.
Their product is concave by the second derivative test, including
the join by continuity of the first derivative. The subtracted term
is linear. A sampled value gives a lower bound and the upper
bound is rounded up to a multiple of $10^{-12}$.
The price routine \prog{code/proof/newprice.py} builds a sorted upper
envelope of lines, deleting any line whose active interval is
empty. The resulting affine integrals and the 256 left rectangles
for the tail are evaluated as fractions.

On the two lower labels the corresponding programs
\prog{code/proof/lowprice.py} and \prog{code/proof/low_sec.py} check the three
tests of Annex~\ref{sec:lowhinges}. On the remaining labels
we also test the joint rebate, the residual cutoff and the
quadratic fee. A separate differential test compares the two
price formulas on 310 rational examples.

\paragraph{Independent numerical check.} The second checker, \prog{code/proof/independent_sec.py}, reuses the three-dimensional interpolation argument,
but computes the fast constants by the triangle and trapezoid areas of
the clipped affine function. It uses a separate search for each price.
On the intermediate and high labels a floating-point golden-section
search proposes a dyadic $\lambda$
of denominator dividing $2^{32}$. For acceptance, the checker
reconstructs each affine alternative including $-P$ from its values at
$P=0,1$. It removes duplicate lines and intersects each remaining
line's active interval with the half-lines where it dominates each
competitor. On every interval of positive length it integrates by the
trapezoid rule, exact for affine functions, and checks that the covered
lengths sum to the prescribed length of each fast segment. Distinct
lines can tie only at points or are parallel, so this check permits
neither gaps nor double counting of positive length. Both the mixed
bill and the required zero-weight bill use the same rational $\lambda$.

For the correction at any argument $t'\ge0$ the second checker uses
$N(e)=(V+rq)^2/4-\pos{e-(V-rq)/2}^2$ and $D(e)=\sigma_0 r(q+e)$.
It bounds the maximum over $[0,V]$ of the quotient
\[
 \frac{L e\big((1+t')N(e)-t'D(e)\big)}{D(e)} .
\]
For the discounted version, subtract $c_0\ell(e)D(e)$ in the
numerator and split also at $e_\times$. On each piece the numerator $U$ is cubic or lower.
On a subinterval $[a,b]$ its cubic Bernstein coefficients are
\[
 U(a),\quad U(a)+(b-a)U'(a)/3,\quad
 U(b)-(b-a)U'(b)/3,\quad U(b).
\]
The denominator coefficients are the four equally spaced values of
$D$ from $a$ to $b$, all positive. Since the Bernstein basis is
nonnegative with sum one, the quotient is a convex combination of the
four coefficient ratios. The best sampled endpoint gives a lower
bound. Bisecting intervals whose upper bound exceeds the best sample
by more than $10^{-11}$ suffices. The upper estimate returned is the
final best sample plus $10^{-11}$ rounded up to a multiple of
$10^{-10}$. No floating-point value is used to certify an inequality.

\paragraph{Results and independence.}
The two programs use distinct code for price integration, the
one-variable maximum and the scalar corner expressions. Each
checks the same mathematical reduction.
The recorded logs give 40,504 closed price intervals for the first program and 38,390 for the second. A complete re-run of the published programs on the published data (CPython~3.11, Windows), made for this version, passed all 128 bands in both programs with the same 34,854 boxes, maximum depth 18 and bound, and gave 42,035 and 39,923 price intervals; the difference is confined to bands 40 to 50. The number of price intervals depends on subdivision points proposed in floating point, and every interval is accepted by exact rational comparison; the cause of the difference was not determined. Both cover 34,854 scalar boxes with maximum depth 18. The
largest upper bound, rounded up in billionths, is $-1005$ in band 61
for each program. The required ceiling is $-1000$. The rounded
outputs differ only at band 127, where the bounds are $-99884$ and
$-99883$ billionths. The different rational enclosures permit this
difference. Both are sufficient.

Further regressions compare the signed integrals in 7,020 cases and
test the moving-switch identity by direct integration on 2,808
piecewise-constant examples. The formulas above prove the bounds
for arbitrary admissible paths.
The log files report leaf counts and bounds band by band.
The programs can choose different slopes as subdivision points.
Only the exact inequalities at the accepted leaves matter.

A separate reading reconstructed the moving-switch identity and its curvature bound, checked the signed integral across zero and compared both additions with the rational programs. Another reading checked the two-switch extension. Readings of earlier stages covered the second-interval prediction,
the switch comparison and the two-sided prefix bound. A further
check of the weighted covariance identity used summation by parts.
The additional rational tests cover 1,344 conditional thresholds
and 15,360 sign masks. On 54 of 240 configurations the independent
implementation's tighter kernel diagonal changed the bound.
These finite tests supplement the analytic estimates.
The full checkers share the mathematical reduction, so a shared
analytic error could escape detection. There has been no independent human peer review or proof-assistant verification of this argument.

\paragraph{Reproduction.}
Run \texttt{sh}~\prog{proof/check.sh} inside the folder \prog{code/}; the saved logs were recorded with CPython~3.12.16.
The scripts also check probability vectors and regrets with exact
fractions, the stress point and the delay example of Annexes~\ref{app:tests} and~\ref{app:delay}.
They do not simulate the entire trajectory. The verifiers take the constants of the text from \prog{proof/params}, which \prog{proof/prelim} and \prog{proof/runfast} read; \prog{proof/certify.py} run without it uses built-in defaults that differ from the text. The coefficient search
is separate from the proof. No optimization result or numerical
tolerance from that search is assumed.

\paragraph{Commands.} The programs and data are in the folder \prog{code/} of the repository.
\begin{center}\small
\begin{tabular}{>{\raggedright\arraybackslash}p{.30\linewidth}>{\raggedright\arraybackslash}p{.62\linewidth}}
\toprule
Command (in \prog{code/}) & What it does\\
\midrule
\texttt{sha256sum -c SHA256SUMS} & Checks the digests of all files; run it first, since a new check replaces the logs\\
\texttt{sh proof/check.sh} & Runs \prog{proof/prelim} (table, regrets, delay example, failed attempts, obstructions, comparisons and regression tests) and then \prog{proof/runfast} (both verifiers with four workers each, and the collector)\\
\texttt{sh search/replay.sh} & Reassembles the 128 rows from saved proposals and compares them with \prog{proof/bands.txt}; it certifies nothing\\
\bottomrule
\end{tabular}
\end{center}
The checks need a POSIX shell and Python~3 with its standard library only.

\section{Conclusion}\label{sec:conclusion}
The algorithm gives two independent rational strategies with maximum
regret at most $1863/10000$. Its dependence on game size is polynomial,
but its constant horizon makes the literal method impractical. The
gap to $0.18$ is $63/10000$. Neither the exact search problem nor the
optimal value of $\varepsilon_{\rm poly}$ is decided here.

\paragraph{Provenance and verification.} This AI-assisted manuscript develops the algorithm, proof text and
verification programs of the earlier stages identified in Section~\ref{sec:lit}. Section~\ref{sec:how} says how
this work was carried out and how each result was checked. The proof is computer-assisted and has not been peer
reviewed or formally verified. The paper makes no claim of publication priority.

\clearpage
\appendix
\renewcommand{\thesection}{\Alph{section}}
\numberwithin{equation}{section}
\section{Proofs}\label{app:proofs}
This annex proves Theorem~\ref{thm:approx}. It follows the order of the argument; Section~\ref{sec:outline} gives
the chain of estimates in brief. The algorithm and its constants are those of Section~\ref{sec:approx}.

\subsection{From a hypothetical failure to weighted payoffs}\label{app:failure}
Assume a failure for all $T$ rounds. In the proof alone, extend the
recorded data periodically and use uniform time expectation $\E$ on
$\{0,\ldots,T-1\}$. Denote the average over the previous $n_i$ times,
excluding the present, by $P_i$, and the next such average by $P_i^*$.
They are adjoints. Write $P_i^\pm$ for either direction. Let $Q_i$ average on the aligned blocks of length
$n_i$ beginning at multiples of $n_i$. These nested orthogonal
projections satisfy $Q_iQ_j=Q_{\max(i,j)}$, with $Q_0$ the identity.
Write $a(s)=a_s$ and $c_i=Q_i a$.

The following is Lemma 5 of Wu and Peng (2026), with the constant $D_0$ adjusted to the present parameters.

\begin{lemma}[Projection error]\label{lem:proj}
For either direction of window and indeed for any signal in $[0,5]$ in place of $a$,
\[
 \frac1K\sum_{i=1}^K\|P_i^\pm a-c_i\|_1
 \le D_0=15/B+10/10^{19}.
\]
\end{lemma}
\begin{proof}
The two partial blocks of length $n_{i-1}$ cost at most $10/B$
when replacing $a$ by $c_{i-1}$ inside a window. A shift by at most
$n_i$ crosses an $(i+1)$-block boundary on at most a $1/B$ fraction
of times and thus costs at most $5/B$ in mean on $c_{i+1}$.
By contraction and the triangle inequality the remaining error is
at most $2\|c_{i-1}-c_i\|_2+2\|c_i-c_{i+1}\|_2$.
The sum of squared successive differences telescopes to the variance
of $a$, at most $25/4$ since $0\le a\le5$. Cauchy--Schwarz bounds the remaining mean by $10\sqrt{K+1}/K<10^{-18}$.
\end{proof}

\paragraph{Scale coordinate.}
On $I_i=((i-1)h,ih]$ set $c(t)=c_i$, suppressing time $s$.
The fast region is $(0,1/2]$ and the tail is $(1/2,m]$. Define
\[
 w(t)=1/[4(1-t)^2],\qquad S=\int_{1/2}^m w=1/(4\gamma)-1/2,\qquad
 y=S^{-1}\int_{1/2}^m wc .
\]
The density $w$ is distinct from the action $w_s$. From this
point $y$ denotes the scalar slow average. Assign the four gains the ranges
$[q,.45]$, $[.44998,.63]$, $[.62998,.823]$ and $[.82298,L]$. Retain the actual label
if $y$ is in its range, and otherwise select the first permitted label
for analysis only. Denote the result by $J$. Select the first band for
that label containing $y$ as in Section~\ref{sec:boost-heads}.
Every band parameter depends only on $y,J$, which are constant
on first tail blocks. The first fast length $b_1$ is a band parameter,
$b_2=1/2-b_1$, and the boundary aligns with whole cells. Put
\[
 x_1=b_1^{-1}\int_0^{b_1}c,\quad
 x_2=b_2^{-1}\int_{b_1}^{1/2}c,\quad
 x=2(b_1x_1+b_2x_2).
\]
All four means belong to $[q,L]$. Use $g=F_1,F_2,w(t)$ on the three
successive intervals and let $g_i$ denote its cell average.
Each $g_i$ is constant on $(i+1)$-blocks since
the fast weights depend only on $y,J$, both constant on the first tail blocks. We have $g\le4$
and the tail derivative is at most $32$. Write
\begin{align*}
 U(t)&=\int_0^t c,\qquad V(t)=\int_t^m gc,\qquad W(t)=V(t)-g(t)U(t),\\
 A(t)&=(1-t)g(t)-\int_0^t g,\qquad P(t)=\pos{A(t)} .
\end{align*}
The letters $A,P$ here denote scalar functions. Henceforth $y$
denotes the scalar tail average, and dependence of all band parameters
on the pair $(y,J)$ is understood even when $J$ is suppressed. On fast interval $j$,
$A=A_0-2F_j l$ in its local coordinate $l$, where
$A_0=F_1$ or $(1-b_1)F_2-b_1F_1$. On the tail
$A=1/2-(b_1F_1+b_2F_2)$, since
$(1-t)w(t)-\int_{1/2}^t w=1/2$. Denote its positive part by $\delta(y)$.

\paragraph{Average the earlier failures against a current column.}
Let $\widetilde p_s=\gamma p_0+h\sum_i P_i w(s)$ use cyclic history.
Choose $j_s$ attaining $M_s=M(\widetilde p_s)$.
Set $X_j(s)=w_sR_j,\ Y_j(s)=w_sC_j,\ E_j(s)=(w_s-u_s)R_j$
and $b_j^0=\gamma p_0C_j$. Define
\[
 Z_j=X_j-E_j-h\sum_iP_iX_j+
 a\left(M_s-b_j^0-h\sum_iP_iY_j\right)-d-ra .
\]
From \eqref{eq:fail} and the anchor, $Z_j>0$ for $s\ge n_K$.
Elsewhere $Z_j\ge-m-d-rL>-3$. This holds simultaneously for all
columns. Each additional test at $u_s$ or $w_s$ remains valid throughout the cyclic
prefix, since its input was recorded unchanged. The transposed
inequalities hold for every mixture, including the cyclic query. Thus, fixing $j_s$ inside each window,
\[
 I_*=\E_s a(s)h\sum_k g_k(s)(P_k Z_{j_s})(s)\ge-60/B .
\]
Indeed each lag hits the prefix with probability $1/B$ and $ag_k\le20$.

For $t\in I_i$ write $v=s-l$ for a uniform lag $1\le l\le n_i$,
and set
\[
 W_i(s,v)=h\sum_{k>i}g_k(s)c_k(s)-g_i(s)h\sum_{k<i}c_k(v).
\]
Up to an \emph{upper} error of $100D_0+420/B+460h$, $I_*$ is bounded by
\begin{align}
 -\E\int_0^m gc(d+rc)\,dt
 +\E_s a(s)\int_0^m \E_l\big[&
 A(s,t)X_{j_s}(v)+W_i(s,v)Y_{j_s}(v)\notag\\[-2mm]
 &-g(s,t)E_{j_s}(v)\big]\,dt .\label{eq:before}
\end{align}
Here and below all error charges include the outside weights. The
following accounting proves this estimate.
\begin{enumerate}
\item For $-d$ condition on the $k$-blocks. For $-ra$ and $-ab_j^0$
replace $P_ka$ by $c_k$, each costing $20D_0$. For the quadratic cost,
$\E ag_kc_k=\E g_kc_k^2$. In the $aM$ term use adjointness to obtain
$\E aM_s h\sum_k P_k^*(ag_k)$. Moving $g_k$ out costs $100/B$ by
one boundary crossing and replacing $P_k^*a$ costs $20D_0$.
Expand $M_s=b^0_{j_s}+h\sum_i P_iY_{j_s}(s)$. The anchor terms cancel,
leaving $\E a h^2\sum_{k,i}g_k c_k P_iY_{j_s}$.
\item For $i\ne k$ and $0\le f\le1$,
$|P_iP_kf-P_{\max(i,k)}f|\le1/B$ by shifting the longer window.
Charge $20/B$ and drop the negative diagonal in the row term.
The coefficient of $a hP_iX_{j_s}$ is now
$g_i(1-(i-1)h)-h\sum_{k<i}g_k$. It differs from $A(s,t)$ by at
most $40h$, costing $200h$. Replacing $g_i$ by $g(s,t)$ in the
correction costs $160h$ because $|E_j|\le1$.
\item In the negative column term $P_k(aP_i f)$, for $k<i$ pull
$P_i f$ out at a cost of $5/B$ before weighting. Replacing $P_ka$
by $c_k$ cancels those positive terms at cost $100/B+20D_0$ in all.
Drop the negative diagonal and bound the positive diagonal by $100h$.
For $k>i$ use
\[
 |P_k(aP_i f)-P_k(fP_i^*a)|\le10/B .
\]
For each inner lag change the outer summation variable by that lag.
At most $2n_i$ endpoint entries of magnitude at most five change.
Replacing $P_i^*a$ by $c_i$ costs at most $P_k|P_i^*a-c_i|$ before
weighting. These two charges total $200/B+20D_0$. Renaming the
indices in the negative term yields the displayed $W_i$, with its
prefix evaluated at $v$. These estimates hold for every $f=Y_{j_s}$
with the column fixed inside the averages.
\end{enumerate}

\subsection{A stronger history weight from a common column cut}
\label{sec:high-price}
In this subsection $V$ denotes the selected response parameter,
distinct from the integral $V(t)$. We will price the term in
\eqref{eq:before}. The word price means an additive upper bound
which may depend on the transposed slope. Below, a subscript $d$
allows a column mixture $d_j$ and $\lambda$ denotes a nonnegative
multiplier, specified in Section~\ref{sec:mix-price}.
Let $V>0$ be the desired gain and let $\sigma_0>0$ be a reference slope.
At a recorded lag $v$ put $b=b_v$, $e=r(b-q)$ and
\[
 N(e)=(V-e)(rq+e)+\pos{(V-rq)/2-e}^2,\qquad
 \Theta(e)=
 \begin{cases}
 N(e)/[\sigma_0 r(q+e)]&0\le e\le V,\\
 0&e>V.
 \end{cases}
\]
On the fast intervals the calculation assumes the actual gain at the lag agrees with the current analysis label. The stored row is $(1-\theta)u+\theta u'$ with $\theta=\Theta(e)$.
The numerator on $[0,V]$ is nonnegative, concave and nonincreasing,
since $N'=\min(0,V-rq-2e)$. In particular
$0\le\Theta(e)\le\eta:=\Theta(0)$.
For a single comparison column define $(X_0,Y_0)$, $(X',Y')$ and
$(X,Y)$ to be the payoff pairs of $u,u'$ and the stored row against
that column. Write $D=X'-X_0$ and $E_j=\theta D$. Failure at $u$ gives
\begin{equation}\label{eq:delta2}
 D\ \ge\ q+e-b(1-Y_0),\qquad
 b=\frac{rq+e}{r},\qquad B_e:=\frac{q+e}{b}=\frac{r(q+e)}{rq+e}.
\end{equation}
Indeed its best column payoff is at most one and
$r(1+b)=q+e$. The inequality also holds against any column mixture.
Here $B_e$ decreases with $e$, with derivative $-r^2/(rq+e)^2$.

Take $P=\pos A$. On the two fast intervals let $J_0=QP$,
$\sigma=Q/\kappa$, and require
\begin{equation}\label{eq:head-check}
 0<Q\le q+V\min(1,\sigma/\sigma_0),\qquad
 \sigma\eta L\le1,\qquad 0<\kappa<1.
\end{equation}
In every band we require $\kappa\le B_V$.
Use the function
\[
 H_0(P,W)=P+(1-\kappa)\pos W+\kappa\pos{W-\sigma P}.
\]
On the tail set $J_0=0$ and use $P+\pos W$ instead.

\paragraph{High transposed slopes.}
Let $z$ be the transposed slope at the maximizing column $j$.
Write $\alpha=r(1+1/z)$ and $\beta=r(1+z)=z\alpha$.
For $\beta\ge\kappa$ use only $j$, with $\lambda=0$ and zero price.
On the fast intervals, if $\theta D\ge0$ we claim
\begin{equation}\label{eq:high}
 AX+WY-g\theta D\le H_0(P,W).
\end{equation}
The transposed cut $Y+zX\le(1-r)(1+z)$ holds for the three rows
$u,u'$ and the stored row, with the same $z$.
The claim follows directly when $P=0$.
Otherwise $g\ge P$ and it suffices to bound
$P(X-\theta D)+WY=PX_0+WY$.
The cases $W\le0$ follow from the unit bounds. Both sides
are affine between $W=0$ and $W=\sigma P$, and beyond the latter
the right side has slope one. Thus we need only prove
\[
 X_0+\sigma Y\le1+\sigma-Q.
\]
When $\alpha\ge Q$, it follows from $X_0\le X$ and the cut
on $(X,Y)$. Its two upper vertices $(1,1-\beta)$ and $(1-\alpha,1)$
both satisfy the inequality. This handles all cases $Q\le q$ since $z\le 1/q$ implies $\alpha\ge q$.

Assume henceforth $\alpha<Q$, so $Q>q$ and $\sigma>1/z$.
Let $w=1-Y_0$ and write
$\mathcal A=1-X_0+\sigma(1-Y)$. If $e\ge V$ then
$\theta=0$ and \eqref{eq:delta2} implies $1-X_0\ge q+e-bw$.
For $0\le w\le r$ this is at least $q+V-(q+V/r)w$.
At $w=0$ the resulting bound for $\mathcal A$ is at least $Q$.
At $w=r$ it is $r+\sigma r\ge Q$, since
$\kappa\le B_V\le rQ/(Q-r)$.
For $r\le w\le1$, the cut on $u$ gives
$\mathcal A\ge\alpha+(\sigma-1/z)w\ge r+\sigma r$.

Now $0\le e<V$. Let $d'=1-X'\ge0$, so $1-X_0=D+d'$.
The cut on $u'$ gives $1-Y'\ge\beta-zd'$.
For $w\ge B_e$ we can use $D\ge0$ and $1-\sigma\theta z\ge0$ to get
\[
 \mathcal A\ge D+(1-\sigma\theta z)d'+
 \sigma((1-\theta)w+\theta\beta)\ge Q
\]
because $B_e\ge\kappa$ and $\beta\ge\kappa$.
For $0\le w\le B_e$, substitute the lower bound on $D$ and bound $d'$
first by zero. A second estimate uses
$D+d'\ge\alpha-w/z$ from the cut on $u$ with coefficient
$1-\sigma\theta z$, and \eqref{eq:delta2} for the rest. This gives
\begin{align*}
 \mathcal A&\ge q+e+\sigma\theta\beta+
             (\sigma(1-\theta)-b)w,\\
 \mathcal A&\ge \alpha+\sigma\theta z(q+e)+
             (\sigma-1/z-\sigma\theta z b)w .
\end{align*}
At $w=B_e$ both lines are at least $Q$. The first gives
$\sigma((1-\theta)B_e+\theta\beta)$, and the second gives
$\alpha+(\sigma-1/z)B_e\ge Q$.
It remains to check that one of them is at least $Q$ at $w=0$.
That same line will work throughout by affinity.

Set $z_e=r/(rq+e)$, so $\alpha(z_e)=q+e$ and $\beta(z_e)=B_e$.
For $z\ge z_e$ use the first line at zero, which is minimized at $z_e$.
For $z\le z_e$ use the second. To get $q+V$ with $\sigma=\sigma_0$
in the latter range, one needs
\[
 \sigma_0\theta r(q+e)
 \ \ge\ (rq+V)h'-{h'}^2,\qquad h'=r/z\ge rq+e.
\]
The maximum of the right side on this half-line is exactly $N(e)$.
At $z_e$ both lines have the same intercept, so this also proves the
first-line estimate. Each selected intercept is affine and nondecreasing
in $\sigma$, and at zero is at least $q$. Interpolation up to
$\sigma_0$ and monotonicity thereafter give $Q$ by
\eqref{eq:head-check}. This proves \eqref{eq:high}.

\paragraph{When the signed correction costs payoff.}
For $t'\ge0$ define
\[
 {\cal E}_*(t')=\frac{1-r}{r}\max_{0\le e\le V}
       e\big((1+t')\Theta(e)-t'\big).
\]
The maximum is nonnegative by $e=0$, and is nonincreasing as a function
of $t'$ since $\eta<1$. Let $E_0$ be a certified upper bound at zero.
With $\zeta=1-\kappa-\eta>0$, put
\[
 H_1(P,W)=P+\eta\pos W+\zeta\max(W,gE_0/\zeta)
                    +\kappa\pos{W-\sigma P}.
\]
This dominates $H_0$ and is $1$-Lipschitz in $W$, since the three
nonnegative coefficients sum to one. In particular $H_1$ is
nondecreasing in $E_0$.

Here the comparison column can also be the mixture $d_j$. In this
paragraph write $X_d,Y_d$ for its payoffs and $D,X_0,Y_0,X',Y'$
for the corresponding quantities against it. Assume $\theta D<0$,
so $0<e<V$ and $w=1-Y_0>B_e$.
On fast intervals the price at $W=0$ bounds
$P X_d-\lambda X\le P+f$, where $X$ is the payoff against $j$
and $f$ is zero in the high-slope case.
Moreover $-\theta D\le\theta b(w-B_e)$
and $Y_d\le1-(1-\theta)w$.
When $\sigma_0r^2\ge(rq+V)^2$ we have
\[
 (1-\Theta(e))B_e\ge B_V,\qquad 0\le e\le V.
\]
In fact $B_e-\Theta(e)B_e$ is nonincreasing. Where
$2e\ge V-rq$ the subtracted quantity is $(V-e)/\sigma_0$.
Elsewhere it is $(V+rq)^2/[4\sigma_0(rq+e)]$.
Comparing derivatives using the formula for $B_e'$ proves the claim
on both pieces. Thus when $\kappa\le B_V$, for $W\ge0$ we obtain
\[
 W Y_d-g\theta D\le
 \max\{(1-\kappa)W,\ \eta W+gE_0\}\le H_1(P,W)-P .
\]
For the first inequality maximize the affine upper bound in $w$ at
$B_e$ and $1$. At the latter endpoint use
$b(1-B_e)=(1-r)e/r$. For negative $W$ the direct bound $gE_0$
suffices. This proves the fast estimate, including the price.

\paragraph{Tail.}
Here $g(t)=1/[4(1-t)^2]$, $A=1/2-b_1 F_1-b_2 F_2$ and
$\delta=\pos A$. Leave $P X_d-\lambda X+WY_d$ for the tail price.
We need an estimate on $(A-P)X_d-g\theta D$ alone.
If $A\ge0$ this costs at most $gE_0$, by $-D\le b(1-B_e)$
whenever $\theta D<0$. For $A<0$, $P=0$ and the case
$\theta D\ge0$ is immediate. Otherwise $X_d=X'+(1-\theta)(-D)$
and $-D\le (1-r)e/r$, giving
\[
 A X_d-g\theta D\le g{\cal E}_*(\pos{-A}/g).
\]
Indeed the coefficient of $-D$ is $g[\theta-(1-\theta)\pos{-A}/g]$.
If this coefficient is negative use zero.
Changing variable to $s'=\int_{1/2}^t g$ yields $g(t)=(1+2s')^2$.
For a common gain the integrated tail correction has upper bound
\[
 \Pi=\frac S{128}\sum_{j=1}^{128}
       \overline{\cal E}_*\big(\pos{-A}/(1+2jS/128)^2\big)
\]
where the bars denote upper bounds. Right endpoints suffice by
monotonicity. This estimate needs no restriction $\kappa\le B_V$.

The use of four gains in a single trajectory requires the separate
argument of Section~\ref{sec:adaptive2}.

\paragraph{A rational upper bound for the cost.}
For each $t'$ the function $e\mapsto e((1+t')\Theta(e)-t')$
is concave on $[0,V]$. Indeed $e/(q+e)$ is positive in the interior,
increasing and concave, while $N$ is nonnegative, decreasing and
concave. The product has nonpositive second derivative on both
pieces, with matching first derivatives at their junction.
Starting at $[0,V]$, bisect according to the derivative sign,
retaining the right half at a nonnegative derivative and the left half
otherwise. The resulting interval contains a maximum, including when
it occurs at an endpoint. The tangent at the last trial point is a
global upper bound. Its maximum on the retained interval is attained
at the endpoint in the direction of its slope. Multiply this value
by $(1-r)/r$ to get $\overline{\cal E}_*(t')$. Every trial,
endpoint and comparison is rational.
\subsection{Retaining the row security bound}
\label{sec:security}

The security game gives a further estimate when the slow average is
small. Use the nonincreasing function
\[
 \chi(y)=
 \begin{cases}
 .02 & y\le .29,\\
 .01 & .29<y\le .33,\\
 .005 & .33<y\le .37,\\
 .0025 & .37<y\le .41,\\
 .00125 & .41<y\le .435,\\
 .000625 & .435<y\le .445,\\
 0 & y>.445.
 \end{cases}
 \qquad
 \ell(y)=.20\chi(y),\qquad G(y)=(1-r)\chi(y)-\ell(y).
\]
We assign the cost of a pair to the smaller of its two $y$ values.
In order from the first to the last of these seven intervals use
\[
 (\mathcal T_1,\ldots,\mathcal T_7)=(0,0,0,.000009,.000042,.000028,0),
\]
where each entry gives the value on its respective interval.
Every $y\le .445$ has the low label.
Set $T_0=m-1/2=.2383$ and $\tau_*=1/(2T_0)>2$.

\paragraph{A second use of the security LP.}
Let $U_0$ be the row security value and $z_0$ an optimal minimizing
column distribution in that game. Modifying the definition in the $0.18875$ stage (kept in version~1.0.1), set
\[
 D(s)=U_0-w_sRz_0,\qquad E_{z_0}(s)=(w_s-u_s)Rz_0,\qquad
 \varepsilon_0=0.0005 .
\]
We have $U_0\ge r$, $0\le D\le U_0$ and $p_0Rz_0=U_0$.
For $s\ge n_K$, apply \eqref{eq:fail} at $z_0$, use
$p_sCz_0\ge0$ and substitute $u_sRz_0=U_0-D(s)-E_{z_0}(s)$ to get
\[
 D+a(1-M_s)\le h\sum_iP_iD-E_{z_0}+(1-r)(a-q).
\]
Where $\chi>0$, the analysis label is low. Whenever the actual label
is also low, the second test gives $-E_{z_0}\le{\cal E}_*(0)
\le\varepsilon_0$ by the low-gain rational check. A label change
has probability at most $\epsilon_*$ from \eqref{eq:trigger-error}.
Since $|E_{z_0}|\le1$, its cost after multiplication by $\chi$ is
at most $.02\epsilon_*$. On the cyclic prefix an additive $6$
before this multiplication suffices after replacing $-E_{z_0}$
by $\varepsilon_0$, since $D+a(1-M_s)\le1+L<6$.
Multiply by $\chi=\chi(y)$ and average. Use adjointness and
Lemma~\ref{lem:proj} to replace $P_i^*\chi$ by $Q_i\chi$.
On the fast intervals $Q_i\chi=\chi$. Their combined length is
$1/2$ and $\tau_*T_0=1/2$, giving
\begin{equation}\label{eq:security-raw}
 \E[a\chi(1-M_s)]\le
 \E\big[\chi(\varepsilon_0+(1-r)(a-q))\big]
 +h\sum_{i\text{ in tail}}\E[D(Q_i\chi-\tau_*\chi)]+D_0+6/B+.02\epsilon_* .
\end{equation}
The part of $D$ above $r$ contributes at most
$(U_0-r)T_0\E\chi$. To absorb it use $d=r+\gamma U_0$ temporarily
in the earlier weighted failure calculation. This is valid since
$p_0R_j\ge U_0$ for all $j$, and the cyclic prefix still has
$Z_j\ge-3$. Relative to $d=r(1+\gamma)$ the resulting upper bound
saves $\gamma(U_0-r)\E\int gc$. Since $c\ge q$, it suffices that
\[
 T_0\chi\le\gamma q(b_1F_1+b_2F_2+S),
\]
which is checked in every band with $\chi>0$.

\paragraph{Bounding the remaining sum.}
Write $D'=\min(D,r)$. Temporarily number the tail cells from $1$ to
$N$, with the same change of index on $Q_i,c_i$. Put
$t_i=1/2+ih$, $s_i=\int_{1/2}^{t_i}w$,
$p_i=(s_i-s_{i-1})/S$, $u_i=s_i/S$ and $y_i=Q_i y$.
Here $p_i,u_i$ denote scalars for this calculation only.
Nesting gives $y_1=y$ and $y_i-y_{i+1}=u_i(c_i-c_{i+1})$.
Thus
\[
 a-y=a-c_1+\sum_{i<N}(1/u_i-1)(y_i-y_{i+1}).
\]
The first term is orthogonal to $G(y)$. Summing by parts, then
using $\E[(Q_i G)(y-Q_i y)]=0$, yields
\[
 \E[G(y)(y-a)]
 =\sum_{i=2}^N \frac{p_i}{u_{i-1}u_i}
   \E[(Q_iG-G)(y-Q_i y)].
\]
Since $1/s_i=1/(t_i-1/2)-2$ for $i\ge1$, each coefficient satisfies
\[
 \frac{p_i}{u_{i-1}u_i}
 =\frac{S h}{(t_{i-1}-1/2)(t_i-1/2)}
 \ge hS/T_0^2.
\]

Condition on one $i$-block and draw two independent uniform times
in it. Order their $y$ values as $u\le v$ and write $d_1,d_2$ for
their corresponding values of $D'$. The symmetrized expression for
the conditional mean of $D'(Q_i\chi-\tau_*\chi)$ is
\[
 \frac{d_1(\chi(v)-\tau_*\chi(u))
       +d_2(\chi(u)-\tau_*\chi(v))}{2}
 \le \frac r2\pos{\chi(u)-\tau_*\chi(v)}.
\]
The analogous expression for $(Q_iG-G)(y-Q_i y)$ is
$(G(u)-G(v))(v-u)/2\ge0$.
Number the intervals of $\chi$ from $1$ to $7$, denote their
upper endpoints by $h_j$ with $h_7=L$, and write $c_j^*$ for
their respective heights. For each $j<k$ both checkers test
\[
 T_0\left[r\pos{c_j^*-\tau_*c_k^*}
 -\frac{S}{T_0^2}(1-r-.20)(c_j^*-c_k^*)(h_{k-1}-h_j)\right]
 \le \mathcal T_j.
\]
Indeed $v-u\ge h_{k-1}-h_j$ when the smaller sample lies in
interval $j$ and the larger in interval $k$. For a pair in one
interval the positive part is zero. Thus any residual in the
symmetrized inequality is bounded by the sum of the two sampled
$\mathcal T$ values divided by $2T_0$. Its expectation is at most
$\E\mathcal T/T_0$. The sum over the tail with coefficient $h$
costs at most $\E\mathcal T$.
The first cell has $Q_1\chi=\chi$
and needs no payment. We conclude
\[
 h\sum_{i\text{ in tail}}\E[D'(Q_i\chi-\tau_*\chi)]
 \le \E[G(y)(y-a)+\mathcal T(y,J)].
\]

\paragraph{Effect on the mixed comparison.}
After absorbing the stronger anchor saving, \eqref{eq:security-raw}
allows us to add
\[
 \E\big[\mathcal T(y,J)+\chi\big((1-r)(y-q)+\varepsilon_0\big)
       -y\ell+a\ell-a\chi(1-M_s)\big]
\]
to the upper bound, with error $D_0+6/B+.02\epsilon_*$.
Let $d_s$ be the comparison column distribution in the next subsection,
and $\Delta_s=M_s-\widetilde p_s C d_s\ge0$.
The term $a\chi\Delta_s$ increases the coefficient of this gap
from $a\int gc$ to $a(\int gc+\chi)$. The remaining term obeys
\[
 -a\chi(1-\widetilde p_s C d_s)
 \le a\chi h\sum_i P_i(Y_{d_s}-1)(s)
\]
by $p_0 C d_s\le1$. Thus replace $W_i$ by $W_i+\chi$
and subtract $\chi$ inside each lagged integrand.
On the fast intervals this shifts the two endpoints of $W/F_j$
by $\chi/F_j$ and contributes $-\chi x/2$ after transfer to the
lag, since $b_1x_1+b_2x_2=x/2$. The transfer uses the same block
boundary event as the fast weights. The shifted fast bound minus
$\chi$ differs from the previous one by at most $.02$ in absolute
value by monotonicity and the Lipschitz estimate.

On the tail let $\Phi$ be the nonnegative deterministic shift in
Section~\ref{sec:rebate}. When $\chi>0$ the current cap $d_*$ there
is zero. Use
\[
 \pos{W_i+\chi}-\chi\le\pos{W_i+\Phi}-\min(\chi,\Phi).
\]
This follows immediately from monotonicity if $\chi\le\Phi$ and
from the unit Lipschitz bound otherwise. The 256-cell lower sum of
$\min(\chi,\Phi)$ is at least $.20\chi$ for each of the six
positive step heights. Both price programs verify this. The
integrated subtraction cancels $a\ell$ at the current time. The refined
estimate in Section~\ref{sec:two-price} also takes credit for the
unused shift on these bands. When $\chi=0$, use the
full price credit below.

The net effect of the security estimate is the larger gap coefficient,
the shifted fast endpoints and the affine term
\[
 \mathcal S=\mathcal T(y,J)
       +\chi\big((1-r)(y-q)+\varepsilon_0-x/2-.20y\big).
\]
With $D_0+10/B$ for the fast transfer the extra error is at most
$2D_0+16/B+.02\epsilon_*$. There is no terminal-window estimate.
\subsection{Using the opposing witness as a second comparison column}
\label{sec:mix-price}
Failure of the third LP at $w_s$ implies that
for some $\varrho\in[q,1/q]$ and every column distribution $e$ we have
\begin{equation}\label{eq:common-opp}
 w_s C e +\varrho\, w_s R e\le (1-r)(1+\varrho).
\end{equation}
Indeed take $\varrho$ to be the reciprocal of the failure slope, bound
both the response payoff and the maximum column payoff by one and
extend by linearity. This third test has the same bit cost bounds as the
first two. It introduces no new parameters into the history.

Fix a current time $s$, its maximizing column $j$ and the dual witness
$v_j,z$ from the transposed test at $j$. Compare every lagged failure to
\[
 d_j=(1-\tau)e_j+\tau v_j,\qquad 0\le\tau\le1.
\]
This comparison is made solely in the proof. The weight can depend on
the current time and in this preliminary estimate it is common to all scales.
Section~\ref{sec:two-price} will distinguish the first interval.
Write $X,Y$ for the payoffs of a lagged stored row against $j$,
$\widehat X,\widehat Y$ for its payoffs against $v_j$, and
$X_d,Y_d$ for the corresponding mixture. Define
$E_d=(w-u)R d_j$. Write
\[
 K_s^*=h\sum_i g_i(s)c_i(s)=b_1F_1 x_1+b_2F_2 x_2+Sy,\quad K^\prime=K_s^*+\chi_s,\quad \chi_s=\chi(y(s)).
\]
The transposed test gives, for \emph{all} row distributions $w$,
\begin{equation*}
 wCv_j-wC_j\ge z(wR_j-1+\alpha),\qquad
 \alpha=r(1+1/z),\quad \beta=r(1+z).
\end{equation*}

\paragraph{Change to the averaging calculation.}
Replace the lagged comparison column by $d_j$ throughout, except in the
expansion of $M_s$, where $j$ must remain the maximizing column.
The payoff functions for $d_j$ and the anchor term $\gamma p_0Cd_j$
still lie in $[0,1]$. They are frozen at the current time in every
lagged estimate. The adjoint calculation for the column maximum itself
is unchanged, since that term is independent of the comparison.
In the positive term $\E a(s)K_s^*M_s$ write
\[
 M_s=\widetilde p_s C d_j-
    \tau\big(\widetilde p_s Cv_j-\widetilde p_s C_j\big).
\]
The first summand now cancels the anchor and combines with the
negative double sum as before, with $Y_d$ in place of $Y$. In particular the positive diagonal costs the same as before. Including the security term, the remaining gap cost,
before multiplying by $a(s)$, satisfies
\begin{align*}
 -\tau K^\prime(\widetilde p_s Cv_j-\widetilde p_s C_j)
 &\le\tau K^\prime z(1-\alpha-\widetilde p_s R_j)\\
 &\le \lambda\left(1-\alpha-\gamma r-
        h\sum_i(P_i X_j)(s)\right)
 \qquad (\lambda\ge\tau z K^\prime).
\end{align*}
The second inequality uses $\widetilde p_s R_j\le1-\alpha$ by
optimality of $j$, and $p_0R_j\ge r$. Thus the new pointwise
expression to bound is
\[
 A X_d -\lambda X + W Y_d -gE_d,
\]
and the integrated bill includes $\lambda(1-\alpha-\gamma r)$.
No new projection error has been incurred. In particular, all
corrections use $E_d$, while the negative price uses $X$. On the fast intervals $W$ includes the shift $\chi_s=\chi(y(s))$ when applicable; on the tail the shift is handled separately in Section~\ref{sec:rebate}.

\paragraph{The new price.}
For the low-slope case $\beta<\kappa$, on the two fast intervals put $J_0=QP=\sigma\kappa P$,
$0\le\sigma\le1/q$ when $P>0$, and $J_0=0$ when $P=0$.
Choose the same $\lambda,\tau$ for all scales with
\[
 \lambda\ge\tau z K^\prime,\qquad
 \tau C_z\le\sigma,\quad C_z=\max\{1/z^2+1/z,\alpha/q\},\quad \sigma=Q/\kappa.
\]
Set $U=(1-\tau)P-\lambda$, $D_*=1-r$ and $B_*=\max\{P(1-q),P-qJ_0/\kappa\}$. The price density $f$ is given by
\begin{align*}
 f={}&-P+\max\left\{\tau P+\pos{U},\ J_0+V_*\right\},\\
 V_*={}&\max\left\{
 \begin{aligned}
 &\tau B_*,\\
 &(1-\alpha)U+\tau B_*,\\
 &D_* U-(1-\tau)rJ_0/\kappa+\tau P(1-q),\\
 &U-(1-\tau)\beta J_0/\kappa+\tau P(1-\alpha)
 \end{aligned}\right\}.
\end{align*}
Before the further saving below, on the tail use $f=-\min\{(1-\tau)\delta,\lambda\}$.
Indeed $P=\delta$, $PX_d-\lambda X\le\tau P+\pos{U}=P+f$
and $WY_d\le\pos W$.
On the fast intervals for every real $W$ we claim
\[
 P X_d -\lambda X + W Y_d\le H_0(P,W)+f.
\]
The case $P=0$ is immediate. At $W=0$ use $\widehat X\le1$
and $0\le X\le1$, obtaining the first term of the maximum.
Since the left side is affine in $W$ with slope in $[0,1]$ and
$H_0$ is affine between its two switches with exterior slopes zero
and one, it remains to check the other switch $W=\sigma P$.

\paragraph{The improved weight restriction.}
For $\beta<\kappa$ put $t=1/z$, $\nu=1/\varrho$,
$d=\pos{X-(1-r)}$, $u=1-\widehat Y$ and
$D=(1-r)(1+z)-Y-zX$. The transposed difference implies $0\le u\le D$.
We have $\sigma\le t$ since
$Q\le q+V$ and $\kappa\le r(q+V)/(rq+V)$ imply
$Q(1-r/\kappa)\le r$, while $z<\kappa/r-1$.
Define
\[
 C_z=\max\{t^2+t,\alpha/q\}.
\]
By the common cut applied to the opposing witness column,
\[
 \widehat X+\sigma\widehat Y-(1-q+\sigma)+(t-q)d
 \le (t-q)d+\min\{q,-r(\nu-q)+\nu u\}-\sigma u.
\]
We bound this expression by $(C_z-\sigma)D$.

If $\nu\le t$, the common cut on $j$ gives
$(t-\nu)d\le t\nu D$. Since $d\le r$ it follows that
the right side is at most
$(t-\nu)d+\pos{\nu-\sigma}u\le(t^2+t-\sigma)D$.
Suppose now $\nu>t$. If $u\le r$, the second branch of the minimum
is nonincreasing in $\nu$, so replacing $\nu$ by $t$ yields the
upper bound $(t-\sigma)u$. If $r\le u\le q$, replacing $\nu$ by
$L$ yields
\[
 (L-\sigma)u-r(L-t)
 \le (\alpha/q-\sigma)u
\]
since $L-r(L-t)/q=\alpha/q$. For $u\ge q$, use instead the first
branch and $d\le r$ to obtain
$q+(t-q)r-\sigma u=\alpha-\sigma u\le(\alpha/q-\sigma)u$.
Thus all cases are covered. The table also satisfies $\sigma\le1$.
The coefficient of $PD$ after substituting for $Y$ in the original
column part is now $\tau C_z-\sigma$. On each closed slope
interval $[l,u']$, the test $\tau C_l\le\sigma$ suffices
because $C_z$ decreases in $z$.

Substitute $Y=D_*(1+z)-zX-D$ into the original-column part.
The coefficient of $PD$ in the resulting upper bound is
$\tau C_z-\sigma\le0$.
On $1-\alpha\le X\le1$ drop this nonpositive term.
The remaining expression is piecewise affine in $X$. Its maximum
is attained at $1-\alpha$, $D_*$, or $1$. After subtracting
$\sigma P$, the respective upper bounds are the last three entries in
$V_*$, using $r(1/z-q)=\alpha-q$ and $B_*\ge P(1-q)$.
On $0\le X\le1-\alpha$ instead use $Y\le1$ and
\[
 P(\widehat X+\sigma\widehat Y-\sigma)\le B_* .
\]
Indeed $\widehat X+\widehat Y\le 2-q$ by \eqref{eq:common-opp},
so the maximizers are bounded by the two vertices
$(1,1-q),(1-q,1)$. The endpoints of this remaining $X$ interval
give the first two entries in $V_*$. Since $H_0(P,\sigma P)=P+\sigma P-J_0$,
this proves the claim.

\paragraph{Signed corrections.}
The earlier second-test estimate holds verbatim for the mixed comparison
column. The inequality for the payoff difference between $u'$ and $u$
is affine in the comparison column distribution. Thus if $E_d<0$, the
same bounds on $Y_d$ and $-E_d$ apply. On fast intervals use the
$W=0$ comparison $P X_d-\lambda X\le P+f$ and the same signed
correction majorant as before. On the tail retain the entire price
for $PX_d-\lambda X+WY_d$, even if $P=0$. Apply the separate
bound of Section~\ref{sec:high-price} to $(A-P)X_d-gE_d$.
For $\beta\ge\kappa$ take $\tau=\lambda=0$, so the earlier
high-slope argument is unchanged.

\paragraph{Limiting the cost of large weights.}
Let $\mathcal P(\lambda,\tau)$ be the integrated bill
$\lambda(1-\alpha-\gamma r)+\int_0^m f\,dt$. For fixed $\lambda$
this is convex in $\tau$. Indeed each of the six terms in the
fast maximum is affine in $\tau$, and on the tail
$-\min\{(1-\tau)\delta,\lambda\}$ is also a maximum of affine
functions. In each band choose constants $K_0>0$ and $C\ge 0$. Here and in $\mathcal D$, $C$ denotes a scalar fee, distinct from the column payoff matrix.
Write $K_{\max}=(b_1F_1+b_2F_2)/q+S y_{\rm high}+\chi_s$, so $K^\prime\le K_{\max}$.
For each low slope $z$ it suffices to find $\lambda\ge0$ and
$0\le\tau_0\le1$ satisfying
\begin{align*}
 \lambda&\ge\tau_0 z K_0,\qquad
 \tau_0 C_z\le\sigma,\\
 \mathcal P(\lambda,\tau_0)&\le0,\qquad
 \mathcal P(\lambda,0)\le C K_0\quad\text{if }K_0<K_{\max}.
\end{align*}
Use $\tau=\tau_0\min(1,K_0/K^\prime)$. This ensures both price constraints
at the actual time. For $K^\prime\le K_0$ the bill is nonpositive.
For $K^\prime>K_0$, convexity gives
\[
 \mathcal P(\lambda,\tau)\le
 (1-K_0/K^\prime)C K_0\le C\pos{K^\prime-K_0}.
\]
The same upper bound holds for the zero bill at high slopes.
We retain $a(s) C\pos{K^\prime-K_0}$ at current time until
Section~\ref{sec:boost-heads}. The calculation applies also to the
improved tail price below, whose convexity is proved there.

\paragraph{Verifying the integral.}
On a closed slope interval $[l,u]$ use $\alpha_*=r(1+1/u)$ and
$\beta_*=r(1+l)$ in the fast density and the initial multiplier charge. This enlarges each
bound, since the branch containing $(1-\alpha)U$ is dominated by
the first one when $U<0$. Check that
$\lambda\ge\tau_0 u K_0$ and $\tau_0 C_l\le\sigma$.
The fast density is the upper envelope of six lines in $P$.
The primary checker sorts the lines by slope and retains their
successive active intervals on the positive half-line. The charge
over a fast interval of weight $F$ with first coefficient $A_0$
is the integral of that envelope from $\pos{A_0-2Fb_i}$ to $A_0$,
divided by $2F$. Terms with $P=0$ cost zero.
Floating-point ternary search proposes $\lambda$, rounded to a
multiple of $2^{-30}$. Take $\tau_0$ to be the largest allowed by
the displayed constraints and $\tau_0\le1$. An interval is accepted
only upon direct rational verification of the prices and all
required integrated bounds. Otherwise both halves must pass, and
reaching a depth limit with an unresolved interval is a failure.
\subsection{A stronger price from the opposing column's nonnegative payoff}
\label{sec:rebate}
For the low transposed slopes write $T_z=1-\alpha$ and
$D(w)=(wCv_j-wC_j)/z$. For any row distribution $w$ its payoffs
$X,Y$ against $j$ obey
\[
 D(w)\ge\max\{X-T_z,-Y/z\}.
\]
The first term comes from the transposed failure and the second
from $wCv_j\ge0$. Since $j$ maximizes column payoff against
$\widetilde p_s$, $D(\widetilde p_s)\le0$. For
$\lambda\ge\tau z K^\prime$ we therefore have
\begin{align*}
 -\tau z K^\prime D(\widetilde p_s)
 &\le-\lambda D(\widetilde p_s)\\
 &\le\lambda (T_z-\gamma r)-
 \lambda h\sum_i P_i\big[X+\pos{T_z-Y/z-X}\big](s).
\end{align*}
Here $D(p_0)\ge r-T_z$ and the column $j$ is frozen inside the
windows. On the two fast intervals discard the new nonpositive term,
so all previous fast estimates remain unchanged.

On the tail put $P=\delta$, $t_0=(1-\tau)P$ and
$b=\pos{\lambda-t_0}$. Then
\begin{align*}
 PX_d-\lambda X-\lambda\pos{T_z-Y/z-X}+W Y_d
 \le P-\min(t_0,\lambda)+\pos W
       -T_z\min\{b,(1-\tau)z\pos{-W}\}.
\end{align*}
Only $b>0$ and $W<0$ need proof. Use $X_d\le(1-\tau)X+\tau$ and
$Y_d\ge(1-\tau)Y$. Relative to $P-t_0$, the saving is at least
\[
 bX+\lambda\pos{T_z-Y/z-X}+(1-\tau)(-W)Y
 \ge T_z\min\{b,(1-\tau)z(-W)\},
\]
by $b\le\lambda$. This separates the saving from the adverse
history correction. Even when $A<0$, first apply this inequality
with $P=0$, then use the existing bound on $A X_d-g E_d$.
No assumption on the sign of $E_d$ enters the saving.

\paragraph{Returning the remainder to the lag.}
Use the constants and functions
\begin{gather*}
 H_*=.065,\quad D_*=.023,\quad \omega_*=D_*/H_*,\quad
 Y_0=.45,\quad Y_1=.68,\quad E_1=.013,\\
 d_0(y)=\min\{D_*,\ r\pos{y-Y_0}^2/y,\ E_1+r\pos{y-Y_1}^2/y\},\\
 e_*(y)=\begin{cases}0&y\le Y_0,\\E_1&Y_0<y\le Y_1,\\D_*&y>Y_1.\end{cases}
\end{gather*}
The symbol $D_*$ here replaces the local abbreviation $1-r$ in the
preceding price calculation. For the current band with lower endpoint
$l_0$ take $d_*=d_0(l_0)$ and $H'=d_*/\omega_*$.
These are constants on the band. Since $d_0$ is nondecreasing,
$d_*\le d_0(y(s))$. Use the auxiliary function from the $0.18875$ stage (kept in version~1.0.1)
\[
 G_{c'}(W)=(1-\omega_*)\pos W+\omega_*\pos{W+c'/\omega_*},
 \qquad 0\le c'\le D_* .
\]

\paragraph{Combining a shift with the variable cap.}
For $t\in[1/2,m]$ put $s'=\int_{1/2}^t w$ and $b_*=101/4000$.
Retain the shift $\Phi_0$ of the $0.1889$ stage (kept in version~1.0.1) and add a second option.
Define
\begin{equation}\label{eq:phi}
\begin{aligned}
 \Phi_0&=4q(s')^2+2(L-q)\big((s')^2-\pos{s'-b_*}^2\big),\\
 A_*&=\pos{q^2/2-s'-(s')^2},\\
 \Phi_1&=q\left(4s'+4(s')^2-\frac{2(1+q^2)s'}{1+2s'}\right)
           -2(L-q)\left(A_*^2-\pos{A_*-s'}^2\right),\\
 \Phi&=\max\{\Phi_0,\Phi_1\}.
\end{aligned}
\end{equation}
Take $W$ to mean the original column coefficient, before the
security shift. For $\chi=0$ let $k_z=T_z z(1-\tau)$ and define
\begin{equation}\label{eq:double}
 R_*=\min\{T_z b,\ k_z\Phi+d_*,\ k_z(\Phi+H')\}.
\end{equation}
We claim that the pointwise bound above improves to
\[
 PX_d-\lambda\max(X,T_z-Y/z)+W Y_d
 \le P-\min(t_0,\lambda)-R_*+G_{d_*}(W+\Phi).
\]
At $W=-\Phi$, the earlier estimate saves
$\min(T_z b,k_z\Phi)$ and the new positive part contributes $d_*$.
At $W=-\Phi-H'$ the earlier estimate saves
$\min(T_z b,k_z(\Phi+H'))$ and the positive part contributes zero.
These are precisely the two checks required by \eqref{eq:double}.
The left side is affine in $W$ with slope in $[0,1]$. The right side
is affine between the switches with exterior slopes zero and one,
so the inequality follows on the entire line. This includes $d_*=0$
and coincident switches. For the preliminary estimate when $\chi>0$ set $R_*=0$ and use the
security calculation instead. When $\beta\ge\kappa$ take both
prices zero, so the same bound follows from $G_{d_*}(W+\Phi)\ge\pos W$
or the security calculation as appropriate. In every case the signed
term $(A-P)X_d-gE_d$ is estimated separately.

For $\chi=0$ the total reduction $\min(t_0,\lambda)+R_*$ equals
\[
 \min\{\lambda,\ T_z\lambda+(1-T_z)t_0,\
              t_0+k_z\Phi+d_*,\ t_0+k_z(\Phi+H')\}.
\]
This is verified separately on $\lambda\le t_0$ and $\lambda>t_0$.
Its negative is convex in $\tau$ at fixed $\lambda$. Hence the
two-bill argument in Section~\ref{sec:mix-price} still applies.

\paragraph{Rational integration.}
On a closed slope interval $[l,u]$, use the lower endpoint $l$
for $z$ and for $T_z=1-r(1+1/z)$ in the reduction. The initial
multiplier charge still uses $T_u$. Monotonicity of the three
terms of \eqref{eq:double} makes this safe. Divide $[1/2,m]$ into
256 equal intervals in $t$, and evaluate \eqref{eq:phi} at their
left endpoints using $s'=(t-1/2)/(1-2(t-1/2))$. As $\Phi$ is
increasing this is an exact rational lower sum for the reduction,
and likewise for the security subtraction of $\min(\chi,\Phi)$.
Both bills use the same convention.

\paragraph{Transfer.}
Each $G_{c'}$ is nonnegative, nondecreasing and $1$-Lipschitz in
each of $W,c'$ separately. We have
\[
 G_{d_*}(W_i+\Phi)\le G_{e_*(y(v))}(W_i+\Phi)+
                         \pos{d_0(y(s))-e_*(y(v))}.
\]
The last term is paid in Section~\ref{sec:adaptive2}.
The first term uses exactly the same shift at the lag. Write
$U_*=Sy-x/2$. The next estimate gives
\[
 \int_{1/2}^m cG_{e_*}(W+\Phi)\,dt
 \le\frac{(1-\omega_*)\pos{U_*}^2+
       \omega_*\pos{U_*+e_*/\omega_*}^2}{4(1+qx)} .
\]
\subsection{Two comparison weights}
\label{sec:two-price}
We refine the preceding single-weight estimate for $\beta<\kappa$.
Throughout this subsection $M$ denotes a partial sum, distinct from
the maximum payoff $M_s$. Write
\[
 M=b_2F_2x_2+Sy+\chi_s,\qquad K'=b_1F_1x_1+M,\qquad
 M_{\max}=b_2F_2 L+S y_{\rm high}+\chi_s.
\]
For the current band fix a reference $M_0\ge0$ and a charge
$C_2\ge0$. Put
\[
 \widetilde K=b_1F_1x_1+\max\{M,M_0\},\quad
 \widetilde K_{\max}=b_1F_1 L+\max\{M_{\max},M_0\}.
\]
Use $d_i=(1-\tau_i)e_j+\tau_i v_j$ for $i=1,2$,
where $0\le\tau_2\le\tau_1\le1$. Use $d_1$ on the first fast
interval and $d_2$ on every remaining scale, including the security
comparison. The weights are fixed at the current time before
averaging. More explicitly, in the definition of $I_*$ take
$Z_{d_1}$ for each first-interval cell $k$ and $Z_{d_2}$ elsewhere.
The original lower bound holds unchanged by linearity of the
per-column inequalities. In particular each mixture is fixed
for all lags belonging to its cell, including in the double sums.
Set
\[
 \Delta=\tau_1-\tau_2,\quad h_*=\Delta b_1F_1,\quad
 T_z=1-\alpha,\quad \ell=\max\{X,T_z-Y/z\}.
\]
The proof requires
\begin{equation}\label{eq:two-feas}
 \lambda\ge z(\tau_1K'-\Delta M),\qquad
 \lambda\ge h_*,\qquad \tau_1 C_z\le\sigma.
\end{equation}
The grid width is still denoted by $h$.

\paragraph{Recomputing the lagged comparison.}
Write $\Delta X=\widehat X-X$, $\Delta Y=\widehat Y-Y$, and let
$u_k$ here denote the comparison weight on scale cell $k$.
In the expansion of the column maximum, use
$M_s=\widetilde p_s C d_i-\tau_i(\widetilde p_s Cv_j-\widetilde p_s C_j)$
in the summand with weight $g_kc_k$ and $u_k=\tau_i$.
The security term uses $d_2$. Thus the coefficient multiplying the
opposing payoff gap is $\tau_1K'-\Delta M$, which is nonnegative.
The argument of Section~\ref{sec:rebate} pays for it by
$\lambda(T_z-\gamma r)$ and subtracts $\lambda\ell$ pointwise.

For a lag in cell $i$, the coefficient of $\Delta X$ is
\[
 (1-t)g(t)u_i-\int_0^t g(v)u(v)\,dv ,
\]
where $u(v)$ denotes the piecewise constant weight.
This follows by retaining the weights in the same double sum
that gave $A$. The coefficient equals $\tau_1 A$ on the first
interval and $\tau_2 A-h_*$ elsewhere. For $\Delta Y$ the
corresponding coefficient before transfer is
\[
 h\sum_{k>i}g_k(s)c_k(s)u_k-
 u_i g_i(s)h\sum_{k<i}c_k(v)+\tau_2\chi_s .
\]
Indeed the sum with $k<i$ in the positive expansion cancels
the negative term with that same comparison column. On the
first interval this display equals
$\tau_1(W_i+\chi_s)-\Delta M$ and on the other intervals
it equals $\tau_2(W_i+\chi_s)$.
All cell replacements have the previous errors. In the double sums
the chosen columns are distributions frozen at $s$, so each
comparison payoff is bounded by one. In the row coefficient the
weight is constant throughout the cell, and the cell replacements
may be made directly on the bounded mixed payoff before expanding it.
The term involving $M_s$ is independent of the comparison until after
the adjoint calculation. No adjoint estimate is used on $u_i$.

Write $W'=W_i+\chi_s$ and leave the security subtraction of
$\chi_s$ separate. The first interval now has
\[
 A X_{d_1}+W'Y_{d_1}-gE_{d_1}-\lambda\ell-\Delta M\Delta Y.
\]
Since $\Delta Y\ge z(X-T_z)$, it suffices to replace
$\lambda$ by $\lambda_1(M)=\lambda+z\Delta M$ against $X$
in the fast comparison and to add $z\Delta M T_z$.
On the remaining intervals the expression is
\[
 A X_{d_2}+W'Y_{d_2}-gE_{d_2}-\lambda\ell-h_*\Delta X.
\]
Here $-\lambda\ell+h_*X\le-\lambda_2\ell$ with
$\lambda_2=\lambda-h_*\ge0$. Retain $-h_*\widehat X$ on
the second fast interval and discard this nonpositive term on
the tail.

\paragraph{The twelve lines.}
For one fast interval write $(\tau,\lambda',H)$ for
$(\tau_1,\lambda_1(M),0)$ or $(\tau_2,\lambda_2,h_*)$.
Set $U=(1-\tau)P-\lambda'$, $R=\pos{\tau P-H}$,
$m'=1-\tau$ and $D_*=1-r$. The required fast price is
\begin{align*}
 f(P;\tau,\lambda',H)&=-P+\max\{R+\pos U,\ QP+V_*\},\\
 V_*&=\max\left\{
 \begin{aligned}
 &R(1-q\sigma),\\
 &T_z U+R(1-q\sigma),\\
 &D_* U-m'r\sigma P+R(1-q),\\
 &U-m'\beta\sigma P+R T_z
 \end{aligned}\right\}.
\end{align*}
Each occurrence of $R$ has a nonnegative coefficient since
$\sigma\le1$. Allowing its two affine choices gives at most
twelve lines. Their maximum vanishes at $P=0$.
At $W'=0$ use $(\tau P-H)\widehat X\le R$.
At $W'=\sigma P$ the opposing-column part after subtracting its
share of $\sigma P$ satisfies
\[
 (\tau P-H)\widehat X+\tau\sigma P(\widehat Y-1)
 \le R(\widehat X+\sigma\widehat Y-\sigma).
\]
This uses $\widehat X\ge0$ and $\widehat Y\le1$.
For $X\ge T_z$, substituting the common-cut inequality of
Section~\ref{sec:mix-price} leaves a coefficient of its slack $D$
at most
\[
 R(C_z-\sigma)-m'\sigma P\le (\tau C_z-\sigma)P\le0,
\]
since $C_z\ge\sigma$. The three endpoints
$T_z,1-r,1$ give the last three displayed bounds,
using $1-q\le1-q\sigma$. For $X\le T_z$ use
$\widehat X+\sigma\widehat Y-\sigma\le1-q\sigma$.
The endpoints $0,T_z$ give the first two bounds.
The switch argument for the remaining $W'$ and the signed
correction at $W'=0$ are unchanged. Replacing $A$ by $P$ in the
fast expression is valid by nonnegativity of $X_{d_i}$.

\paragraph{Tail price and the security step.}
Use $(\tau_2,\lambda_2)$ in the tail formula of
Section~\ref{sec:rebate}, including when $A<0$ where
$(A-P)X_{d_2}-gE_{d_2}$ is charged separately.
Use $\Phi'=\pos{\Phi-\chi_s}$ in place of $\Phi$ inside the price.
For $\chi_s>0$ the two rebate caps are zero. In this case apply the
tail switch proof to $W'$ with shift $\Phi'$, and use
\[
 \pos{W_i+\chi_s+\Phi'}-\chi_s
 \le \pos{W_i+\Phi}-\min(\chi_s,\Phi).
\]
Indeed $\chi_s+\Phi'=\max(\chi_s,\Phi)$ and the positive part
is $1$-Lipschitz. The last minimum pays the same $.20\chi_s$
as before. Thus these security bands can retain the extra price
from $\Phi'$ simultaneously. The unshifted security integral and
the price with shift $\Phi'$ each use their own 256 left rectangles.

\paragraph{A reference value independent of the fast averages.}
Let $\mathcal P(M)$ denote the sum of
$\lambda(T_z-\gamma r)+b_1z\Delta M T_z$, the integrals of
the two fast prices, and the tail price integral. Impose
\begin{equation}\label{eq:two-range}
 b_1\Delta\beta\le C_2,\qquad
 \lambda+z\Delta\max(M_{\max},M_0)
 \le(1-\tau_1)F_1(1-2b_1)\quad\text{if }\Delta>0.
\end{equation}
Then
\[
 \mathcal P(M)\le\mathcal P(M_0)+C_2\pos{M_0-M}.
\]
For $\Delta=0$ the bill is independent of $M$. Otherwise throughout
the first interval $U\ge0$ for every intermediate $M$ by
\eqref{eq:two-range}. In the first fast maximum we may drop
$R$ in favor of $R+U$ and the first entry of $V_*$ in favor of
the second. Every remaining line has slope between $-1$ and
$-T_z$ in $\lambda_1$. Therefore, including the additive term,
the slope in $M$ lies between
$-b_1 z\Delta(1-T_z)=-b_1\Delta\beta$ and zero.
The finite-difference bounds hold across all changes of active line
and integrate over the fixed intervals.

\paragraph{Scaling to the realized price threshold.}
Choose $\xi$ equal to zero or to the designated band ratio,
$0\le\xi\le1$. For a proposed weight $t_1$ put
$t_2=(1-\xi)t_1$ and $N=K_0-\xi M_0>0$.
Test $0\le t_2\le t_1\le1$, $0\le\lambda\le3$,
$\lambda\ge zt_1N$, $\lambda\ge(t_1-t_2)b_1F_1$,
$t_1C_z\le\sigma$ and \eqref{eq:two-range} at the proposed weights.
With the same $\lambda$ in both bills, require
\begin{align*}
 \mathcal P(M_0;t_1,t_2)&\le0,\\
 \mathcal P(M_0;0,0)&\le CN
     \qquad\text{if }K_0<\widetilde K_{\max}.
\end{align*}
The programs also test a third weight (Section~\ref{sec:three-price}) and accept the reference bill either by the test above, by the quadratic test of Section~\ref{sec:tail-enhancement} or by the two-point test of Section~\ref{sec:three-price}; these refinements are justified there.
Use $\tau_i=\omega t_i$, where $\omega=1$ for
$\widetilde K\le K_0$ and otherwise
$\omega=N/(\widetilde K-\xi M_0)$. Since
\[
 K'-\xi M=b_1F_1x_1+(1-\xi)M
 \le\widetilde K-\xi M_0,
\]
these choices give \eqref{eq:two-feas}. All other restrictions
are preserved by scaling down both weights.
The bill at the reference value is convex in $\omega$.
The fast prices are maxima of affine functions. The tail price
is a maximum of affine functions as well, using the four-term
minimum in Section~\ref{sec:rebate} with the affine
$\lambda_2=\lambda-\omega(t_1-t_2)b_1F_1$.
Consequently the upper bill after scaling is at most
\[
 C\pos{\widetilde K-K_0}+C_2\pos{M_0-M}.
\]
Indeed in the second case
$(1-\omega)CN=C\omega(\widetilde K-K_0)$.
This payment also covers the high-slope branch with zero prices.

Keep the payment times $a(s)$ at the current time. For the
first-interval variance argument of Section~\ref{sec:boost-heads}
use $Z=\pos{\widetilde K-K_0}$. On the conditioning blocks
$M$ and $\max(M,M_0)$ are fixed, so $b_1F_1 x_1-Z$ remains
nondecreasing and the same charge $C$ to the variance suffices.
The conditional mean of $a-x_1$ is zero on these blocks, hence
the second term needs no variance charge. The final scalar payment is
\[
 x_1\left(C\pos{\widetilde K-K_0}+C_2\pos{M_0-M}\right).
\]
It is convex in each coordinate separately. In $x_1$ the first
summand is the maximum of zero and a convex quadratic on $x_1\ge0$.
In $x_2,y$ both summands are maxima of affine functions at fixed
$x_1$. Thus the curvature estimates used for the boxes do not change.

\paragraph{Closed slope intervals and exceptional lags.}
For $[l,u]$ use $\alpha(u),\beta(l)$ in the fast maximum.
The term $T_z U$ is dominated by zero when $U<0$ relative to the
entry with the same coefficient of $R$, and $R T_z$ is
nondecreasing in $T_z$. Use $l$ for $z$ in $\lambda_1(M_0)$
since the fast maximum is nonincreasing in this price. Use $u$ for
$z$ and $T_u$ in the positive additive terms. Use $l,T_l$ in the
tail reduction. For feasibility take $C_l$ in the weight restriction
and use $u,\beta(u)$ in the remaining upper tests.
Compute the fast integrals from the upper envelope of the lines
on the positive range of $P$, dividing the integral in $P$ by $2F_i$.
Every acceptance recomputes both required inequalities with rational
inputs. A split covers both closed children and an unresolved depth
limit is a failure.

The fast exception bound $1000(\epsilon_*+1/B)$ remains valid.
Before using the price, $|A|\le8$, $|W_i|\le40$, $\chi_s\le.02$,
$g\le4$, $|E_{d_i}|\le1$, $0\le\ell\le1$ and $\lambda\le3$.
The extra coefficient in absolute value is at most
$\max(M,h_*)\le 5(3/2+1/2)+.02$ since $F_i\le3$, $L<5$
and $S\le1/2$. The fast comparison bound is at least $-P-.02$
and the outside slope is at most five. Even the sum of these
absolute costs times five is less than $1000$. The transferred
expressions and the tail correction are unchanged, so no additional
projection error is required.
\subsection{Changing time coordinates and bounding the tail}\label{app:timechange}
Put $\chi_s=\chi(y(s))$. Write $\mathcal F=C\pos{\widetilde K-K_0}+C_2\pos{M_0-M}$.
Reserve the current terms
$a(s)\mathcal F$, $\mathcal S$ and $a(m-1/2)\delta$,
the tail correction, the cross term for a change of cap, and
exceptional fast terms. The remaining fast expression is
$H_1(P,W_i+\chi_s)$, with the subtracted security term already in
$\mathcal S$. On the tail it is $G_{e_*}(W_i+\Phi)$ with the cap selected
at the lag. In both move $g_kc_k$ for $k>i$ and $g_i$ from $s$ to $v$.
In $H_1$ also move all band parameters, $P$ and $\chi_s$. One $(i+1)$-block boundary
event suffices for all these changes. Before and after the change
the expressions lie in $[0,44]$, since $P\le3$ on the fast intervals,
$\pos{W_i}\le20$, $\Phi+H_*\le 3q+H_*<1$ and $4E_0<1$. Charge $440/B$.
To replace the resulting coefficient by $W(v,t)$, two missing cell
pieces cost at most $20h$ each, and the difference in $g$ costs
$160h$ before weighting. Charge $1000h$ by the Lipschitz bound.
These integrands now depend only on $v,t$. Apply the adjoint to $a(s)$
and use Lemma~\ref{lem:proj}, costing at most $44D_0$. The resulting
expression, before the tail correction, cross cost, $\delta$ and fast exceptions, is
\begin{equation}\label{eq:bulk}
 \mathcal G_0=a\mathcal F+\mathcal S+\int_0^{1/2} cH_1(P,W+\chi_s)
 +\int_{1/2}^m cG_{e_*}(W+\Phi)-\int_0^m gc(d+rc).
\end{equation}
Including the prefix and security terms, the errors so far are at
most $146D_0+936/B+1660h+.02\epsilon_*$ (the listed charges sum to $1460h$; we use the larger $1660h$, which only weakens the bound). All statements are in expectation.

\paragraph{A monotonicity fact about nested projections.} This is Lemma 7 of Wu and Peng (2026).
For any nested block averages $Q_i$ from finest to coarsest,
$c_i=Q_i f$ and $y=\sum_i p_i c_i$ with positive weights summing
to one, every bounded nondecreasing $b$ satisfies
$\E b(y)(f-y)\ge0$. To prove it put $p'_i=\sum_{j\le i}p_j$ and
$y_i=Q_i y$. Then $y_1=y$, $y_i-y_{i+1}=p'_i(c_i-c_{i+1})$ and
\[
 f-y=f-c_1+\sum_{i<\mathrm{last}}\frac{1-p'_i}{p'_i}(y_i-y_{i+1}).
\]
The first term is orthogonal to $b(y)$. Summation by parts gives a
nonnegative combination of $y-y_j$ since the coefficients decrease.
For each $j$ the expectation against $b(y)$ equals
$\E[(b(y)-b(y_j))(y-y_j)]\ge0$. Jumps are allowed.

\subsection{A causal choice among four gains}
\label{sec:adaptive2}
Temporarily number the tail cells $1,\ldots,N$ in order of increasing
window length. Use $P_i,Q_i,n_i,I_i,c_i$ with this numbering within
this subsection. Thus $n_1$ is the length of the \emph{first tail}
block. Put
\[
 p_i=S^{-1}\int_{I_i}w,\qquad
 u_i=\sum_{j\le i}p_j,\qquad
 y=\sum_i p_i c_i,\qquad Q_i a=Q_i x=c_i .
\]
The last identities follow from nesting since $x$ averages fast
projections. All expectations use uniform time, with cyclic windows
only in the proof.

\paragraph{Choice made by the algorithm.}
At the start $s_0$ of each aligned first tail block compute
\[
 \widehat y(s_0)=\sum_i\frac{p_i}{n_i}
                 \sum_{l=1}^{n_i} a(s_0-l)
\]
with negative times filled by $q$. Throughout this block use the four-way rule of the algorithm
with thresholds $\xi_1,\xi_m,\xi_2$. This requires only past primary slopes.
The extra averaging and comparison use rational
numbers and at most $O(K n_K)$ operations in the original indexing.
Put $\epsilon=10^{-5}$ and $H=\xi_2+\epsilon=.823$.
For the proof allow either adjacent label within $\epsilon$ of a
threshold, keeping the actual label whenever permitted.
Recall $J$ is the analysis label. Both $y$ and $J$ are constant on
first tail blocks. The probability
of a changed label is at most
\begin{equation}\label{eq:trigger-error}
 \epsilon_*=\frac1B+\frac{4(D_0+10h)}{S\epsilon},
 \qquad \eta_*=\frac{20hB}{S(B-1)}\le\frac{40h}{S}.
\end{equation}
Indeed the initial prefix of length equal to the largest window is
a union of whole first tail blocks, of probability $1/B$. Outside
it both the onset and current past windows agree with their cyclic
versions. The weighted mean changes from onset to current time
by at most $\sum_i 5p_i n_1/n_i\le\eta_*$ since $w\le4$ and the
lengths have ratio $B$. The weighted current past mean differs
from $y$ in mean absolute value by at most $4mD_0/S$ by the
projection estimate over all scales. Adding $\eta_*$ and applying Markov's inequality gives
\eqref{eq:trigger-error}.

On fast windows the label at the current time and the actual set
at the lag agree except on an event of probability at most
$\epsilon_*+1/B$ for each scale. The $1/B$ accounts for crossing
a first tail block boundary. Thus all fast estimates can use the
parameters of the current band, with an additional error of at most
$1000(\epsilon_*+1/B)$ in expectation. For example, before the
fast pointwise comparison the absolute values satisfy
$|A|\le8$, $|W_i|\le40$, $g\le4$, $|E_d|\le1$ and $\lambda\le3$.
The comparison bound is at least $-P\ge-8$, and the outside slope
is at most five. This suffices even on exceptional lags. The
remaining changes of time coordinate use exactly the same boundary
estimates as for a single set of parameters. In particular the
band coefficients stay measurable on the first tail partition.

\paragraph{The penalty on the tail.}
Let $E_J$ be the certified upper bound $E_0$ for label $J$,
$E_{\rm hi}$ the high-label one and $E_{\max}=\max_J E_J$.
Put $R_i(y)=0$ on bands with $A\ge0$ on the tail.
Every band with $A<0$ on the tail must be high, with lower
endpoint $M>H$. On such a band put
\[
 R_i(y)=E_{\rm hi}-
 \frac{\int_{I_i}w(t)\,{\cal E}_{*,{\rm hi}}
          (-A/w(t))\,dt}{S p_i}.
\]
These exact discounts lie in $[0,E_{\rm hi}]$ and are nondecreasing
in $y$, since $\pos{-A}$ is nondecreasing across bands.
At a shared endpoint use the first applicable band. In every overlap
of the labels the two applicable bands have $A\ge0$, hence a common zero discount.
As $w\ge1$, on a band with $A<0$ we have the useful bound
\[
 R_i(y)\le E_{\rm hi}-{\cal E}_{*,{\rm hi}}(-A).
\]
The discounts are used in the proof alone. The scalar calculation
needs only an upper bound on the integrated cost
$S(E_{\rm hi}-\sum_i p_iR_i)$, furnished by the upper sum in
$s'=\int_{1/2}^t w$ with right endpoints. No monotonicity of
rounded costs is needed.

Set $\iota(y)=\mathbf1_{\{y>H\}}$. For the separate signed tail correction we may charge, in expectation,
\begin{equation}\label{eq:tail-raw}
 S\E[y E_{J}]-S\sum_i p_i\E[a R_i(y)Q_i\iota(y)]
       +10 S E_{\max}\epsilon_*+24m E_{\max}D_0 .
\end{equation}
Indeed at a lagged time $v$ the unadjusted cost is $E_{J(v)}$
per unit of $w$, and the discount applies if $\iota(y(v))=1$,
which implies a high label. A changed label at $v$ costs at most
$2E_{\max}$ per unit of $w$ before the outside factor $a\le5$.
For each fixed lag the time $v$ is uniform. The cell integration
of the discount is valid since the lag distribution is constant on
a cell. The undiscounted term is
$S\sum_i p_i\E[E_J P_i^* a]$ by adjointness. Replacing $P_i^*a$
by $c_i$ costs at most $4mE_{\max}D_0$ and gives the first term
in \eqref{eq:tail-raw}. Replacing $P_i\iota(y)$ by $Q_i\iota(y)$
in the discount costs at most $20mE_{\max}D_0$, by applying the
projection estimate to the bounded signal $\iota(y)$.

\paragraph{Paying for a lag in the low range.}
Write $D_\delta=(m-1/2)\delta$ for the current band. Require that
\[
 b(y)=ry-\frac{\psi+D_\delta}{S}
\]
be a single nondecreasing function, in particular identical across
the applicable labels in their overlap. On each band with $A<0$ and endpoints $M,U'$, replace the
separation inequalities by the following three tests. Use
$T_0=m-1/2$ and put
\[
 \mathfrak c(t)=.4+.6 S t/T_0.
\]
Partition $[4\gamma^2,1]$ into 32 equal closed cells $[a,a']$.
With $J(a')=E_{\rm hi}-{\cal E}_{*,{\rm hi}}(-a'A)$ and
$E'_0=0,E'_1=E_1$, require on every cell
\begin{equation}\label{eq:one-pair}
 \mathfrak c(a)(1-H/M)(b(M+)-b(H))\ge J(a'),
\end{equation}
and for $j=0,1$ require
\begin{equation}\label{eq:separate}
 \mathfrak c(a)(1-Y_j/M)(b(M+)-b(Y_j))\ge
 J(a')+a'\pos{d_0(U')-E'_j}.
\end{equation}
As elsewhere the active-label expressions use their discounted
versions once that improvement is introduced.
Here $b(M+)$ uses the coefficients of this band. At any threshold
use the largest applicable $b$ value. Lower bounds for the
subtracted charge are obtained by feasible trials. 
For $A\ge0$ and $z>Y_j$ the definition of $d_0$ gives
$\pos{d_0(z)-E'_j}\le r(z-Y_j)^2/z$, covered by
$(1-Y_j/z)(b(z)-b(Y_j))$ since $\omega=0$ throughout our data
and all jumps of $b$ are nonnegative.

Both $d_0$ and $b-d_0$ are nondecreasing since each cap has
slope between zero and $r$.

Put $\xi_i=h/(Sp_i)$. Retaining the actual length of each cell,
the cross cost in Section~\ref{sec:rebate} is at most
$S\sum_i p_i\xi_i\E[a F_i(y)]$ plus $40mD_*D_0$, where within the
$i$-block
\[
 F_i(z)=\pi_0 d_0(z)+\pi_1\pos{d_0(z)-E_1},
 \quad\pi_0=Q_i{\bf1}_{y\le Y_0},\quad
 \pi_1=Q_i{\bf1}_{Y_0<y\le Y_1}.
\]
The error pays for replacing the two $P_i$ indicator averages
by $Q_i$ via Lemma~\ref{lem:proj}. The conclusion is that the scalar certificate may use
\[
 \Pi=S\left(E_J-\sum_i p_iR_i(y)\right)
\]
with its own band values of $\psi,\delta$ and the other coefficients.
Specifically, writing $J_T=\int_{1/2}^m w(c-y)^2$, one has
\begin{align*}
 &S\sum_i p_i\xi_i\E[a F_i(y)]+\E[a D_\delta]+S\E[y E_J]
       -S\sum_i p_i\E[a R_i(y)Q_i\iota(y)]-r\E J_T\\
 &\hspace{12mm}\le
 \E\big[y(D_\delta+\Pi)-\psi(x-y)\big].
\end{align*}
The additive errors of \eqref{eq:tail-raw} and the fast exceptional
lags are charged separately. No monotonicity of $E_J$ is required.

To prove the inequality, first $\E[aD_\delta]=\E[xD_\delta]$ by
first tail measurability and $\E J_T=S\E[y(x-y)]$ by nesting.
Thus we need only prove
\[
 \sum_i p_i\E[\xi_i a F_i(y)+ y R_i(y)-a R_i(y)Q_i\iota(y)]
 \le \E[b(y)(x-y)] .
\]
Put $y_i=Q_i y$ and
\[
 \widetilde y_i=\sum_{j\le i}p_j c_j/u_i
      =\left(y-\sum_{j>i}p_jc_j\right)/u_i.
\]
Within a fixed $i$-block, $y$ is an increasing affine function of
$\widetilde y_i$. The nested projection monotonicity inequality,
applied there to $a$ with weights $p_j/u_i$ for $j\le i$, gives
\[
 \E[aR_i(y)Q_i\iota(y)]\ge
 \E[\widetilde y_i R_i(y)Q_i\iota(y)].
\]
We also have $\E[(\widetilde y_i-y)R_i(y)]\ge0$. Indeed
$y_1=y$, $y_j-y_{j+1}=u_j(c_j-c_{j+1})$, whence
\[
 \widetilde y_i-y=\sum_{j<N}
     \left(\min(1/u_i,1/u_j)-1\right)(y_j-y_{j+1}).
\]
The coefficients are nonnegative and nonincreasing in $j$.
Summation by parts gives a nonnegative combination of $y-Q_j y$.
Its expectation against $R_i(y)$ is nonnegative by monotonicity,
since one can subtract $R_i(Q_j y)$ in each such product.
Consequently the $i$th difference to be bounded is at most
$\E[\widetilde y_i R_i(y)(1-Q_i\iota(y))]$.

It remains to pay for
$\sum_i p_i\E[\xi_i a F_i(y)+\widetilde y_i R_i(y)(1-Q_i\iota(y))]$.
Distribute the mass of the linear term using
\[
 v_i=.4p_i+.6h/T_0,
 \quad
 C_i=\frac{\sum_{k<i}v_k}{u_{i-1}}\quad(i>1),\qquad C_1=0 .
\]
The $v_i$ are nonnegative and sum to one. In the expansion for
$\sum_i v_i(\widetilde y_i-y)$ the coefficient of $y_j-y_{j+1}$
is $\sum_i v_i(\min(1/u_i,1/u_j)-1)$. Its drop from $j=i-1$
to $j=i$ is $(1/u_{i-1}-1/u_i)\sum_{k<i}v_k=p_i C_i/u_i$.
The final coefficient at $j=N$ is zero. Summation by parts gives
\[
 \E[b(y)(x-y)]=\sum_i\left(
 v_i\E[b(y)(x-\widetilde y_i)]+
 \frac{p_i C_i}{u_i}\E[b(y)(y-Q_i y)]\right).
\]
On each $i$-block $v_i b-p_i\xi_i F_i$ is nondecreasing, since
$v_i\ge h/S=p_i\xi_i$ by $.6S\ge T_0$, $\pi_0+\pi_1\le1$ and $b-d_0$ is
nondecreasing. Thus within-block monotonicity and
$\E[a b(y)]=\E[x b(y)]$ show that the first term pays for
replacing $a$ by $\widetilde y_i$ in the cross cost.

For $i>1$ put $s=S u_{i-1}$, the cumulative weighted length
before cell $i$. Its unweighted length is $s/(1+2s)$, so
\[
 C_i=.4+\frac{.6S}{T_0(1+2s)}=\mathfrak c(1/(1+2s)).
\]
In particular $C_i\ge \mathfrak c(2\gamma)=1$, and for every $t\in I_i$
and $a\le 1/w(t)\le a'$ as in the price tests,
$C_i\ge \mathfrak c(a)$ because $1/(1+2s)\ge 1/\sqrt{w(t)}\ge 1/w(t)$.

Draw two independent times in this block. Let $z,l$ be their
respective $y$ values and $\widetilde z\le z/u_i$ the first
value of $\widetilde y_i$. Only $z>l$ can contribute a positive
cost since $d_0(l)\le e_*(l)$ and $R_i(z)>0$ requires $z>H$.
The first block partition thus incurs no cost. For $l\le Y_0$ or
$Y_0<l\le Y_1$ apply \eqref{eq:separate} or its $A\ge0$ version.
For $Y_1<l\le H$ use \eqref{eq:one-pair} if $A<0$.
For $l>H$ there is no cost. In the applicable tests
$1-l/z$ is at least the factor checked at the band's lower
endpoint. The right sides dominate the corresponding costs at
$1/w(t)$ by monotonicity. Averaging with density $w/(Sp_i)$ on
$I_i$ gives
\[
 \widetilde z\left(\xi_i\pos{d_0(z)-e_*(l)}
              +R_i(z){\bf1}_{l\le H}\right)
 \le C_i(z-l)(b(z)-b(l))/u_i\qquad(z>l),
\]
because the weighted mean of $1/w$ equals $\xi_i$. By symmetry
the expectation of the right side over ordered pairs $z>l$ is
$C_i/u_i$ times the conditional covariance of $y$ and $b(y)$.
This pays for the remaining terms.

\subsection{Assembling the estimate}\label{app:assembling}
Combining \eqref{eq:bulk} with the preceding argument gives
\begin{align}
 \E\mathcal G&\ge-\mathcal E,\qquad
 \mathcal G=\mathcal G_0+rJ_T+y(D_\delta+\Pi)-\psi(y)(x-y),
 \label{eq:err}\\
 \mathcal E&=500D_0+5000/B+8000h+
 2000\left(2/B+4(D_0+10h)/(S\epsilon)\right)<8\cdot10^{-9}.
 \notag
\end{align}
Indeed the term with coefficient 2000 covers the fast exception
cost $1000(\epsilon_*+1/B)$, the extra $.02\epsilon_*$ in
Section~\ref{sec:security}, and the label error in
\eqref{eq:tail-raw}, since $S<1/2$, $m<1$ and $E_{\max}<1/4$.
The $D_0$ allowance also includes the two cross indicators
at cost $40mD_*D_0$. We can increase $\Pi$ to its rational upper sum.
This accounting precedes the further saving proved below. Conditioning on the
first tail blocks gives $\E\rho(y,J)(x_1-x_2)=0$. This conditioning on coarser block projections is that of Wu and Peng (2026, Lemma 7 and Section 6.1).

\paragraph{A larger shift using the unweighted integral of the slopes.}
\label{sec:triangle}
Write $s'=\int_{1/2}^t w$, $v'=\int_{1/2}^t wc$ and
$n'=\int_{1/2}^t c$. Use $C_a$ for $c(u)$ at weighted time
$a=\int_{1/2}^u w$ and put $w_a=(1+2a)^2$. Thus
\[
 v'=\int_0^{s'}C_a\,da,\qquad n'=\int_0^{s'}C_a/w_a\,da,\qquad
 W=Sy-v'-w_{s'}(x/2+n').
\]
Unlike $dv'$, the measure $dn'$ equals the integration measure
$c\,dt$ exactly. We claim
\begin{equation}\label{eq:tail-unweighted}
 Sy-x/2-2(1+qx)n'-W\ge
       \Phi+2(x-q)(s'-qn').
\end{equation}

First consider $\Phi_0$ from \eqref{eq:phi}. With $v'$ in place
of $n'$ on both sides of \eqref{eq:tail-unweighted}, the left side
equals
\[
 2x(s')^2+2x(s'-qv')+\int_0^{s'}D_a C_a\,da,
 \qquad D_a=w_{s'}/w_a-1.
\]
Subtract $2(x-q)(s'-qv')$ and decrease the first $x$ to $q$.
Using $\int_0^{s'}D_a\,da=2(s')^2$ yields
\[
 4q(s')^2+\int_0^{s'}\big[D_a(C_a-q)+2q^2(L-C_a)\big]\,da
 \ \ge\ 4q(s')^2+(L-q)\int_0^{s'}\min(D_a,2q^2)\,da.
\]
Clipping $D_a$ at the lower level $(1+2b_*)^2-1\le2q^2$
removes area $2\pos{s'-b_*}^2$, by integration from zero
to $\pos{s'-b_*}/(1+2b_*)$. This proves the estimate with
$v'$ for $\Phi_0$. Switching to $n'$ increases the difference
between the two sides by $2(1+q^2)(v'-n')\ge0$.

For the new term $\Phi_1$ use the exact identity
\[
 Sy-x/2-2(1+qx)n'-W
   =2x(s'+(s')^2-qn')+v'+(w_{s'}-2)n'.
\]
After subtracting $2(x-q)(s'-qn')$ and decreasing the coefficient
of $(s')^2$ to $2q$, the remaining expression is
\[
 2q(s'+(s')^2)+\int_0^{s'} C_a
              \left(1+\frac{w_{s'}-2-2q^2}{w_a}\right)\,da.
\]
For the constant part $C_a=q$ this equals
$q[4s'+4(s')^2-2(1+q^2)s'/(1+2s')]$.
For the excess $0\le C_a-q\le L-q$ use
\[
 \min\left(0,1+\frac{w_{s'}-2-2q^2}{w_a}\right)
 \ge \min(0,4(a-A_*)).
\]
Indeed the fraction after adding one has numerator
$4(a+a^2+s'+(s')^2-q^2/2)$ and denominator at least one.
The right side integrates to $-2(A_*^2-\pos{A_*-s'}^2)$,
giving precisely $\Phi_1$. This proves \eqref{eq:tail-unweighted}
for the larger of the two shifts.

The new shift is nondecreasing. The derivative of its first term
in $\Phi_1$ is at least $2q(1-q^2)$, and the subtracted term has
derivative at most $4(L-q)A_*\le2q(1-q^2)$ on each smooth piece,
since $A_*$ is nonincreasing. Both pieces are continuous. Also
$\Phi_0\le q+2Lb_*\le 3q$ and $\Phi_1\le3q$ since $s'\le1/2$.
These facts justify the left sums and the range bound.

Since $n'\le v'\le Ls'$, dropping the last term on the right of
\eqref{eq:tail-unweighted} and integrating in $n'$ gives
\[
 \int_{1/2}^m c\pos{W+\Phi}\,dt
 \le\frac{\pos{Sy-x/2}^2}{4(1+qx)} .
\]
The same calculation with $e_*/\omega_*$ added to the intercept
gives the second triangle of Section~\ref{sec:rebate}.
Use $\int_{1/2}^m wc^2=Sy^2+J_T$ to obtain the tail terms below.
\paragraph{Retaining slack near the start of the tail.}
\label{sec:tailcut}
Set $T_c=1.38$, $R_c=.059$, $X_c=.97$, so that
$q<X_c<T_c<L$ and $0<R_c\le ST_c$. Write
\[
 a_c=1+qx,\qquad b_c=a_c+(\min(x,X_c)-q)(1/T_c-q).
\]
For an intercept $U$ define
\begin{align*}
 \mathcal U(x,U)
 &=\int_0^{R_c}\pos{U-2b_c v}\,dv
      +\int_{R_c}^\infty\pos{U-2a_c v}\,dv\\
 &=\frac{\pos U^2-\pos{U-2b_cR_c}^2}{4b_c}
       +\frac{\pos{U-2a_cR_c}^2}{4a_c}.
\end{align*}
This is jointly convex in $(x,U)$. Indeed $b_c$ is concave and
$a_c$ is affine, so both integrands are convex on fixed integration
domains. Both denominators are positive.

The preceding replacement of $x$ by $q$ left unused at least
$2(\min(x,X_c)-q)(s'-qn')$ of the slack. For $n'\le R_c$ we have
\[
 s'\ge \frac{n'}{T_c}-\frac1{T_c}
          \int_0^{n'/T_c}\pos{C_z-T_c}\,dz .
\]
This holds immediately for $s'\ge n'/T_c$. Otherwise use $n'\le v'$ and integrate
$C_z\le T_c+\pos{C_z-T_c}$ up to $s'$ and enlarge the last integral.
The upper limit $n'/T_c$ lies in $[0,S]$. Thus for any additive shift
$\Delta$ and $U=Sy-x/2+\Delta$, the bound for $W+\Phi+\Delta$
on this initial range becomes
\[
 U-2b_cn'+\frac{2(X_c-q)}{T_c}
        \int_0^{n'/T_c}\pos{C_z-T_c}\,dz .
\]
For $n'>R_c$ retain $U-2a_cn'$. Take positive parts and use
$c\,dt=dn'$. Extending the two nonnegative integrands over their
full ranges gives $\mathcal U(x,U)$ plus the integral of the error
over $0\le n'\le R_c$.

For each fixed $z$ in a tail cell $i$, nesting gives $C_z=Q_i x$.
Consequently $\E\pos{C_z-T_c}\le\E\pos{x-T_c}$ by Jensen's
inequality. Integrating the error bound in expectation yields
$(X_c-q)(R_c/T_c)^2\E\pos{x-T_c}$. It is independent of the
intercept, so the two weights summing to one incur this charge once.
With $U_*=Sy-x/2$ we obtain
\begin{align*}
 \E\int_{1/2}^m cG_{e_*}(W+\Phi)\,dt
 &\le \E\Big[(1-\omega_*)\mathcal U(x,U_*)
            +\omega_*\mathcal U(x,U_*+e_*/\omega_*)\\
 &\hspace{26mm} +(X_c-q)(R_c/T_c)^2\pos{x-T_c}\Big].
\end{align*}
The expectation here is over all times. In particular the scalar
certificate includes the charge on every band.
\subsection{A continuous saving for each lag}
\label{sec:joint-discount}
We keep track of the same response at two different window lengths.
A single cutoff on its parameter discards information about
the favourable and unfavourable cases. Here the saving varies
continuously and uses more of the short windows.
Initially call the two largest gain labels active. The following constants
refer to the analysis label of each lag, with the smaller of the
two active gains called intermediate and the larger called high.
\[
\begin{array}{c|ccccccc}
 V&\sigma_0& K_c&w_0&w_1&\ell_c&\lambda_c&c_0\\ \hline
 .045&.66&.417&.0229&.023&.00361&.201&.73\\
 .075&.789&.39&.0999&.100&.009&.266&.68
\end{array}
\]
Use $\varepsilon_c=.009$ on the intermediate label and $.016$ on
the high label. Use $h_c=.356$ on the intermediate label and $.48$ on the high label.
At a time $v$ with active analysis label define
\[
 e=r(b_v-q),\qquad
 \ell(e)=\min\{\ell_c,\lambda_c\pos{V-e}\}.
\]
For now use zero for the saving on every other label. On
page~\pageref{sec:double-active} we extend the argument to the
second label on its first interval only.
Use $\kappa_1$ as the common branch threshold. Within fast
interval $i$ write $\kappa,Q,\sigma$ for its own values, as justified
in Section~\ref{sec:tail-enhancement}. All fast history constants in this section, including $E_0$, are
the original fast history constants of the band.

\paragraph{Checks on constants.}
The last inequality in the following display and its verification
apply as written to the intermediate label. On the high label
replace just that inequality by the sharper estimate on
page~\pageref{sec:zero-improved}. For every active band check $\min(F_1,F_2)\ge .1$,
$0<\varepsilon_c<r-C$ and
\begin{align*}
 \kappa&\le K_c,\qquad
 \ell_c\le \min\big\{w_0(B_V-K_c),\ w_0(1-K_c-\eta)-E_0\big\},\\
 \ell(e)&\le h_c\Theta(e)(q+e),\\
 \ell(e)&\le \Theta(e)\left(q+e-
                         \frac{K_c(q+e/r)}{1-\Theta(e)}\right),
                       \qquad 0\le e\le V .
\end{align*}
Let $e_\times=V-\ell_c/\lambda_c>0$.
On $[0,e_\times]$ the first right hand side involving $\Theta$
is nonincreasing. On $[e_\times,V)$ its ratio to $V-e$ is bounded
below by $h_c(q+e/r)/\sigma_0$, increasing. Thus test the
corresponding bounds at $e_\times$.
For the last inequality split each of the two intervals into
$128$ closed cells. On $[l,u]$ the bracket is at least
\[
 Z=q+u-K_c(q+u/r)/(1-\Theta(l)),
\]
because $K_c>r$ and $\Theta$ is nonincreasing. Before $e_\times$
test $\Theta(u) Z\ge\ell_c$.
On the second interval divide by $V-e$ and test
$(q+l/r)Z\ge \lambda_c\sigma_0(q+u)$, using
$\Theta(e)/(V-e)\ge(q+e/r)/(\sigma_0(q+e))$.
At $V$ the inequality holds by equality.

\paragraph{The payment on the tail.}
Set $p_e(t')=e((1+t')\Theta(e)-t')/q$ for $0\le e\le V$.
For each active label replace the tail cost by
\begin{align*}
 {\cal E}^\circ(t')&=\max_{0\le e\le V}\pos{p_e(t')-c_0\ell(e)}\\
 &=\max\left\{0,\
 {\cal E}_*(t')-c_0\ell_c,\
 \max_{0\le e\le V}\big(p_e(t')-c_0\lambda_c(V-e)\big)
 \right\}.
\end{align*}
Since $p_e$ is nonincreasing in $t'$, so is the resulting function.
The two branch maxima can be checked as before because the
extra terms are affine in $e$. For the second branch add
$c_0\lambda_c$ to the derivative used in the tangent bound.
For an active lag with correct analysis label the signed correction
of Section~\ref{sec:high-price} now satisfies
\[
 (A-P)X_d-gE_d\le
 g\left({\cal E}^\circ(\pos{-A}/g)+c_0\ell(e)\right).
\]
Indeed if the correction is positive it is bounded by
$g p_e(\pos{-A}/g)$, and $e>V$ yields no positive correction.

For the intermediate label replace its initial lag charge $E_J$
in Section~\ref{sec:adaptive2} by a certified upper bound on
$\mathcal E^\circ(0)$ for its own gain. Its bands satisfy $A\ge0$
on the tail. The lag charge then suffices even when a current
band of a different label has $A<0$ because $p_e(t')\le p_e(0)$.
For the high label use a certified upper bound
$E_{\rm hi}^\circ$ on $\mathcal E^\circ(0)$ in place of $E_{\rm hi}$,
and use $\mathcal E^\circ$ in the definition of $R_i$.
The new $R_i$ are nonnegative and nondecreasing just as before.
Recheck \eqref{eq:one-pair} and \eqref{eq:separate} with
$J(a')=E_{\rm hi}^\circ-{\cal E}^\circ(-a'A)$ at the upper
endpoint of each of the same 32 cells $[a,a']$ of $[4\gamma^2,1]$. Use $\Pi^\circ$ for the right endpoint
upper sum of $\mathcal E^\circ$ over the same $128$ bins.
None of the fast history constants is changed.
In the undiscounted contribution of \eqref{eq:tail-raw}
carry $c_0\ell(e)$ at the lag as well. The total lag coefficient
is now bounded by $\max(E_{\max},\max_{J\ {\rm active}}(E_J^\circ+c_0\ell_c))$,
which is less than $1/4$ by the rational checks. This larger bound
can be used for every occurrence of $E_{\max}$ in the error
charges without exceeding \eqref{eq:err}. The adjoint transfer of
the extra coefficient gives $S\E[y c_0\ell(e)]$. The resulting
tail contribution is $y\Pi^\circ+S y c_0\ell(e)$ on active bands.

\paragraph{The saving on a fast interval.}
Suppose the current and lagged active labels and the bands agree,
the actual gain at the lag agrees with that label and $W\ge w_0 g$.
Here $\chi_s=0$. The achievable saving against the fast upper
bound $H_1(P,W)+f$ is
\begin{equation}\label{eq:discount-mesh}
 \ell(e)\,g\,h_c^*(P/g),\qquad h_c^*(t)=\min\{1,(1-t)/h_c\}.
\end{equation}
Only $0\le e<V$ needs proof. Replace $A$ by $P$ in the fast
payoff term. Excluding $WY_d-gE_d$ denote what remains by $T$.
For high transposed slopes $T=PX_d$, $f=0$ and the comparison
column is $j$. Otherwise $T=PX_d-\lambda'X-H\widehat X$
as in Section~\ref{sec:two-price}, keeping the separate additive
term at the current time. In both cases $T\le P+f$ by the price
at zero.

Write $\theta=\Theta(e)$, $b=q+e/r$, $w=1-Y_0$ and
$D=X'-X_0$ against the chosen comparison column. Thus
$D\ge b(B_e-w)$ and $1-Y_d\ge (1-\theta)w$.
If $E_d<0$, then $B_e\le w\le1$, and the slack above
$T+WY_d-gE_d$ is at least
\[
 W((1-\theta)w-\kappa)-g\theta b(w-B_e).
\]
This affine lower bound is at least $g\ell_c$ at both endpoints
by $(1-\theta)B_e\ge B_V$ and $\theta b(1-B_e)\le E_0$.
If $E_d\ge0$ and $w\ge B_e$, the bound at zero similarly
gives at least $W(B_V-\kappa)$. Both suffice for
\eqref{eq:discount-mesh}.

Assume $E_d\ge0$ and $w\le B_e$. For $\beta<\kappa_1$ the low
price bounds $T+WY_d$ by $H_0+f$. For $\beta\ge\kappa_1$ and
$\alpha\ge Q$ the transposed cut on the stored row gives the
same conclusion with $f=0$. Hence the slack is at least
\[
 g\theta b(B_e-w)+W\pos{(1-\theta)w-\kappa}.
\]
Its minimum is bounded below by the minimum of its values at
$w=\kappa/(1-\theta)$ and $w=B_e$. Both values are at least
$g\ell(e)$ by the checks on constants.

It remains to treat $\beta\ge\kappa_1$ and $\alpha<Q$. In this
case $\sigma>1/z$ and $\beta>rQ/(Q-r)\ge B_V$.
The slack is at least
\[
 (g-P)\theta D+
 P(1-X_0)+W(1-Y)-\kappa\min(W,\sigma P).
\]
At $W=\sigma P$ the last three terms are at least
$\sigma P(B_V-\kappa)w/B_e$. Indeed in the two affine bounds
in Section~\ref{sec:high-price} for
$1-X_0+\sigma(1-Y)$ select the line that reaches $Q$ at zero.
At $w=B_e$ the first line is at least $\sigma B_V$ by
$\beta\ge B_V$, $B_e\ge B_V$, and the second is also at least
$\alpha+(\sigma-1/z)B_V\ge \sigma B_V$. This proves the assertion
by interpolation. At $W=0$ the three terms are nonnegative.
For $W\ge\sigma P$ their slope is $1-Y\ge (1-\theta)w
\ge (B_V-\kappa)w/B_e$. Consequently for every $W\ge0$ we
may lower bound the full slack by
\[
 (g-P)\theta(q+e)(1-w/B_e)+W(B_V-\kappa)w/B_e.
\]
Its values at zero and $B_e$ give \eqref{eq:discount-mesh}.
This argument precedes replacement of realized prices by their
reference values.

\paragraph{Transfer.}
On a fast cell choose only the subtraction in
\eqref{eq:discount-mesh} evaluated at the lag, multiplied by
$\mathbf1_{\{W(v,t)\ge w_1 g(v,t)\}}$.
Outside the $(i+1)$-block boundary event the coarser projections
and band parameters agree. The two missing cell pieces then give
$|W_i(s,v)-W(v,t)|\le40h$.
The indicator implies the earlier hypothesis because
$40h\le.1(w_1-w_0)$.
On exceptional labels and boundary events the attempted subtraction
is less than $.03$ before multiplication by $a\le5$.
Allow $.15(1/B+\epsilon_*)$ and $.03D_0$ for this exception
and the adjoint replacement. Both fit in \eqref{eq:err}.
The outside factor is now $c$ as in \eqref{eq:bulk}.

\paragraph{Using a portion of the first variance.}
On active bands set
$m_i=\min\{b_i x_i,(o_i-w_1)/2\}$ and
$A_2=(1-b_1)F_2-b_1F_1$. The selected prefix of interval $i$
has $c$-mass $\pos{m_i}$ by $(W/F_i)'=-2c$.
On the second interval the multiplier $h_c^*(P/F_2)$ is at least
$\min(1,(1-A_2/F_2)/h_c)$.
On the first it equals $H(l)=\min(1,2l/h_c)$ at local time $l$.
Let $\bar H=b_1^{-1}\int_0^{b_1}H$,
$H_{\max}=H(b_1)$ and $V_H=\int_0^{b_1}(H-\bar H)^2$.
These are rational by integrating the two affine pieces.
Define the concave minorants
\[
 \mathcal C_1=F_1\left(\bar H b_1 x_1-H_{\max}(b_1x_1-m_1)
              -\frac{\ell_c V_H}{4\varepsilon_c}\right),\qquad
 \mathcal C_2=F_2\min\{1,(1-A_2/F_2)/h_c\}m_2.
\]
Indeed the unselected first mass costs at most
$H_{\max}(b_1x_1-m_1)$. On the full interval Young's inequality
bounds the remaining signed term by
\[
 -\ell(e)\int_0^{b_1}(c-x_1)(H-\bar H)
 \le\varepsilon_c\int_0^{b_1}(c-x_1)^2+
                   \ell(e)\ell_c V_H/(4\varepsilon_c).
\]
Thus in the subsequent fast calculation use
$R_1^*=r-C-\varepsilon_c$ on active bands, retaining $r$ on the
mean square. The other variance rate stays unchanged. Combining
the lag payments using $0\le\ell(e)\le\ell_c$ now gives
\begin{equation}\label{eq:discount-final}
 y\Pi\quad\longmapsto\quad
 y\Pi^\circ+\ell_c\pos{S c_0y-\mathcal C_1-\mathcal C_2}
\end{equation}
only on active bands. The last expression is separately convex in
the means. In particular the interpolation curvature allowances
are unchanged.
\paragraph{Keeping the last switch line on the high label.}
\label{sec:zero-improved}
Replace only the last scalar test involving $\Theta$
in Section~\ref{sec:joint-discount} on this label.
Require $q<\kappa_2\le\kappa_1\le K_c$ and
$.77\le\sigma_1\le\sigma_2\le1$.
Write $a=1-\Theta(e)$, $d=q+e$ and $b=q+e/r$,
so $B_e=d/b$. In every accepted price interval
on this label impose $t_2\le .135$ whenever $t_1>t_2$.
This suffices also for the scaled weights.

Only the case $0\le w\le B_e$ with either $\beta<\kappa_1$
or $\alpha\ge Q$ needs to be changed. On the low transposed branch
write $m'=1-\tau$, $U=m'P-\lambda'$, $R=\pos{\tau P-H}$,
$s=R/P$ for $P>0$ and $s=\tau$ otherwise. Set
\begin{align*}
  D_*&=\min\{Q-q\sigma,\pos{Q-m'\beta\sigma-s\alpha}\},\\
  K'&=\kappa-D_*/\sigma
          =\max\{q,\min(\kappa,m'\beta+s\alpha/\sigma)\}.
\end{align*}
Here $D_*$ and $K'$ are local to this proof. Retain the
last line of $V_*$ from Section~\ref{sec:two-price} as well
as the lines at $0$ and $T_z$. Using $T\le U X+R\widehat X$ gives
\[
 P+f-T\ \ge\ R(1-\widehat X)-UX+
   \max\{U+P D_*,\ QP-q\sigma R+T_z\pos U\}.
\]
Indeed $R+U$ is covered by the price at zero, and
$U+R+P(Q-m'\beta\sigma-s\alpha)$ by the last switch line.

If $X\le T_z$, use the second term in the maximum.
Otherwise use the convex combination with weights $1-v,v$,
where $v=(1-X)/\alpha$. This yields
\[
 P+f-T\ge R(1-\widehat X)+
 P\left[D_*+(Q-q\sigma s-D_*)\min\{1,(1-X)/\alpha\}\right].
\]
The second coefficient is at least $(1-s)\sigma K'$ by $K'\ge q$.
For each column, \eqref{eq:delta2} and $X'\le1$
give $1-X\ge a\pos{d-bw_j}$ with $w_j=1-Y_0$ for that column.
Take bounds $A_*\ge\alpha$, $K\ge K'$ and $0<M\le m'/(1-s)$
for $P>0$, with $A_*\ge q+V$, $K\le K_c$.
The slope restriction below ensures $\tau<1$.
Since $\sigma K'\le Q\le A_*$, the two column contributions above
give at least
\[
 P D_*+P\sigma K'\frac{a}{A_*}
     \left((1-s)\pos{d-bw_j}+s\pos{d-bw_{\widehat j}}\right).
\]
Here $w=m'w_j+\tau w_{\widehat j}$. Since $s\le\tau$,
the weighted mean deficit with weights $1-s,s$ is at most $w/M$.
Thus
\[
 P+f-T\ge P\left[Q-\sigma K'\left(1-
               (a/A_*)\pos{d-bw/M}\right)\right].
\]
For $P=0$ this follows directly from the zero price.
For the high transposed branch with $\alpha\ge Q$ the final
inequality holds directly using $P-T=P(1-X)$,
$K'=\kappa$, $K=K_c$, $M=1$ and $A_*=.35\ge q+V$.
In this case no bound on $\alpha$ is needed.

\paragraph{Uniform bounds on the low branch.}
Take $\sigma_{\min}=.77$. Check
$r<.35\le r K_c/(K_c-r)$, $\sigma_{\min} r\le .35-r$
and $q+V<.35$.
Then $.35\le\alpha\le1$ by $\beta<\kappa_1$ and $z\ge q$.
Put $h'=\tau-s$. If $H=0$ then $h'=0$.
Otherwise $0\le h'\le\tau\le.135$.
For $h'=0$ take $M\le1$. For $h'>0$ we may take
$M\le .865/(.865+h')$.
The slope comparison $\tau C_z\le\sigma$ implies
$\tau\le\sigma r^2/(\alpha(\alpha-r))<1$.
On this branch $\sigma z\le1$ by Section~\ref{sec:tail-enhancement},
so $\alpha/\sigma\ge z\alpha=\beta$. Using this and $\sigma\le1$ gives
\[
 m'\beta+s\alpha/\sigma
 \le r(1+2u-\sigma_{\min}u^2)-\alpha h',
 \qquad u=\frac r{\alpha-r}.
\]
Indeed the left side equals $\beta+\tau(\alpha/\sigma-\beta)-
h'\alpha/\sigma$ and $\beta=r(1+u)$.
The right side is nonincreasing in $\alpha$ since
$\sigma_{\min}u\le1$. Cover the two variables by rectangles
\[
 [l,l+.02]\times[j,j+.045],\quad
 l=.35+.02i\ (0\le i\le32),\quad j\in\{0,.045,.09\}.
\]
Take $A_*=l+.02$, $M=.865/(.910+j)$,
and $K$ equal to the right side at $(l,j)$ clipped to $[q,K_c]$.

\paragraph{Final one-dimensional check.}
Combine the previous switch price with the new zero estimate.
The lower bound for slack is
\[
 g\theta(d-bw)+
 \pos{Waw+P\left[Q-\sigma K'\left(1-
 (a/A_*)\pos{d-bw/M}\right)\right]-\kappa\min(W,\sigma P)}.
\]
At the given $P$, freeze its bracketed coefficient $c_*\in[0,Q]$.
Then $Pc_*-\kappa\min(W,\sigma P)\ge(W/\sigma)(c_*-Q)$
by considering both sides of $W=\sigma P$. Replace $K'$
by its upper bound $K$. Dividing by $g$ gives
\[
 \theta(d-bw)+w_0\pos{aw+(Ka/A_*)\pos{d-bw/M}-K}.
\]
Require $aMB_e\ge K$. On $0\le w\le MB_e$ the two possible minima
occur at the switch $w=MB_e t_*$ and at $w=MB_e$, where
\[
 t_*=\frac{K(1/a-d/A_*)}{MB_e-Kd/A_*}.
\]
Indeed the expression decreases up to the switch and is affine
thereafter. Between $MB_e$ and $B_e$ it is affine again,
and the bound at $B_e$ suffices by $aB_e\ge B_V$.
The new tests are therefore
\[
 0<t_*\le1,\qquad
 \theta d(1-Mt_*)\ge\ell(e),\qquad
 (1-M)\theta d+w_0(aMB_e-K)\ge\ell(e).
\]
For each closed cell $[l,u]$ use $a_l=1-\Theta(l)$ and $B_u$ as
lower bounds and bound $t_*$ from above by
$K(1/a_l-(q+l)/A_*)/(MB_u-K(q+u)/A_*)$, checking positivity
of the denominator.
Use $\Theta(u)(q+u)$ as a lower bound for $\theta d$ and $\ell(l)$
as an upper bound for the right side. In the switch test on the
descending part divide by $V-e$ and use
$\theta d/(V-e)\ge(q+l/r)/\sigma_0$ for $e<V$.
At $V$ that test holds by equality.
All other cases and the subsequent transfer are unchanged.
\paragraph{An exact integral across the zero crossing.}
\label{sec:exact-ramp}
Retain the fast constant $E_0$ on the high label and write
$p(e)=p_e(0)$ for $0\le e\le V$, extending by zero for $e>V$.
Use the four points $t\in\{.052,.060,.068,V\}$, with the
left derivative at $V$. Put
\[
 k_t=-p'(t)/\lambda_c,\qquad
 a_t=E_0-p(t)-p'(t)(V-t),\qquad
 D(l)=\max\{0,\max_t(a_t-k_tl)\}.
\]
Require $0<t\le V$, $2t\ge V-rq$ and
$0<a_t\le\min(E_0,k_t\ell_c)$, $a_t<.014$.
Then $k_t>0$ and
$E_0-p(e)\ge D(\ell(e))$ on the entire half-line.
Indeed $E_0$ bounds $p$ on $[0,V]$. Where $\ell=\ell_c$ all
the lines are nonpositive. Where $\ell=\lambda_c(V-e)$ use
the upper tangent of the concave function $p$ at each $t$.
For $e>V$ use $E_0\ge a_t$.

Let $u=W/F_2$, $\zeta=1-\kappa_2-\eta$, $s=E_0/\zeta$.
Check $0<s<.033$ and $F_2E_0<.03$.
The available saving on interval two is at least
\[
 F_2 D(\ell(e))R(u),\qquad R(u)=\min(1,\pos{1-u/s}).
\]
For $u\le0$ the zero price bounds $T$ by $P+f$, the term
$WY_d$ is nonpositive, $-E_d\le p(e)$, and $H_1=P+F_2E_0$.
For $u\ge s$ there is nothing to show.
On $[0,s]$ the difference of $H_1$ and $H_0$ equals $F_2E_0R(u)$.
When $E_d\ge0$ the $H_0$ price therefore suffices. When $E_d<0$,
add $E_0R(u)$ to the normalized affine lower bound in $w$ used
for \eqref{eq:discount-mesh}. At $w=B_e$ the sum is at least
$u(B_V-\kappa_2)+E_0R(u)$, and at $w=1$ it is at least
$u\zeta-p(e)+E_0R(u)=E_0-p(e)$. These prove the bound.
The new weight and the positive variable threshold below are
disjoint at the lag. Its slope as a function of $W$, including
the factors $F_2 D$, has magnitude at most $E_0/s=\zeta\le1$.
Thus transferring it in $W$ costs at most $5\cdot40h=200h$,
within \eqref{eq:err}. Label and adjoint charges are unchanged.

Define $e_2=o_2-2b_2x_2$ and
\[
 G(u)=u-\frac{\pos{u}^2-\pos{u-s}^2}{2s},\qquad
 N=\frac{G(o_2)-G(e_2)}{2}.
\]
Then $G'=R$ and $u'=-2c$, so $N$ is the exact nonnegative
integral of $c R(u)$ over the second interval. For
$Z=S c_0 y-\mathcal C_1-\mathcal C_2$ we can replace
$\ell_c\pos Z$ in \eqref{eq:discount-final} by
\[
 \max_{l\in\mathcal V}\{lZ-F_2 D(l)N\},
\]
where $\mathcal V$ consists of the endpoints and all interior
breakpoints of $D$. The expression is affine between these points.
One verifier computes the envelope by ordering its slopes.
The other enumerates all pairwise intersections and checks for
activity.

The interpolation allowance stays unchanged, although one endpoint
of the new term can contribute negative curvature. Fix a vertex $l$.
The term $-F_2 D(l) G(o_2)/2$ is convex.
The term $F_2 D(l)G(e_2)/2$ has zero second derivative outside
$(0,s)$ in $e_2$, and inside it the derivative of order two is
$-F_2 D(l)/(2s)\ge-F_2\zeta/2$.
On this very interval the original term
$-F_2\zeta\pos{e_2-s}^2/4$ has zero curvature.
The two terms together therefore use at most the original
$F_2\zeta/2$ allowance. All first derivatives agree at the joins.
Adding the curvature compensation before taking the maximum over
vertices preserves separate convexity. Each choice of prefix
and of price is still fixed over a whole box before minimizing
the certified upper bounds.
\paragraph{A two-sided saving on an initial interval.}
\label{sec:price-prefix}
On the high label we now give four more options for $\mathcal C_1$,
each valid over an entire interpolation box.
The switch comparison leaves extra slack when the realized
ratio $W/P$ is far from $\sigma$. Let $p=P/g$ and $v=W/g$
locally, with $v\ge w_0$. On the first fast interval,
for any $\lambda\in\{2,4,6,-3/2\}$ we may replace $h_c^*(p)$ in
\eqref{eq:discount-mesh} by
\[
   \min\{1,\max(1-p,\,1-p+\lambda(\sigma p-v))/h_c\}.
\]
Check $6\eta\sigma\le1$, $\lambda_0(q+V/r)\le1$ and
$(\sigma+h_c/\lambda_0)\eta L\le1$ with $\lambda_0=3/2$.
The enlarged factor still lies in $[0,1]$.
All previous cases already saved $g\ell(e)$ except the one with
$\alpha<Q$, $\beta\ge\kappa_1$, $0\le w\le B_e$ and $E_d\ge0$.
Here $z>r/(Q-r)\ge1/(q+V/r)\ge\lambda_0$,
$\beta\ge B_V\ge\lambda_0(q+e)$.
Write $d=q+e$ locally.

First suppose $v\le\sigma p$. In the earlier interpolation at
$W=0$, keep $P(1-X_0)\ge P d(1-w/B_e)$.
It adds $g(p-v/\sigma)d(1-w/B_e)$ to the former slack.
For $0<\lambda\le6$ this is at least
$g\theta d\lambda(\sigma p-v)(1-w/B_e)$.

For $v\ge\sigma p$ take $\lambda=-\lambda_0$. When $p=0$
the payment was already full. Otherwise first consider
$W=\xi P$ with $\sigma\le\xi\le\sigma+h_c/\lambda_0$.
Use the two lines for $1-X_0+\xi(1-Y)$
from Section~\ref{sec:high-price}, valid since $\xi\theta z\le1$.
At $w=0$ the line chosen for $\sigma$ is at least
$Q+(\xi-\sigma)\theta\lambda_0 d$, since the two intercepts
have slopes $\theta\beta$ and $\theta z d$ in $\xi$.
At $w=B_e$ both lines are at least $\xi B_V$ by
$\beta,B_e\ge B_V$ and $\xi>1/z$.
Subtracting $Q$ at both ends and interpolating gives slack
divided by $g$ at least
\[
  \theta d\left(1-p+\lambda_0(v-\sigma p)\right)(1-w/B_e)
       +v(B_V-\kappa)w/B_e .
\]
At the upper endpoint the first coefficient in parentheses is
$1-p+h_cp\ge h_c$. For greater $W$ retain this coefficient
and increase the last term by the slope bound
$1-Y\ge(1-\theta)w\ge(B_V-\kappa)w/B_e$.
In both directions the claims follow by $\ell(e)\le h_c\theta d$
and $\ell(e)\le w_0(B_V-\kappa)$.

\paragraph{Transfer and variance.}
Choose the factor at the lag, reducing
$\lambda(\sigma p-v)$ by $|\lambda|10^{-12}$ before taking
the maximum. The transfer proof of Section~\ref{sec:joint-discount}
applies since $40h\le .1\cdot10^{-12}$. The charge still uses
only $W/F_1\ge w_1$ on this interval and is bounded by the
previous allowance. Write $b=b_1$, $\mu=x_1$ and set
\[
  T_0=\min(b,h_c)/2,\qquad U(t)=\int_0^t(c-\mu),\qquad
  V_c=\int_0^b(c-\mu)^2 .
\]
In this paragraph $t$ is local first-interval time. Then
$p=1-2t$ and $v=o_1-2\mu t-2U(t)$ at the lag.
For $0\le t\le T_0$ the adjusted factor is bounded below by
\[
  C-\frac{2|\lambda|}{h_c}\pos{-\operatorname{sgn}(\lambda)U(t)},
 \quad C=\min\left\{1,\ \min_{t\in\{0,T_0\}}
 \frac{2t+\lambda[\sigma-o_1+2t(\mu-\sigma)]-|\lambda|10^{-12}}{h_c}
 \right\}.
\]
This uses affinity of the expression with $U$ deleted.
On the remainder use $H(t)=\min(1,2t/h_c)$ as before.
Let $J=\int_{T_0}^b H$, $m_H=J/(b-T_0)$,
$V_*=\int_{T_0}^b(H-m_H)^2$ and $D=T_0(b-T_0)/b$.
The centered squared norm for the function equal to $C$ then $H$
is $V_*+D(C-m_H)^2$. Since $C\le1$ it is at most
\[
  V_0=V_*+D\left[(1-m_H)^2+\pos{m_H-C}^2\right].
\]
Hence its integral against $c$ is at least
$\mu(J+T_0C)-\sqrt{V_0V_c}$.

For the additional term put $s=-\operatorname{sgn}(\lambda)$.
Cauchy--Schwarz with the centered prefix indicator gives
$|U(t)|\le\sqrt{t(1-t/b)V_c}$. Using $U'=c-\mu$ and
integrating the derivative of $\pos{sU}^2$ gives
\begin{align*}
  \int_0^{T_0}c\pos{sU}
  &=\mu\int_0^{T_0}\pos{sU}+\tfrac{s}{2}\pos{sU(T_0)}^2\\
  &\le \mu T_0\sqrt{(T_0/2-T_0^2/(3b))V_c}
             +\tfrac12\pos s D V_c .
\end{align*}
The first summand uses Cauchy--Schwarz in $t$ once more.
Unselected mass costs at most $b\mu-m_1$ as the factor is at most one.
Use $(u+v)^2\le3u^2+3v^2/2$ on the coefficients of $\sqrt{V_c}$,
then Young's inequality as before. Thus we can replace $\mathcal C_1$ by
\begin{align*}
 \mathcal C_{1,\lambda}
   &=F_1\left[\mu(J+T_0 C)-(b\mu-m_1)
     -\frac{\ell_c}{4\epsilon'}\left(3V_0+
       \left(\frac{\lambda T_0\mu}{h_c}\right)^2
       T_0(3-2T_0/b)\right)\right],\\
 \epsilon'&=\varepsilon_c-\ell_c\pos{-\lambda}D/h_c>0 .
\end{align*}
The removed variance rate remains $\varepsilon_c$. Both verifiers
check positivity and use rational integrals of the two affine pieces.

For interpolation $C$ is a minimum of affine functions, hence
$V_0$ is convex. Each affine piece of $C$ has slope in $\mu$
at most $\lambda_0 b/h_c$ since $2T_0\le b$.
For fixed $\mu$ the product $\mu C$ is concave in $x_2,y$,
and $\mu C-\lambda_0 b\mu^2/h_c$ is concave in $\mu\ge0$
as the minimum of concave quadratics.
Accordingly add $3 F_1\ell_c T_0 b/h_c$ to the first curvature
allowance on this label. Use the same two options for negative $W$
with each of the five choices of $\mathcal C_1$, interpolating
each over the whole box before taking the best upper bound.
The choice among these factors can be made at the lag by using the
first containing interpolation box and the least certified upper bound
on that box. This is a bounded test of lag variables. The adjoint
transfer estimates apply without any continuity assumption on the choice.
\subsection{Integrating the moving switch on the first interval}
\label{sec:integrated}
On the high label, fixing the multiplier $-3/2$ lets us retain
the dependence on the cumulative mass exactly. The calculation
below removes the need to bound its absolute value at every time.
The same charge and curvature allowances suffice.

Use local notation $b=b_1$, $x=x_1$, $h_*=h_c$, $M=b\bar H$,
$k=3/(2h_*)$, $\nu=1/h_*+k\sigma$, and $w(t)=\int_0^t c$.
For each
\[
 a\in\{.04,.065,.09,.12,.15,.175\},\qquad 0<a<\min(b,h_*/2),
\]
set
\[
 O_*=\sigma+\frac{1-2a\pos{\nu-kq}}{k},\qquad
 O=\min(o_1,O_*)-10^{-12}.
\]
For $0\le t\le a$ the factor available on the selected part is at least
\[
 G_a(t)=2\nu t+k(O-\sigma-2w(t)).
\]
Indeed $w(t)\ge qt$ gives $G_a\le1$. Substitution of $p=1-2t$ and
$v=o_1-2w(t)$ into the adjusted factor of Section~\ref{sec:price-prefix}
gives the other required inequality, including its transfer loss.
For $a<t\le b$ use $H(t)$ as before. Dropping any unselected part
costs at most $bx-m_1$, since neither minorant exceeds one. This
remains valid if $G_a$ is negative somewhere.

\paragraph{Exact identity.}
Put $U(t)=w(t)-tx$ and define $P_a$ to be
$2\nu t+k(O-\sigma-2ax)$ on $[0,a]$ and $H(t)$ thereafter.
Since $\int_0^a 2cw=w(a)^2$, expansion at $w(a)=ax+U(a)$ gives
\begin{align*}
 \int_0^a cG_a+\int_a^b cH
 & = x\big[M+ka\{O-\sigma+(\sigma-x)a\}\big] \\
 &\quad+\int_0^b(c-x)P_a-kU(a)^2 .
\end{align*}
Only the value $U(a)$ remains in the quadratic term. This identity
applies to the interpolated path even if $a$ lies strictly inside a mesh cell.

Let $J=M-a^2/h_*$, $m=J/(b-a)$, $D=a(1-a/b)$ and
$L_a=\nu a+k(O-\sigma-2ax)$. Let $L_*$ denote the same
expression with $O_*$ in place of $O$. Define
\begin{align*}
 V_a={}& V_H+M^2/b-4a^3/(3h_*^2)-Jm+\nu^2a^3/3\\
       &\quad+D\max\{\pos{L_*-m}^2,\pos{m-L_a}^2\}.
\end{align*}
The first four terms give the centered squared norm of $H$ on
$[a,b]$. The next term is that of the line of slope $2\nu$ on
$[0,a]$. Combining both intervals adds exactly $D(L_a-m)^2$,
bounded above by the last term since $L_a\le L_*$. Consequently
$\int(c-x)P_a\ge-\sqrt{V_aV_c}$. Also $U(a)^2\le D V_c$.

\paragraph{An additional certificate.}
With $E_a=\varepsilon_c-k\ell_c D>0$, another admissible value of
$\mathcal C_1$ is
\[
 F_1\left(
 x[M+ka\{O-\sigma+(\sigma-x)a\}]
 -(bx-m_1)-\frac{\ell_c V_a}{4E_a}\right).
\]
Indeed for $0\le l\le\ell_c$ the charge
$l\sqrt{V_aV_c}+lkD V_c$ is at most
$\varepsilon_c V_c+l\ell_c V_a/(4E_a)$ by Young's inequality.
The verifiers check $E_a>0$ for every option.

Here $L_*$ is affine and $L_a$ is concave, so $V_a$ is convex.
In $x$ the two possible slopes of $O$ are $0,b$. The quadratic
part of the saved expression divided by $F_1$ therefore has
second derivative at most $2ka(b-a)$ on either branch. Subtracting
$ka(b-a)x^2$ leaves a minimum of concave quadratics and preserves
concavity at their join. The product $xO$ is concave separately
in the other coordinates. Since $a(b-a)\le bT_0$, the existing
first curvature allowance covers $2F_1\ell_c ka(b-a)$.
The length $a$ is fixed for all corners of a box. Minimization
over the certified bounds comes only after interpolation.
\paragraph{A variable threshold on the second fast interval.}
On the high label, use $v_*=.033$ and set
$\Delta=w_1-w_0$. The additional verifications are
\[
 0<v_*<w_1,\qquad 400h\le\Delta v_*/w_1,\qquad
 \frac{v_*}{w_1}\big(w_0(1-\eta-K_c)-\ell_c\big)\ge E_0 .
\]
For every $u\in[v_*,w_1]$ we may select the fraction $u/w_1$ of
the original saving in \eqref{eq:discount-mesh}
at lags with $W(v,t)\ge u F_2$. Indeed, the transferred coefficient
is at least $g w_0 u/w_1$ by the cell error estimate.
For $E_d\ge0$ every pointwise bound in the saving proof applies
with $w_0,\ell(e)$ both scaled by $u/w_1$.
In the sharper zero-price test the switch is fixed, and only
nonnegative unscaled terms remain. For $E_d<0$, the endpoint
$w=B_e$ uses $B_V-\kappa$ as before. The endpoint $w=1$ now uses
$(u/w_1)w_0(1-\eta-K_c)-E_0\ge (u/w_1)\ell_c$ by the new test.

Thus use a factor $\mathbf1_{\{v'\ge v_*\}}\min(1,v'/w_1)$
with $v'=W(v,t)/F_2$ at the lag. It is equivalent to averaging the
threshold indicators with mass $v_*/w_1$ at $v_*$ and density
$1/w_1$ from $v_*$ to $w_1$. The saving remains disjoint from
the negative region and uses the same error allowances. Replace
$m_2$ in $\mathcal C_2$ by
\[
 \frac{v_*\min\{b_2x_2,(o_2-v_*)/2\}+
          \int_{v_*}^{w_1}\min\{b_2x_2,(o_2-u)/2\}\,du}{w_1}.
\]
This is concave as the average of concave functions. For
$D_2=2b_2x_2-o_2$ it equals
\[
  b_2x_2-\frac{2v_*\pos{D_2+v_*}+
            \pos{D_2+w_1}^2-\pos{D_2+v_*}^2}{4w_1}.
\]
One verifier uses this formula, the other integrates the two affine pieces.
\subsection{A residual tail saving and a weaker sufficient price test}
\label{sec:tail-enhancement}
Here are the changes to Section~\ref{sec:two-price}. In all shift
estimates take $b_*=101/4000=.02525$ and use the same 256 left
rectangles in each bill.

\paragraph{Different fast parameters.}
On interval $i$ use $(\kappa_i,Q_i,\sigma_i=Q_i/\kappa_i)$
throughout its estimate. Check \eqref{eq:head-check} and
$\kappa_i\le B_V$ separately. Require
\[
  0<\kappa_2\le\kappa_1,\qquad 0<\sigma_1\le\sigma_2\le1,
   \qquad \sigma_2(\kappa_1/r-1)\le1.
\]
The high transposed branch $\beta\ge\kappa_1$ then meets both
requirements $\beta\ge\kappa_i$. On the remaining branch
$z\le\kappa_1/r-1$ we have $\sigma_i\le 1/z$ for both intervals,
and $\tau_1 C_z\le\sigma_1$ implies $\tau_i C_z\le\sigma_i$.
These are precisely the slope comparisons needed in the common
cut and the twelve-line bound. In particular, the proof on the
second interval does not require $\beta<\kappa_2$.

\paragraph{Slack in the signed payment.}
Consider the low transposed branch on a tail with $A<0$ and write
$a_-=-A$. Set $d=d_2$ and use $D=X'-X_0$, $E_d=\theta D$
for the payoffs against $d$. Denote by $gJ$ the applicable nonnegative
upper bound on $-a_-X_d-gE_d$ at this lag before applying any label
error. It may use the continuous discount of
Section~\ref{sec:joint-discount}. Take $c=V_{\rm cut}/q$ with
$V_{\rm cut}$ at least every gain parameter, or use the smaller
cutoff justified below. We claim
\begin{equation}\label{eq:signed-rem}
  -a_-X_d-gE_d
    \le gJ-a_-\pos{X_d-c}
    \le gJ-a_-\pos{(1-\tau_2)X-c}.
\end{equation}
Here $X$ uses the original column $j$. The second inequality follows
from $X_d\ge(1-\tau_2)X$. For the first it suffices to check
$-gE_d\le gJ+a_-c$ in addition to the original bound. Only
$E_d<0$ needs checking. Then $0<e<V$ and
$-E_d\le p_e(0)=e\Theta(e)/q$ by \eqref{eq:delta2}.
Put $t'=a_-/g$. With the parameters of the actual lag,
\[
 J\ge p_e(t')=p_e(0)-t'(1-\Theta(e))e/q .
\]
This proves \eqref{eq:signed-rem} for the first choice of cutoff.

For the smaller cutoff, require $V_{\rm cut}$ to cover all
non-high gains. On the high gain choose $\bar e\in[0,V]$ satisfying
\[
  \left.\frac{d}{de}p_e(0)\right|_{e=\bar e}
     +c_0\lambda_c\le0,\qquad
 V_{\rm cut}\ge \bar e(1-\Theta(\bar e)).
\]
Use $\bar e=V_{\rm cut}=.051$.
These are rational tests. For $e\le\bar e$ the same argument works
since $e(1-\Theta(e))$ is nondecreasing. For $e>\bar e$ write
$D_c(e)=c_0\ell(e)$ for the payment retained at the lag, or zero
in an undiscounted estimate. On $[\bar e,V]$ the function
$p_e(0)-D_c(e)$ is nonincreasing by concavity of $p_e(0)$
and $D_c(e_1)-D_c(e_2)\le c_0\lambda_c(e_2-e_1)$ for
$e_1\le e_2$. Thus
\[
  J\ge p_{\bar e}(t')-D_c(\bar e)+D_c(e)
    \ge p_e(0)-t'c .
\]
The proof uses the actual response at each lag. A replacement by the
analysis label can charge the same error as before, since the extra
subtraction in \eqref{eq:signed-rem} is independent of the label.

\paragraph{Recovering part of the original multiplier.}
Fix the proposed weights $t_1,t_2$ for a closed slope interval $[l,u]$
and put
\[
 m_0=1-t_2,\quad h_0=(t_1-t_2)b_1F_1,\quad
 \nu=\min(h_0,m_0a_-),\quad T=T_z,\quad
 b=\min\{1,c/(m_0T_l)\}.
\]
Use $b=1$ if the denominator is zero. The numbers $b,\nu$ are held
fixed as $\tau_i=\omega t_i$ varies. With $h_*=\omega h_0$,
$\lambda_2=\lambda-h_*$ and $\ell=\max(X,T-Y/z)$ we have
\begin{align}
 \lambda\ell-h_*X+a_-\pos{(1-\tau_2)X-c}
 \ \ge\ \lambda_2\ell+\omega\nu\pos{\min(\ell,T)-bT}.
 \label{eq:held-residual}
\end{align}
For $b=1$ use $\ell\ge X$. Otherwise $c\le m_0 bT$, so after
removing $\lambda_2\ell$ the left side dominates
$\omega\nu(\ell-X+\pos{X-bT})$. This proves the inequality even
when $X=\ell$ lies strictly between zero and $c/(1-\tau_2)$.
The minimum with $T$ also handles $\ell>T$.

At $W'\le0$ there is a further saving
$(-W')Y_d\ge (1-\tau_2)z(-W')\pos{T-\ell}$.
Minimizing the resulting piecewise affine lower bound in $\ell$
at $0,bT,T$ gives the saving
\[
  R(w)=T\big[b\min(\lambda_2,m_z w)
       +(1-b)\min(\lambda_2+\omega\nu,m_z w)\big],
 \qquad m_z=(1-\tau_2)z,\quad w=-W'.
\]
In particular the contribution $-h_*\widehat X$ can still be
discarded. At the two switches in Section~\ref{sec:rebate} take
the joint reduction
\[
  \min\{R(\Phi')+d_*,R(\Phi'+H')\},
   \qquad \Phi'=\pos{\Phi-\chi_s}.
\]
The same interpolation proves the full line estimate. To see this
even though the signed correction depends on the column, hold its
upper bound $gJ$ fixed as $W'$ varies. The left side is affine in
$W'$ with slope $Y_d\in[0,1]$. For the security bands $H'=d_*=0$
and the extra security subtraction is unchanged. For $A\ge0$
continue using the earlier reduction.

The joint reduction is nondecreasing in $T,z,\Phi'$ and concave
in $\omega$, since it is a minimum of sums of affine minima with
fixed nonnegative weights. Hence the closed-interval lower sum
and convexity of the bill are valid. For a direct check set
$T=T_l$, $z=l$, $t=bT$, $s=m_z\Phi'$,
$d_0=\min(d_*,Tm_zH')$, $d_1=\min(d_*,(T-t)m_zH')$.
The reduction is
\[
 \min\{Ts+d_0,\ t\lambda_2+(T-t)s+d_1,\
                      T\lambda_2+(T-t)\omega\nu\}.
\]
This follows by expanding the two switches, as the smaller multiplier
saturates first. If the middle line lies on or above the intersection
of the outer lines, it can be deleted. Otherwise the reduction equals
\[
 \min\{ts+d_0-d_1,t\lambda_2\}
   +\min\{(T-t)s+d_1,(T-t)(\lambda_2+\omega\nu)\}.
\]
Indeed the two successive intersections then occur in increasing
order. When $t=0$ or $t=T$ the outer lines alone suffice.
One checker sums clipped affine terms by prefix sums. The other
evaluates the two switches directly over all ordinates.

\paragraph{Charging only the required amount.}
The band ratio $\xi_0$ may be zero. Otherwise on each slope interval
we test zero and $\xi_0$ plus any of $0,\pm.05,\pm.10,\pm.20$,
keeping only ratios $\xi\in[0,1]$ with $N=K_0-\xi M_0>0$.
On the intermediate label we also allow $\xi=.20,.34$
when $(\xi_0,M_0/K_0,C_2)=(.45,.425,.009)$.
For the high label with $A=0$ and $\xi_0>0$, further proposals
for $\xi$ are $j/100$ with $j=25$, any integer from $35$ to $55$,
or any even integer from $56$ to $70$. On high bands with $A<0$
we may add $j/100$ for $39\le j\le54$, $j\notin\{45,50\}$.
All proposals must pass the same positivity and price tests.
One certified choice per interval suffices because the final scalar
payment does not depend on the chosen ratio. Write $P_1,P_0$ for
the two certified upper bills at $M_0$ with the proposed and zero
weights, respectively, and let $F=CN$. Require $P_1\le0$.
When $K_0<\widetilde K_{\max}$ additionally require
\[
     P_0\le F\quad\text{or}\quad (P_0-F)^2+4FP_1\le0 .
\]
For $F=0$ this forces $P_0\le0$. When
$\widetilde K>K_0$ put $v=(1-\omega)/\omega
=(\widetilde K-K_0)/N\ge0$. By convexity it suffices that
$\omega P_1+(1-\omega)P_0\le Fv$, equivalently
\[
     P_1+(P_0-F)v-Fv^2\le0.
\]
The stated test follows by maximizing this quadratic on $v\ge0$.
The charge for transferring $M$ to $M_0$ is unchanged.
\subsection{A separate comparison weight on the tail}
\label{sec:three-price}
Here is a refinement of Sections~\ref{sec:two-price}
and~\ref{sec:tail-enhancement}. For $\chi_s=0$ and negative
tail coefficient $A$, allow a third comparison weight on the tail.
Elsewhere set $\tau_3=\tau_2$, which gives the previous estimate.
Write
\[
 1\ge\tau_1\ge\tau_2\ge\tau_3\ge0,\quad
 \Delta=\tau_1-\tau_2,\quad \delta_3=\tau_2-\tau_3,\qquad
 J=b_1F_1+b_2F_2 .
\]
Use $d_i=(1-\tau_i)e_j+\tau_i v_j$ on the respective intervals.
Put $Z=Sy$, $Z_- = S y_{\rm low}$, $Z_+=S y_{\rm high}$
with the closed band endpoints, and retain $M,K',M_0$ from
Section~\ref{sec:two-price}. Define
\[
 D_1=\Delta M+\delta_3 Z,\qquad D_2=\delta_3 Z,\qquad D_3=0,\qquad
 h_1=0,\quad h_2=\Delta b_1F_1,\quad h_3=h_2+\delta_3 J .
\]
These quantities $D_i$ are local to this calculation. Require
\[
 \lambda\ge z(\tau_1K'-D_1),\qquad
 \lambda\ge h_3,\qquad \tau_1 C_z\le\sigma_1 .
\]

\paragraph{Changing the comparison.}
In the summand for a scale cell in interval $i$ use $d_i$,
again frozen at the current time. The weighted coefficient of
$\widetilde p_s Cv_j-\widetilde p_s C_j$ in the expansion of
the maximum is now $\tau_1K'-D_1$ before the minus sign.
Indeed it is the sum of $\tau_i$ times the three nonnegative
contributions $b_1F_1x_1,b_2F_2x_2,Sy$ to $K'$, with security
term $\tau_2\chi_s$ if present. It is nonnegative.
The integrated multiplier cost remains $\lambda(T_z-\gamma r)$.
In the row comparison the excess from earlier scales is
$\int_0^t g(v)(u(v)-u(t))\,dv=h_i$ in interval $i$.
The excess from later scales in the column comparison is
$\sum_{k>j'}h g_k(s)c_k(s)(u_{j'}-u_k)+(u_{j'}-\tau_2)\chi_s=D_i$
for a lag cell $j'$ in interval $i$. Thus after the multiplier
step the expression at that lag is
\[
 A X_{d_i}+W'Y_{d_i}-gE_{d_i}
 -\lambda\ell-h_i(\widehat X-X)-D_i(\widehat Y-Y).
\]
The unchanged security subtraction is separate.
Both new coefficients are nonnegative. Hence on each fast interval
we may use $\ell\ge X$ and $\widehat Y-Y\ge z(X-T_z)$.
Use the twelve lines with
\[
    (\tau,\lambda',H)=(\tau_i,\lambda-h_i+zD_i,h_i),
\]
and add $zT_z(b_1D_1+b_2D_2)$ to the integrated bill. On the
tail use the signed reduction of Section~\ref{sec:tail-enhancement}
with $h_3,\tau_3,\lambda-h_3$ in place of
$h_*,\tau_2,\lambda_2$. The signed term uses the same tail
comparison $d_3$. The cell and exceptional-lag estimates continue
to apply since $0\le D_i\le M$, $0\le h_i\le J$ and the comparison
in each cell is still a fixed probability distribution.

\paragraph{Eliminating both partial sums.}
Impose $b_1\Delta\beta\le C_2$ and, if $\Delta+\delta_3>0$,
\[
 \lambda+z(\Delta\max(M_{\max},M_0)+\delta_3 Z_+)
       \le(1-\tau_1)F_1(1-2b_1).
\]
On head one the combined cost including $b_1zT_zD_1$
has slopes in $D_1$ between $-b_1\beta$ and zero
by the same argument as for \eqref{eq:two-range}.
Replacing $D_1$ by $\Delta M_0+\delta_3 Z_-$ therefore
costs at most $C_2\pos{M_0-M}$. In head two use
$\delta_3 Z_-$ in its multiplier and $\delta_3 Z_+$ in its
positive additive term, since the envelope is nonincreasing
in its multiplier. The tail depends on neither partial sum.
On a closed slope interval $[l,u]$, these multiplier terms
use $l$ and the positive costs use $u,T_u$. In the constraints
use $u,\beta(u)$ for upper bounds and $C_l$ for $C_z$.

\paragraph{Scaling and the extra test.}
Propose $t_1,t_2=(1-\xi)t_1,t_3=(1-\xi-\rho)t_1$ with
$\xi,\rho\ge0$ and $\xi+\rho\le1$. In addition to the proposals
with $\rho=0$ from Section~\ref{sec:tail-enhancement}, on high
bands with $A<0$ the programs can try pairs from
\[
 \xi\in\{\xi_0,.45,.35,.50,.25,.55\},\qquad
 \rho\in\{1-\xi,.40,.20,.10\},\qquad 0<\rho\le1-\xi .
\]
The order of the search and the decision to subdivide early do
not affect the proof. For the selected pair require
\[
 N=K_0-\xi M_0-\rho Z_->0,\qquad
 \lambda\ge u t_1 N .
\]
Check all other weight constraints at the proposed values,
including $t_2\le .135$ if $t_1>t_2$.
For $v=\pos{\widetilde K-K_0}/N$ put $\omega=1/(1+v)$ and
$\tau_i=\omega t_i$. Then
\[
 K'-\xi M-\rho Z\le\widetilde K-\xi M_0-\rho Z_-
                   \le(1+v)N ,
\]
so the realized gap coefficient has the required multiplier.
All remaining constraints are preserved.

Denote the reference upper bill at these scaled weights by
$\mathcal B(\omega)$. In the signed reduction hold
$b=\min(1,c/((1-t_3)T_l))$ fixed as before, with value one at a zero denominator. The certificate uses the value $b=\min(1,c/T_l)$ of Section~\ref{sec:fold} at this place, which is also valid here. In place of $\omega\nu$ in
\eqref{eq:held-residual} use
\[
 \nu(\omega)=\min\{h_3,(1-\omega t_3)a_-\},
 \qquad h_3=\omega\big((t_1-t_2)b_1 F_1+(t_2-t_3)J\big).
\]
Indeed when $b<1$ we have $c\le (1-\omega t_3)bT_z$,
so the proof of that inequality applies at every $\omega$.
The function $\nu(\omega)$ is concave. Its coefficient at either
tail switch is nonnegative inside a minimum, so the tail reduction
is concave in $\omega$. The fast maxima are convex and the
remaining charges are affine. Thus $\mathcal B$ is convex.

Require $\mathcal B(1)\le0$. If $K_0<\widetilde K_{\max}$,
write $F=CN$ and either use the quadratic test of
Section~\ref{sec:tail-enhancement} or verify
\[
 5\mathcal B(4/5)\le F,\qquad \mathcal B(0)\le 2F .
\]
For $0\le v\le1/4$, interpolation with the first endpoint
gives $(1+v)\mathcal B(\omega)\le Fv$.
For $v\ge1/4$, interpolation with the zero endpoint gives
\[
 (1+v)\mathcal B(\omega)
   \le F/4+2F(v-1/4)
   =F(2v-1/4)\le Fv(1+v),
\]
where the last difference is $F(v-1/2)^2$.
In either case the same scalar charges and variance estimates
suffice. The new comparisons are used only in the proof.
\subsection{Two slopes for the signed tail}
\label{sec:fold}
We use a signed-tail refinement proposed in the $0.18673$ stage of this project and strengthen it by bounding the two comparison
columns separately.
It replaces only the negative-$A$ part of the low transposed price.
Throughout this subsection write $a=-A>0$, $g=1/[4(1-t)^2]$,
$d=d_3$, $m_d=1-\tau_3$ and $T=T_z$.
The checks require the current label to be high, with no security shift.

\paragraph{A finite cutoff and an initial slope.}
Let $U(s)={\cal E}^\circ(s)$ for the high label as in
Section~\ref{sec:joint-discount}. Set $s_*=.044$, $c=.211$.
We verify
\[
 U(s_*)=0,\qquad U(0)-U(s)\le cs\quad(s\ge0).
\]
Indeed $p_e(s)$ is concave in $e\in[0,V]$.
The product of $N(e)$ and $e/(q+e)$ is concave, since each
factor is nonnegative and concave and their first derivatives
have opposite signs. This can also be seen by the product rule on
both pieces, which meet with equal first derivatives.
For each of the two functions
\[
 p_e(s_*)-c_0\ell_c,\qquad
 p_e(s_*)-c_0\lambda_c(V-e)
\]
check its upper tangent at $.03327$, respectively $.04249$,
is nonpositive at both $0$ and $V$. This proves the first identity.
At $e_*=.051$ check
\[
 \left.\frac{d}{de}p_e(0)\right|_{e=e_*}
       +c_0\lambda_c\le0,\qquad
 e_*(1-\Theta(e_*))\le cq .
\]
All three sites lie in $[0,V]$ with $2e\ge V-rq$, so
$N(e)=(V-e)(rq+e)$ and $N'(e)=V-rq-2e$ there.
If $U(0)>0$, a maximizer at zero can be chosen in $[0,e_*]$
since both discounted branches are nonincreasing above $e_*$.
Using it again at $s$ loses at most $cs$ by monotonicity of
$e(1-\Theta(e))$. If $U(0)=0$ the conclusion is immediate.

\paragraph{Retaining the signed saving before changing labels.}
Let $gJ_*$ be the charge at the lag prior to replacement of its label.
At a high lag using the discount for negative $A$ this is
$g(U(a/g)+c_0\ell(e))$ or an upper bound on this quantity.
Otherwise the undiscounted lag charge covers $-gE_d$ itself,
including the retained payment $gc_0\ell(e)$ on active labels.
Write
\[
 a_0=\pos{a-gs_*},\qquad s=(a-a_0)/g=\min(a/g,s_*).
\]
We claim
\begin{equation}\label{eq:fold-save}
 -aX_d-gE_d\le gJ_*-a_0X_d-(a-a_0)\pos{X_d-c}.
\end{equation}
This follows by taking the better of
\[
 -gsX_d-gE_d\le gJ_*,\qquad -gE_d\le gJ_*+gsc .
\]
Both are immediate if $gJ_*$ covers $-gE_d$.
Otherwise use the signed inequality of
Section~\ref{sec:joint-discount} first at coefficient $-gs$
and then at zero. The former uses $U(s)=U(a/g)$ by the cutoff,
the latter $U(0)\le U(s)+cs$. If the actual and analysis labels
differ, apply \eqref{eq:fold-save} with the actual label first,
using the undiscounted charge for a non-high actual label.
Changing the charge costs the same exceptional-lag allowance as
in \eqref{eq:tail-raw}: both charges are bounded by $gE_{\max}$
with the enlarged $E_{\max}$ of Section~\ref{sec:joint-discount}.
The two subtractions in \eqref{eq:fold-save} are unchanged.

\paragraph{Separate comparison columns.}
At each signed lag the same charge $gJ_*$ applies to every
comparison column. Apply \eqref{eq:fold-save} separately to the
original column $j$ and to the opposing distribution $v_j$, then
average with weights $m_d,1-m_d$. Dropping the nonnegative savings
for $v_j$ leaves the subtraction
\[
 m_d\big(a_0X+(a-a_0)\pos{X-c}\big).
\]
This keeps the threshold on $X$ independent of the comparison weight.

\paragraph{The new price.}
Write $h=h_3$, $\lambda_3=\lambda-h$ and
$L_* = \max(X,T-Y/z)$.
Keep $b=\min(1,c/T_l)$ fixed for the closed slope interval, with value one
if its denominator vanishes.
Put
\[
 \nu_0=\min(h,m_da_0),\qquad \nu_1=\min(h,m_da).
\]
Using the separate-column bound, the saving, apart from the $Y_d$ term,
is at least
\begin{align*}
 &\lambda L_*-hX+m_da_0 X+m_d(a-a_0)\pos{X-c}\\
 &\qquad\ge (\lambda_3+\nu_0)L_*+
       (\nu_1-\nu_0)\pos{\min(L_*,T)-bT}.
\end{align*}
To check this, remove $\lambda_3 L_*$.
For $b<1$, $c\le bT$. Also $\nu_1-\nu_0\le m_d(a-a_0)$.
Hence the remaining expression dominates $h(L_*-X)+f(X)$
with $f(X)=\nu_0X+(\nu_1-\nu_0)\pos{X-bT}$.
The slopes of $f$ are at most $h$, so this dominates $f(L_*)$.
For $b=1$ use $h(L_*-X)+m_da_0X\ge\nu_0L_*$ directly.

For $W'=-w\le0$ add $m_dzw\pos{T-L_*}$.
The lower bound is nondecreasing beyond $T$,
and on $[0,T]$ its minimum is attained at $0,bT$ or $T$.
Thus the two switches of Section~\ref{sec:tail-enhancement} use
\begin{align*}
 R(w)&=T\big[b\min(\lambda_3+\nu_0,m_dzw)
            +(1-b)\min(\lambda_3+\nu_1,m_dzw)\big],\\
 R_*&=\min\{R(\Phi)+d_*,R(\Phi+H')\}.
\end{align*}
The same interpolation in $W'$ applies.
Each $\nu_j$ is concave in the scaling factor $\omega$
as a minimum of affine functions. The minima in the last display
preserve concavity, so the tests of Section~\ref{sec:three-price}
still suffice, including when $\lambda_3=0$.

\paragraph{Closed rational bounds.}
With $b$ held fixed, the saving is nondecreasing in $T,z,\Phi$.
Use $T_l,l$ and the same $256$ left ordinates for $\Phi$.
Group them in eight consecutive blocks of $32$.
On block $j=1,\ldots,8$ replace $g$ only in $a_0$ by
\[
 g_j=\big(1-j(1/2-\gamma)/4\big)^{-2}.
\]
This is the right endpoint maximum of $g$ on that block.
It decreases $\nu_0$ weakly, hence gives a lower bound,
even though the two switches need not choose the same argument.
The separate integrated lag cost still uses its original upper sum.
The first checker uses the clipping formula of
Section~\ref{sec:tail-enhancement} within each block, substituting
$\lambda_3+\nu_0$ for $\lambda_2$ and $\nu_1-\nu_0$ for
$\omega\nu$. The second sums both switches directly.
\subsection{Fast intervals and the finite certificate}
\label{sec:boost-heads}

Every row of \prog{code/proof/bands.txt} begins with the eighteen rational
numbers shown in Table~\ref{tab:boost}. Use the first row of label
$J$ whose closed interval contains $y$. The first lower endpoint of
each label is $q$, $\xi_1-\epsilon$, $\xi_m-\epsilon$ or $\xi_2-\epsilon$, respectively.
Each subsequent lower endpoint within a label is the preceding upper
endpoint. Decode a final upper endpoint of zero as $L$.
The four labels occupy rows 1--18, 19--39, 40--50 and 51--128.
In particular row 19 covers $[.44998,.45]$ after the guard adjustment.
All rows are checked on their entire closed intervals, including both
copies of any common endpoint. In the two-weight test take
$M_0=s_M K_0$, with the ratio chosen as in
Section~\ref{sec:tail-enhancement}. On the first two labels use
the alternative interpretation of fields 14--16 given in
Section~\ref{sec:lowhinges}. There $\widetilde K=K'$ and $C_2=0$.
On these two labels append two rational fields $\epsilon_2,s_{-,2}$
and interpret fields 14--16 as $\epsilon_1,s_{-,1},0$.
Throughout the calculation use the parameters of the relevant interval.

\begin{table}[ht]
\centering
\caption{Order of the exact certificate entries in \prog{code/proof/bands.txt}.}
\label{tab:boost}
\small
\begin{tabular}{lll}
\toprule
Positions & Fields & Meaning\\
\midrule
1--4 & $u,f,g,k$ & Upper endpoint, $F_1,F_2,\kappa$\\
5--8 & $p,\rho,\nu,\omega$ & $\psi=p+\omega y$ and fast coefficients $\rho,\nu$\\
9--11 & $Q,K_0,C$ & Hinge coefficient, price threshold and fee\\
12--13 & $V,b_1$ & History gain and first fast interval length\\
14--16 & $\xi_0,s_M,C_2$ & Base ratio, $M_0/K_0$ and second charge\\
17--18 & $\kappa_2,Q_2$ & Second fast interval parameters\\
19--20 & $\epsilon_2,s_{-,2}$ & Additional fields on the first two labels only\\
\bottomrule
\end{tabular}
\end{table}

Write $b_2=1/2-b_1$, and let $H_1^*=(0,b_1]$ and
$H_2^*=(b_1,1/2]$. The choice of split and the coefficients
depend on $(y,J)$, which are constant on first tail blocks. Each
split is on the mesh. All identities below with a variable split
are obtained by fixing a row, multiplying by the indicator of that
row, and adding over rows. In particular that indicator is measurable
on every fast partition. For a fixed split the averages are
$x_i=b_i^{-1}\int_{H_i^*}c$ for $i=1,2$, with
$x=2(b_1x_1+b_2x_2)$. The latter is independent of the split.

\paragraph{Variance from the second fast interval.}
The following identity uses only the primary slopes and their nested
averages, even though two responses enter the history.
\begin{equation}\label{eq:mart}
 \E\left[\nu(x_1-x_2)(x_2-y)\right]
 =\E\left[\frac{\nu}{b_2}\int_{H_2^*}(c-x_2)^2\,dt\right].
\end{equation}
Indeed the term in $y$ vanishes by conditioning on the first tail
partition. For every cell in the second fast interval, $Q_i x_1=c_i$
and $\nu$ is measurable on the partition of that cell. Hence
$\E\nu x_1 c_i=\E\nu c_i^2$ with the indicated row restriction.
Average over these cells and subtract $\E\nu x_2^2$ to obtain
\eqref{eq:mart}. Add the left side minus the right side to the
expected objective.

\paragraph{Using the first interval to pay for the price.}
Put
\[
 K'=b_1 F_1x_1+b_2 F_2x_2+Sy+\chi_s,\qquad
 Z=\pos{\widetilde K-K_0}.
\]
For all four labels condition on the partition of the first cell
of the second fast interval. On each such block, $x_2,y,J$ and all
band coefficients are fixed. As a function of $x_1$, $b_1F_1 x_1-Z$
is nondecreasing. Nested projection monotonicity applied on that
block to the uniform average $x_1$ of first-interval projections gives
\[
 \E[(a-x_1)Z\mid\text{block}]
 \le b_1F_1\E[(a-x_1)x_1\mid\text{block}]
 = F_1\E\left[\int_{H_1^*}(c-x_1)^2\,dt\ \middle|\ \text{block}\right].
\]
The equality uses $\E[a c_i\mid\text{block}]
=\E[c_i^2\mid\text{block}]$ for each first-interval cell and
$\int_{H_1^*}c=b_1x_1$. Multiplying by $C\ge0$ bounds the cost of
replacing $a$ with $x_1$ in $aCZ$. Therefore the scalar price charge
and the effective variance rates are
\[
 \mathcal D=x_1\mathcal F,\qquad R_1^*=r-C,\qquad
 R_2^*=r+\frac{\nu}{b_2F_2}.
\]
On active labels reduce $R_1^*$ further by $\varepsilon_c$
as in Section~\ref{sec:joint-discount}, including the extension
on page~\pageref{sec:double-active}. The checks ensure positivity. The squared means retain
coefficient $r$. The second-interval cross term remains in the
scalar function below.

\paragraph{Two choices of the reference sums.}
On bands 51--63 we check a second pair
of references $K_0'=K_0-47/250$ and $M_0'=M_0-9/100$.  On bands 64--68 instead set $K_0'=K_0-.18$ and $M_0'=M_0-.055$.
Elsewhere retain only the original references. In either two-choice case
use $M_0'/K_0'$ for the second share, keeping the band constants
$C,C_2$ and all other fields fixed.  Run the full price test for
each pair.  The auxiliary multipliers, comparison weights and
slope subdivisions may differ.  Write $A_1=b_1F_1x_1$ and define
\[
 F_{K,M'}=C\pos{A_1+\max\{M,M'\}-K}+C_2\pos{M'-M}.
\]
At each current time choose the pair giving the smaller $F_{K,M'}$,
breaking ties in favor of the original.  The lagged estimates allow
this choice because the comparison is frozen at that time.  In
particular both price tests use the same transferred payoff bounds
and the same error allowance.  The price cost is
$a\min\{F_{K_0,M_0},F_{K_0',M_0'}\}$.
On a first block of the second interval, $M$ is fixed and
$Cb_1F_1x_1-F_{K,M'}$ is nondecreasing in $x_1$ for either pair.
Their maximum is also nondecreasing.  Applying the conditional
projection argument above to that maximum bounds the cost of
replacing $a$ by $x_1$ by the same $CF_1$ times the first variance.
Each scalar expression $x_1 F_{K,M'}$ is separately convex.  For a
box use one choice on the entire box when bounding its corners and
curvature, then minimize the resulting upper bounds.  This last
step needs no convexity of the minimum.
\paragraph{The fast contribution.}

We derive the bound for one fast interval at a time. Write $\mu=x_i$
for its mean and $o,e$ for the initial and terminal values of $W/F$
with the security shift included, using the interval weight $F$ throughout. Explicitly,
\[
 o_1=\frac{b_1 F_1 x_1+b_2 F_2 x_2+Sy+\chi_s}{F_1},\qquad
 o_2=b_2 x_2-b_1 x_1+\frac{Sy+\chi_s}{F_2},\qquad
 e_i=o_i-2b_i x_i.
\]
In the calculation on this interval $W$ abbreviates $W+\chi_s$ with the security shift included. Write $b_0=b_i$ locally and put $\chi_0=c-\mu$ on the interval, $a'=o-(QA_0)/(\kappa F)$,
$b'=e-Q\pos{A_0-2b_0 F}/(\kappa F)$ and $t_0=E_0/\zeta$.
Let $\mathcal J(a',b')$ be the integral of the positive part of the line from
$a'$ to $b'$ on $[0,b_0]$. It equals
$b_0(\pos{a'}+\pos{b'})/2$ if $a'b'\ge0$ and
$b_0\max(a',b')^2/(2|a'-b'|)$ otherwise.

The expected contribution of this interval, including the added variance charge and its share of
$-\int gc(d+rc)$, is at most the expectation of
\begin{align}
 \mathcal B_i={}&
 \mu\left\{\frac{\pos{A_0}^2-\pos{A_0-2b_0 F}^2}{4F}
                         -F b_0(d+r\mu)\right\} \notag\\
 &+\frac F4\Big\{\eta(\pos{o}^2-\pos{e}^2)
      +\zeta\big(\pos{o-t_0}^2-\pos{e-t_0}^2+4b_0 t_0\mu\big)
      +\kappa(\pos{a'}^2-\pos{b'}^2)\Big\}\notag\\
 &+F\mathcal L_i(a',b').\label{eq:fast-b}
\end{align}
Here $\mathcal L_i$ is the supremum in \eqref{eq:sup}, with the
conditional modifications specified below.
To verify the formula, first note that conditioning on the first tail block
partition sends every fast $c_i$ to the same projection of the slope.
Thus for every position $l$, $\E[\chi_0(l)H(y,J)]=0$ for any bounded
function $H$ of $y,J$. This allows replacement of $cP$ by $\mu P$ in
expectation. In the other terms use $(W/F)'=-2c$ almost everywhere,
so for constant shift $s_0$,
\[
 \int c\pos{W/F-s_0}
   =\big(\pos{o-s_0}^2-\pos{e-s_0}^2\big)/4.
\]
In particular $\max\{W/F,t_0\}=t_0+\pos{W/F-t_0}$ explains the
additional $4b_0 t_0\mu$.

In the last hinge keep $P=\pos A$. Here $A=A_0-2Fl$ in
local time, with $A_0=F_1$ or $(1-b_1)F_2-b_1F_1$. Both are
nonnegative. Set $d_c=\min(b_0,A_0/(2F))$ and
$D_1=W/F-QP/(\kappa F)$. The derivative almost everywhere is
$2((Q/\kappa)\mathbf1_{l<d_c}-c)$. Thus
\[
 \kappa\int c\pos{D_1}
 =\frac{\kappa}4(\pos{a'}^2-\pos{b'}^2)
       +Q\int_0^{d_c}\pos{D_1}.
\]
The terminal square still uses $b_0$. On the shorter interval set
$D_c(l)=a'-2l(\mu-Q/\kappa)$. Then
$D_1(l)=D_c(l)-2\int_0^l\chi_0$. For $E=\{l\in[0,d_c]:D_1(l)>0\}$
we have by reversing the integral
\[
 \int_0^{d_c}\pos{D_1}=\int_E D_c-2\int_0^{b_0}\chi_0(l)G_E(l)\,dl,
 \qquad G_E(l)=\int_l^{b_0}\mathbf1_E(t)\,dt .
\]
We first describe the default centering. In expectation with
coefficient $FQ$, subtract $\pos{d_c-l}/2$ from
$G_E$ by conditioning as before. Center the result by its interval mean
since $\int\chi_0=0$. The squared norm of the centered function is
\[
 V(E)=\int_0^{d_c}\!\!\int_0^{d_c}
 K(s,t)(\mathbf1_E(s)-1/2)(\mathbf1_E(t)-1/2)\,ds\,dt,\quad
 K(s,t)=\min(s,t)-st/b_0.
\]
Indeed $K$ is the integral in $l$ of the product of
$\mathbf1_{\{l\le s\}}-s/b_0$ and $\mathbf1_{\{l\le t\}}-t/b_0$.
Completing the square against $-FR_i^*\int \chi_0^2$ gives the bound
in \eqref{eq:fast-b}, with
\begin{equation}\label{eq:sup}
 \mathcal L_i(a',b')=
 \sup_{E\subseteq[0,d_c]}\left(Q\int_E D_c+\frac{Q^2}{R_i^*}V(E)\right)
\end{equation}
over measurable sets. We use the arguments $a',D_c(d_c)$ inside this supremum.
When $d_c<b_0$ the notation $\mathcal L_i(a',b')$ in the preceding
formula refers to this evaluation with $D_c(d_c)$ in its second slot.
The function is convex in the means since it
is the supremum of affine functions. The \emph{same} set enters both
terms. It would be weaker to maximize them separately.

For $d_c<b_0$ integrate the nonnegative kernel over
$[0,d_c]^2$ to obtain $d_c^3/3-d_c^4/(4b_0)$. Thus use
\[
 \mathcal L_i\le Q\int_0^{d_c}\pos{D_c(l)}\,dl+
 \frac{Q^2d_c^3(4-3d_c/b_0)}{48R_i^*}.
\]
Use the positive chord formula with width $d_c$. The next two paragraphs assume $d_c=b_0$.
Section~\ref{sec:forecasts} also treats shorter active portions.

\paragraph{Conditional centering on the first fast interval.}
\label{sec:center}
Here is a way to use the coarser observations without any additional information in the algorithm. It extends the conditioning on coarser block projections of Wu and Peng (2026, Lemma 7 and Section 6.1). In bands 65 through 123, on the first
fast interval alone, set $v_R=.18$ in bands 65--69 and $.13$ thereafter.
Set $v_L=.77,.74,.70,.62$ on bands 65--76, 77--86, 87--117, 118--123,
respectively. Use $(s_1,s_2)=(.77,.85)$ through band 86, $(.87,.91)$
in 87--117, and $(.94,.98)$ in 118--123. Use $s_3=1.07$ through band 93
and $1.12$ after that. Choose the following function on $[0,b_0]$.
\[
 h_0(t)=
 \begin{cases}
 0,&x_2\le s_1,\\
 \mathbf1_{\{t\ge (1-v_R)b_0\}},&s_1<x_2\le s_2,\\
 1/2,&s_2<x_2<s_3,\\
 \mathbf1_{\{t\le v_L b_0\}},&x_2\ge s_3.
 \end{cases}
\]
Everywhere else initially take $h_0=1/2$, subject to the joint predictor on page~\pageref{sec:joint-prediction}. Replace $(b_0-l)/2$ in the
centering by $\int_l^{b_0}h_0(t)\,dt$. This is legitimate because,
for a fixed band, the partition at the first cell of interval two
sees $x_2,y,J$ and the band indicator. The conditional mean of
every first-interval $c_i$ on that partition equals the same
projection of $a$, and so does the conditional mean of $x_1$.
Thus the subtracted term paired with $\chi_0(l)$ has expectation
zero, including the band indicator. The argument never conditions
on the sign set $E$.

For the empty set or a prefix take $h_0=\mathbf1_{[0,vb_0]}$ up
to null sets with $v=0$ or $v_L$. For a suffix reflect $s,t$ to
$b_0-s,b_0-t$ in the double integral and reflect the chord as well.
Since $K(b_0-s,b_0-t)=K(s,t)$ this interchanges the chord endpoints
only in the supremum, with $v=v_R$. The endpoint squares outside
the supremum retain their original order. In \eqref{eq:sup} the kernel now acts on
$\mathbf1_E-h_0$. This discrepancy is nonpositive on the prefix
and nonnegative on the suffix, so cross terms are nonpositive.
On the prefix its absolute value is one exactly where the sign
prediction is wrong. For $0\le s\le v$ the kernel row integral over
that prefix is
\[
 \int_0^{vb_0} K(b_0s,t)\,dt
 =b_0^2\left(s(v-v^2/2)-s^2/2\right)
 \le b_0^2(v-v^2/2)^2/2 .
\]
The reflected bound uses $1-v$ on the suffix. Dropping one discrepancy
factor in each same-sign integral therefore gives
\begin{align*}
 B(v)&=\frac{Qb_0^2}{2R_1^*}(v-v^2/2)^2,\\
 \mathcal L_1&\le Q\int_0^{vb_0}\max(D_c(s),B(v))\,ds
       + Q\int_{vb_0}^{b_0}\pos{D_c(s)+B(1-v)}\,ds .
\end{align*}
On the prefix one can either collect the linear term or pay the
discrepancy bound. On the suffix choosing the set collects both.
These integrals of clipped lines are evaluated exactly. On each
branch the supremum is still convex in the chord endpoints because
the predictor is fixed. The programs split the box at all three thresholds
and check both adjacent formulas at each join. No joint convexity
across a switch is needed. The following refinement applies only to
the default half-centering.

\paragraph{A strict improvement when the chord changes sign.}
Write $V_0=Q^2 b_0^3/R_i^*$. The bound
$\mathcal L_i\le Q\mathcal J+V_0/48$ follows from $K\ge0$ and
$\iint K=b_0^3/12$. When $a'b'<0$ and $C=Qb_0|a'-b'|/2>D=V_0/4$,
put $u=\max(a',b')/|a'-b'|$. We may subtract
\begin{equation}\label{eq:saving}
 D u^2(1-u)^2\pos{1-\frac{D(1-2u)^2}{C-D/2}}
\end{equation}
from this bound. If either strict condition fails, keep the first bound.

To prove the subtraction reflect the interval if needed so the chord
decreases. Replace $\mathbf1_E$ temporarily by an arbitrary measurable
$w_0$ taking values in $[0,1]$. The first variation density is
\[
 Q D_c(s)+\frac{2Q^2}{R_i^*}\int_0^{b_0} K(s,t)(w_0(t)-1/2)\,dt.
\]
The derivative of the integral has absolute value at most
$[s^2+(b_0-s)^2]/(4b_0)\le b_0/4$ by differentiation on either
side of $s=t$. Thus $C>D$ makes the density decreasing at every
intermediate function. For a set of measure $\tau b_0$, interpolate
linearly from its indicator to that of $[0,\tau b_0]$. The directional
derivative is nonnegative throughout because the integral of a decreasing
function over that initial interval dominates its integral over $E$.
The objective along the path is a quadratic. Thus the initial interval
is optimal at this measure, without assuming existence of a maximizing set.

For that interval the loss from $Q\mathcal J+V_0/48$ is
$C(\tau-u)^2+D\tau^2(1-\tau)^2$. The first term is the missed triangle.
The norm loss before scaling equals the integral of $s(1-t/b_0)$ over
$0\le s\le\tau b_0\le t\le b_0$, giving the second term.
The second derivative of $\tau^2(1-\tau)^2$ is at least $-1$.
Use its tangent at $u$ less $(\tau-u)^2/2$, complete the square
and retain the larger of this lower bound and zero. This proves
\eqref{eq:saving}.

\paragraph{A bound using the mass of each sign error.}
\label{sec:forecasts}
Use local notation $B=b_0$, $w=d_c$ and $z=w/B$.
At $w=0$ the supremum term vanishes. For $w>0$ put
$D(t)=D_c(wt)$ on $[0,1]$, $d'=|D(1)-D(0)|$ and
$K_z(s,t)=\min(s,t)-zst$. Denote the integral operator by $K_z$
as well, and write $\|f\|_z^2=\langle f,K_z f\rangle$.
This quadratic form is nonnegative by the centered indicator
representation above. Upon replacing the centering by the integral
of a predictor $H(t)$ and using variance rate $R>0$, the supremum
in units of $Qw$ is
\[
 \sup_E\left\{\int_E D+V'\|\mathbf1_E-H\|_z^2\right\},
 \qquad V'=Qw^2/R .
\]
The set is rescaled to $[0,1]$. For the first interval prefix
$[0,v]$ (after reflection when applicable) take $z=1$ and $R=R_1^*$.
Let $Y_I=-D$ on $I=[0,v]$ and $Y_I=D$ on $I=[v,1]$. A second upper
bound in the same units is
\[
 \int_0^v D(t)\,dt+
 \sum_I\max_{0\le s\le |I|}
 \left(s\max_I Y_I+
 s^2\left[V'\max_{t\in I} t(1-t)-d'/2\right]\right).
\]
Indeed cross terms have nonpositive sign. For an error set of mass
$s$ on $I$, the quadratic contribution is at most $V's^2$ times
the maximum kernel diagonal on $I$. Its linear gain is at most the
integral of $Y_I$ over a length-$s$ interval next to the larger endpoint.
Both estimates apply also for a flat line. Test the endpoints and any
interior maximum of each quadratic. At corners the smaller of this
and the previous prefix bound applies to the same fixed predictor.

\paragraph{Using the second interval's own mean.}
For the second interval we now allow $H(t)$ to depend on $x_2$.
Its expectation cost needs a separate estimate. Work conditionally
on each first tail block, so the band and all lengths are fixed.
Let $A(s)=\int_0^s(c-x_2)$ in local physical time, $0\le s\le B$.
For every bounded nondecreasing $\phi$,
\[
 \E[A(s)\phi(x_2)]\ge0,\qquad
 \E[A(s)x_2]\le\frac{s}{B}\E\int_0^B(c-x_2)^2 .
\]
To see this, write $c_i$ for the successive cell averages in
the interval, $p_i$ for the cumulative length fraction through
cell $i$, and $\Delta_i=c_i-c_{i+1}$ up to the penultimate cell.
These differences and $c_{\rm last}$ are orthogonal in conditional
$L^2$ by nesting. Then
\[
 x_2=c_{\rm last}+\sum_i p_i\Delta_i,\qquad
 A(s)=B\sum_i K_1(s/B,p_i)\Delta_i .
\]
The ratios $K_1(s/B,p_i)/p_i$ are nonnegative and nonincreasing,
so summation by parts writes $A(s)$ as a nonnegative combination
of $\sum_{i\le j}p_i\Delta_i=x_2-Q_{j+1}x_2$. Their expected
products with $\phi(x_2)$ are nonnegative by conditioning.
For the second inequality use $K_1(s/B,p_i)\le(s/B)(1-p_i)$
and the identity
$\E\int_0^B(c-x_2)^2=B\sum_i p_i(1-p_i)\E\Delta_i^2$,
obtained by expanding the squares.

Write $\operatorname{clip}(t)=\min(1,\max(0,t))$. Use
\[
 H(t)=
 \begin{cases}
 \operatorname{clip}(H_0-L_0(x_2-1)),&0\le t\le v,\\
 \operatorname{clip}(H_1-L_1(x_2-1)),&v<t\le1.
 \end{cases}
\]
On the two pieces put $\lambda(t)=L_0,L_1$, respectively.
Then $H(t)+\lambda(t)x_2$ is nondecreasing in $x_2$.
The cost of replacing $\mathbf1_E$ by $\mathbf1_E-H$ in the
fluctuation integral before completing the square is
$-2Qw\,\E\int_0^1 H(t)A(wt)\,dt$, with the common factor $F_2$
omitted. By the two inequalities this is at most
\[
 Qwz\big(L_0v^2+L_1(1-v^2)\big)\E\int_0^B(c-x_2)^2 .
\]
Thus take $R=R_2^*-Qwz(L_0v^2+L_1(1-v^2))$, checked positive.
The following table gives the five parameters in hundredths.
Other bands keep their original second-interval rules.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Bands & $100v$ & $100H_0$ & $100L_0$ & $100H_1$ & $100L_1$\\
\midrule
51, 60--61 &48&37&45&32&65\\
62--64&45&59&45&37&83\\
65--69&35&77&27&37&105\\
70--74&39&92&12&39&108\\
75--80&38&100&0&38&110\\
81--93&43&100&0&39&108\\
94--117&48&100&0&40&100\\
118--123&52&100&0&45&100\\
\bottomrule
\end{tabular}
\end{center}
Split every $x_2$ box at the clipping breakpoints as well as the
earlier cuts. Within a resulting piece the predictor is affine in
$x_2$, so each set contributes an affine function plus a convex
quadratic. The supremum is convex on that piece. The following
bounds are used only at corners.

\paragraph{Two evaluations for a step predictor.}
First use $\|\mathbf1_E\|_z^2\le\int_E K_z\mathbf1$ by
nonnegativity of the kernel. The normalized supremum is at most
\[
 V'\|H\|_z^2+\int_0^1\pos{D+V'K_z(\mathbf1-2H)}.
\]
The function inside the positive part is quadratic on both pieces.
On a piece $[l,r']$ with midpoint $p$, add to its chord the positive
part of its excess over that chord at $p$. This dominates the quadratic
everywhere, since the difference is a multiple of $(t-l)(r'-t)$.
Integrate the resulting clipped line.

The second evaluation applies when $d'>V'(2-z)$. For increasing $D$,
complement $E$ and $H$ and negate $D$, adding back $\int_0^1D$
with the original sign. Thus assume $D$ decreases. For an interpolated
indicator $0\le f\le1$ the first variation density is
$D+2V'K_z(f-H)$. Its kernel term before scaling has derivative bounded in
absolute value by
\[
 \int_0^t zs\,ds+\int_t^1(1-zs)\,ds
 \le 1-z/2 ,
\]
where the left side is convex in $t$. Hence the density decreases
and the interpolation argument for \eqref{eq:saving} reduces the
supremum to prefixes $[0,s]$.
Put $\Psi(s)=\|\mathbf1_{[0,s]}-H\|_z^2$,
$u=\operatorname{clip}(D(0)/d')$ and $k=\min(1-z/2,1/(4z))$.
Then $\Psi'(s)=2(K_z(\mathbf1_{[0,s]}-H))(s)$ and
\[
 \Psi''(s)=2K_z(s,s)+2\int_0^1
  (\mathbf1_{\{t>s\}}-zt)(\mathbf1_{\{t\le s\}}-H(t))\,dt\le 2k .
\]
The integral has nonpositive integrand. The diagonal is bounded by
$1/(4z)$ for $z>0$, and also by $1-z/2$ by maximizing $s-zs^2$
on $[0,1]$. The linear integral loses at least $d'(s-u)^2/2$
from its maximum, including clipped endpoints. The second checker
may use the exact maximum diagonal $p(1-zp)$ with $p=\min(1,1/(2z))$
in place of $k$. This follows by differentiating the diagonal.
 Taylor's inequality
and completion of the square give the bound
\[
 \int_0^1\pos{D(t)}\,dt+V'\Psi(u)
   +\frac{(V'\Psi'(u))^2}{2(d'-2V'k)} .
\]
This display also holds with the original integral of the positive part
when the complement transformation was used, evaluating $\Psi$ and $u$
after transformation. All integrals are rational. In particular
$\langle\mathbf1_{[0,a]},K_z\mathbf1_{[0,b]}\rangle
 =a^2((3b-a)/6-zb^2/4)$ for $0\le a\le b\le1$.

\paragraph{Checking all triples.}
Set $U_*=Sy-x/2$. In this paragraph let $e$ be a uniform upper
bound for $e_*(y)$ on the closed band. The program takes $e=0$
if $u\le Y_0$, $e=E_1$ if $Y_0<u\le Y_1$ and $e=D_*$ otherwise.
The whole scalar function tested is
\begin{align*}
 \mathcal H(x_1,x_2,y)={}&\mathcal D+\mathcal B_1+\mathcal B_2+
 y\left[(m-1/2)\delta+\Pi(y)-S(d+ry)\right]\\
 &+(1-\omega_*)\mathcal U(x,U_*)+
    \omega_*\mathcal U(x,U_*+e/\omega_*)\\
 &+(X_c-q)(R_c/T_c)^2\pos{x-T_c}+\mathcal J_{\rm joint}\\
 &-\psi(y)(x-y)-\rho(x_1-x_2)+\nu(x_1-x_2)(x_2-y)\\
 &+\mathcal T(y,J)+\chi_s\left((1-r)(y-q)+\varepsilon_0-x/2-.20y\right).
\end{align*}
On active bands use $\Pi^\circ$ in place of $\Pi$ and
$\mathcal J_{\rm joint}=\ell_c\pos{S c_0 y-\mathcal C_1-\mathcal C_2}$.
This includes bands 19--39 with $\mathcal C_2=0$, as justified
on page~\pageref{sec:double-active}.
On high bands the signed suffix expression on page~\pageref{sec:exact-ramp} can replace this term. Each expression has its own
interpolation bound. Include the strengthened prefix on
page~\pageref{sec:price-prefix}, the integrated choices in
Section~\ref{sec:integrated}, the variable threshold on interval two
and the two choices of price where available. Use the smallest bound for
the entire box.
On all other bands use $\Pi$ and zero joint charge.
Here $\omega_*=D_*/H_*>0$. On each band use the certified constant
upper bound for $\Pi$. The last line is affine on each band, with
the selected security correction $\chi_s$ and the band value of
$\mathcal T$ held fixed.
Within each band and each fixed centering branch, $\mathcal H+\sum_i\Lambda_i z_i^2/2$ is convex in
each coordinate of $z=(x_1,x_2,y)$ separately, with
\begin{align*}
 \Lambda_1&=2rF_1 b_1+(F_1+F_2)b_1^2/2+\Delta_1,\\
 \Lambda_2&=2rF_2 b_2+(F_2^2/F_1+F_2)b_2^2/2+2\nu,\\
 \Lambda_3&=2rS+(S^2/2)(1/F_1+1/F_2).
\end{align*}
Here $\Delta_1=3F_1\ell_c b_1\min(b_1,h_c)/(2h_c)$ on the high
label and is zero elsewhere. This covers the extra curvature on
page~\pageref{sec:price-prefix} and in Section~\ref{sec:integrated},
including when an earlier option is used on the same box. The assertion is for each fixed option.
Indeed $\mathcal D$ is separately convex. For $x_1 CZ$ the only
coordinate that needs attention is $x_1$ itself. There $x_1$
and $Z$ are nonnegative, convex and nondecreasing, so their product
is convex. The supremum in \eqref{eq:sup} is convex. The added
cross term has second derivative $-2\nu$ in $x_2$ and zero in the
other coordinates. With the exact signed suffix, include its endpoint terms in the curvature argument as shown on page~\pageref{sec:exact-ramp}. The remaining joint cost uses the prefix allowance already included above. The tail
functions are convex by Section~\ref{sec:tailcut}. The earlier unrefined
fraction was also convex by the representation
$\pos{a}^2/(4b)=\sup_{t\ge0}(at-bt^2)$ for $b>0$ and
$0<\omega_*\le1$. The price term $-\psi(y)(x-y)$ has nonnegative
curvature in $y$. The negative endpoint squares on interval $i$ cost
at most $F_i(\partial e_i)^2/2$ in any coordinate since
$\eta+\zeta+\kappa=1$ and all three endpoints have the same slope.
With two switches use $\eta+\zeta+w_-+w_+=1$ and the same slope
for all four endpoints.
Their slope vectors are $(-b_1,b_2 F_2/F_1,S/F_1)$ and
$(-b_1,-b_2,S/F_2)$. Adding the costs of the remaining negative
quadratics gives the displayed bounds. Squared hinges have matching
first derivatives at zero.

On a closed box of widths $s_1,s_2,s_3$ it follows by successive
linear interpolation that
\[
 \sup\mathcal H\le\max_{\text{eight corners}}\mathcal H+
                    \tfrac18\sum_i\Lambda_i s_i^2.
\]
The error term bounds the chord excess of the three added quadratics.
The rational bound on \eqref{eq:sup}, including
\eqref{eq:saving} when applicable, is substituted \emph{only at corners}.
No convexity of that bound is assumed. The checker starts with $[q,L]^2$ times each closed band,
subdividing the $x_2$ coordinate as specified in
the centering arguments on pages~\pageref{sec:center},
\pageref{sec:forecasts} and \pageref{sec:joint-prediction}. It accepts
when this upper bound is at most $-10^{-6}$. Otherwise it bisects
the side maximizing $\Lambda_i s_i^2$, using the first in a tie,
and requires both closed children. An unresolved corner or a depth
limit fails the check.

The programs also check the elementary inequalities used in the proof,
including monotonicity of $\pos{-A}$ on the tail, the jump conditions
for $\psi+D_\delta$, the overlap identity, \eqref{eq:one-pair} and
$0\le\omega\le rS$. Their outputs and procedures are detailed in
Section~\ref{sec:audit}.
\subsection{Two fast hinges on the first two labels}
\label{sec:lowhinges}

On each of the two lower labels we use two hinges on each fast
interval. The interval may have its own breakpoints. This affects
the analysis only. For $i=1,2$ use the parameters
$(\kappa_i,Q_i,\epsilon_i,s_{-,i})$, suppressing the index $1$
in the table and in formulas referring to the first interval.
The two $\epsilon_i$ are local parameters independent of the trigger
guard. No ordering across the two intervals is required.
Within either interval drop its index and define
\[
 k_+=\kappa+\epsilon,\quad s_+=Q/\kappa,\quad J_-=k_+s_-,
 \quad J_+=Q,\qquad
 w_+=\frac{Q-J_-}{s_+-s_-},\quad w_-=k_+-w_+ .
\]
Use the gain and history conditions in \eqref{eq:head-check}
with $(\kappa,Q)$ and the original $E_0$. The additional tests include
\[
 \epsilon>0,\quad 0<s_-<s_+\le1,\quad s_-\le 1/2,\quad
 J_-\le q,\quad J_-<Q,\quad k_+\le B_V,\quad k_++\eta<1 .
\]
Both weights are positive since $k_+s_+>Q$, and
$\sum w_i=k_+$, $\sum w_i s_i=Q$, with $i$ running over $-,+$.
For $P=\pos A$ on either fast interval take
\[
 H_0(P,W)=P+(1-k_+)\pos W+\sum_iw_i\pos{W-s_iP}.
\]
At the switch $W=s_iP$ this is $P+s_iP-J_iP$.
For the signed correction replace $(1-k_+)\pos W$ in this
expression by
$\eta\pos W+\zeta\max(W,gE_0/\zeta)$ with
$\zeta=1-k_+-\eta$. The negative-correction proof of
Section~\ref{sec:high-price} applies with $k_+$ in place of $\kappa$,
since it uses the price at $W=0$ and both added hinges are
nonnegative.

Let $k_{\rm top}=\max_i k_{+,i}$, so that
$q<k_{\rm top}/r-1\le L$ by the tests. If
$\beta\ge k_{\rm top}$, take $\tau=\lambda=0$. For nonnegative
correction $\theta D$, the high-slope proof of
Section~\ref{sec:high-price} at the upper switch applies unchanged
because $\beta\ge\kappa$. At the lower switch the two cut vertices
give the desired bound directly by $\alpha\ge q\ge J_-$ and
$\beta s_-\ge J_-$. The zero switch and exterior slopes complete
this case.

\paragraph{A sharper price at either switch.}
Let $\beta<k_{\rm top}$ and use the same weight $\tau$ and multiplier
$\lambda$ on both fast intervals. On each interval require
\[
 0\le\tau\le s_-,\qquad
 \tau C_z\le s_+,\qquad \lambda\ge z\tau K^\prime .
\]
We give a single argument for $(s,J)=(s_i,J_i)$. The following estimate requires no inequality between $\beta$
and the local $k_+$. In this paragraph
put $t=1/z$, $T=1-\alpha$, $T'=\pos{T-qt}$,
$b=1-\tau$, $U=bP-\lambda$ and
\[
 Z(s)=\max\left\{0,\ \tau\alpha-sq,\
          \frac{r\pos{\tau(t^2+t)-s}^{\,2}}{4ts}\right\}.
\]
Thus $Z(s_+)=0$. At this switch we claim that
$P X_d-\lambda X+sP(Y_d-1)$ is bounded above by the maximum
$V_s$ of the following five quantities:
\begin{align*}
 &\tau P(1-qs),\qquad T'U+\tau P(1-qs),\qquad
 TU+\tau P(1-q),\\
 &(1-r)U-brsP+\tau P(1-q),\qquad
 U-b\beta sP+\tau(1-\alpha)P+PZ(s).
\end{align*}
In particular the fast price density is
\[
 -P+\max\{\tau P+\pos U,\ J_-P+V_{s_-},\ J_+P+V_{s_+}\}.
\]
This includes the switch at zero. The switch proof uses only the
slope bounds $0\le Y_d\le1$ on the remaining segments.

To verify the claim put $u=1-\widehat Y$,
$D=(1-r)(1+z)-Y-zX$, $d=\pos{X-(1-r)}$ and
$\nu=1/\varrho$ as in Section~\ref{sec:mix-price}.
The difference constraint gives $0\le u\le D$.
The common cut on the opposing column gives
\[
 \widehat X+s\widehat Y-s
 \le 1-q+\min\{q,-r(\nu-q)+\nu u\}-su
 \le 1-q+\min\{q,u\}-su .
\]
For the last step use $\nu\ge q$ when $u\le r$, and $\nu\le L$
when $r\le u\le q$. In the latter range
$-r(L-q)+Lu\le u$ by its value at $q$.

For $X\le T$, let $a=z(T-X)$, so $u\le a+1-Y$.
The opposing term beyond $1-q$ is at most
$(1-s)\min(q,a+1-Y)$. Its excess over
$(1-s)\min(q,a)$ multiplied by $\tau$ is covered by $bs(1-Y)$,
since $\tau\le s$. Hence it suffices to maximize
\[
 UX+\tau P(1-q+(1-s)\min(q,z(T-X)))
\]
at $0,T',T$. These three bounds are the first three entries,
using the larger constant $1-qs$ if necessary.

For $X\ge T$ we prove
\begin{equation}\label{eq:low-residual}
 \tau\big((t-q)d+\min\{q,-r(\nu-q)+\nu u\}\big)-bsD-\tau su
 \le (d/r)Z(s).
\end{equation}
If $u\ge r$, take $\nu=L$ in the minimum to upper bound it,
and $D=u$ in the subtraction. The resulting expression has
possible maxima at $u=r,q$, since it decreases beyond $q$.
At $u=r$ it is $\tau(t-q)d+\tau rq-sr$.
At $u=q$ it is $\tau(t-q)d+\tau q-sq$.
Both are affine in $d$, nonpositive at $d=0$ and at most
$Z(s)$ at $d=r$, using
$q+r(t-q)=\alpha$ and $r(\tau t-s)\le Z(s)$.
The latter inequality follows also from the maximization below
at $D=d=r$. For $u\le r$ and $\nu\ge t$ replace $\nu$ by $t$,
use $D\ge u$ and test $u=0,r$. The former gives at most zero
and the latter gives the same first bound.

For $u\le r$ and $\nu\le t$, the common cut on $j$ yields
$(t-\nu)d\le t\nu D$. Indeed when $X=1-r+d$, it gives
$Y\le1-r-d/\nu$ while $Y=1-r-zd-D$. The parenthesis in
\eqref{eq:low-residual} is at most
$(t-\nu)d+\nu u$, by $d\le r$ and $\nu\ge q$.
If $\nu\le s$ the whole expression is at most
$(\tau t\nu-bs)D\le0$. Here $\tau(1+t)\le1$ follows from
$\tau\le s_-\le1/2$ for $t\le1$ and
$\tau(t^2+t)\le s_+\le1$ for $t\ge1$.

It remains to treat $s\le\nu\le t$. For $D\le d$, increase
$u$ to $D$ in the bound since its net coefficient
$\tau(\nu-s)$ is nonnegative. The resulting subtraction is $-sD$.
The other term is at most
\[
 \tau((t-\nu)d+\nu D)
 \le \tau t(1+t)dD/(d+tD)
\]
by $\nu\ge td/(d+tD)$, interpreting zero by continuity.
For $D\ge d$ and $u\le d$, increase $u$ to $d$ and decrease $D$
to $d$ in the same bound, giving $(\tau t-s)d$.
For $d\le u\le r$ return to the original expression.
Replace $\nu$ in the minimum by $q$ and use $D\ge u$, giving
at most $\tau(td+q(u-d))-su\le(\tau t-s)d$.
In both cases with $D\ge d$ the bound is the value at $D=d$
in the following maximization.
\[
 \max_{D\ge0}
 \left\{\frac{\tau t(1+t)dD}{d+tD}-sD\right\}
 =\frac d t\pos{\sqrt{\tau(t^2+t)}-\sqrt s}^{\,2}
 \le \frac{d\pos{\tau(t^2+t)-s}^{\,2}}{4ts}.
\]
The equality follows by differentiation for $d>0$, and the
inequality by rationalizing the difference. For $d=0$ the value
is zero. This proves \eqref{eq:low-residual}.

Now $1-Y=z(X-T)+D$. Substitution of \eqref{eq:low-residual}
bounds the expression at the switch by
\[
 UX-bsPz(X-T)+\tau P(1-q-(t-q)d)+(d/r)PZ(s).
\]
This is affine on each of $[T,1-r]$ and $[1-r,1]$.
At the three endpoints we obtain exactly the last three entries
of $V_s$, since $q+(t-q)r=\alpha$. This completes the price proof.
No condition $s\le t$ was used here.

\paragraph{Three tests for the comparison fee.}
Use the same tail bound as for a single comparison weight, including
the security shift. Let $\mathcal P(\tau)$ denote the resulting
integrated bill including $\lambda(T-\gamma r)$ and the fast
price above. At fixed $\lambda$ the bill is convex in $\tau$,
because $Z$ is convex, the fast price is a maximum of convex
functions and the tail contribution is a maximum of affine functions.
Put $K_1=(1+p_*)K_0$ with $p_*=17/50$. With $0\le\lambda\le3$
common to the three tests, require
\begin{align*}
 \mathcal P(t_0)&\le0,&zt_0 K_0&\le\lambda,\\
 \mathcal P(t_1)&\le C K_0p_*/(1+p_*),&zt_1 K_1&\le\lambda,\\
 \mathcal P(0)&\le C K_0(1+2p_*),
\end{align*}
where both $t_0$ and $t_1$ lie in
$[0,\min_j\{s_{-,j},s_{+,j}/C_z\}]$.
For $K^\prime\le K_0$ use $t_0$. In $[K_0,K_1]$ express
$1/K^\prime=(1-\xi)/K_0+\xi/K_1$ and take the same convex
combination of $t_0,t_1$. Then $z\tau K^\prime\le\lambda$,
and the bill is at most
$\xi C K_0p_*/(1+p_*)=C K_0(1-K_0/K^\prime)
\le C(K^\prime-K_0)$.
For $K^\prime\ge K_1$ take $\tau=t_1K_1/K^\prime$.
Using $\mathcal P(t_1)\le C(K_1-K_0)$, convexity bounds the bill by
\[
 C(K_1-K_0)+C K_1(1-K_1/K^\prime)\le C(K^\prime-K_0).
\]
This proves the same scalar payment $x_1 C\pos{K^\prime-K_0}$
with variance rate $r-C$ as before.

On each closed price interval $[l,u']$ covering
$[q,k_{\rm top}/r-1]$, use the upper endpoint for $T,T'$ and the
additive bill, and the lower endpoint for the tail rebate and
$\beta$. For $U<0$ the terms involving $T U,T'U$ in the fast
price are dominated by the first entry. In $Z$ take
$\alpha(l)$, $t^2+t$ at $z=l$ and $1/t=u'$ in the prefactor.
Choose $t_i\le\min(s_-,s_+/C_l,\lambda/(u'K_i))$.
The resulting upper envelope involves at most twelve affine
functions of $P$ on each fast interval. The programs integrate this
envelope exactly at rational proposals for $\lambda$ and accept
only by rational inequalities. Each fast interval contributes its own integral with its own
switches to a single bill. The three bill tests use a common
$\lambda$ and the smaller of the two bounds on each $t_i$.
The switch at $\beta=k_{\rm top}$ is
checked inclusively.

\paragraph{Scalar changes.}
Use the local parameters in every formula for a single fast interval,
including the weight multiplying the fluctuation bound.
In these bands $F_2\ge F_1$ (checked by \prog{code/proof/lowprice.py}; it holds in all 39 rows of the two labels) and the fast hinge length $d_c=b_0$
on both intervals. Use $\zeta=1-k_+-\eta$ and the associated
$t_0=E_0/\zeta$ in \eqref{eq:fast-b}. Replace just the last
square difference and the supremum there by
\[
 \frac F4\sum_i w_i
 \big(\pos{a_i'}^2-\pos{b_i'}^2\big)
 +F\sum_i \frac{s_iw_i}{Q}\mathcal L(a_i',b_i'),
 \qquad
 a_i'=o-s_i A_0/F,\quad b_i'=e-s_i(A_0-2b_0F)/F .
\]
Here $\mathcal L$ uses the original $Q$, the interval's variance
rate and default half-centering. Indeed assign fraction $s_iw_i/Q$
of the negative variance term to hinge $i$. These fractions add
to one. Differentiating the shifted squared hinge gives coefficient
$s_i w_i$ on the integrated positive part. Factoring out its
variance fraction therefore gives the original supremum with
coefficient $Q$. The coordinate curvature bounds remain valid
since $\eta+\zeta+w_-+w_+=1$ and shifting by a fixed multiple
of $P/F$ leaves all endpoint derivatives unchanged.
\paragraph{A continuous saving with two switches.}
\label{sec:double-active}
We extend Section~\ref{sec:joint-discount} to the second gain label
on its first fast interval only. Use this label as active in all
subsequent formulas with $\mathcal C_2=0$.
Its data are
\[
\begin{gathered}
 (V,\sigma_0)=(.016,.515),\qquad
 (K_c,w_0,w_1)=(.55,.0149,.015),\\
 (\ell_c,\lambda_c,c_0)=(.00165,.17,.32),\qquad
 (h_c,\varepsilon_c)=(.38,.005).
\end{gathered}
\]
On this label $\chi_s=0$ and $A\ge0$ on the tail. We can therefore
use the same discounted lag cost as for the intermediate label,
computed with the constants here. Verify the intermediate scalar
checks, including both grids of 128 cells, with the first interval's
$k_+\le K_c$. Retain the original second-interval rate and the
undiscounted fast history constants on both intervals.

We show \eqref{eq:discount-mesh} on interval one.
Write $w=1-Y_0$, $b=q+e/r$, $\theta=\Theta(e)$ and $D=X'-X_0$
as in its proof. The cases $E_d<0$ or $w\ge B_e$ use the bound
at zero with $k_+$ in place of $\kappa$, since the additional
positive parts are nonnegative. Suppose $E_d\ge0$ and $w\le B_e$.
For $\beta<k_{\rm top}$, the bound at the two switches just proved
controls $T+WY_d$ by $H_0+f$. The same is true from the two cut vertices
when $\beta\ge k_{\rm top}$ and $\alpha\ge Q$. Thus
the argument with $\theta b(B_e-w)$ applies with $k_+$ in place
of $\kappa$.

It remains to consider $\beta\ge k_{\rm top}$, $\alpha<Q$,
when $d$ is the column $j$. Let $G(u)$ be the continuous piecewise
affine function on $[0,\infty)$ joining $(0,0)$, $(s_-,J_-)$
and $(s_+,Q)$, constant thereafter. The slack is at least
\[
 (g-P)\theta D+
 P(1-X_0)+W(1-Y)-P G(W/P).
\]
For $P=0$ omit the last term.
At $W=s_-P$ we have
\[
 1-X_0+s_-(1-Y)\ \ge\ q+e-bw+s_-(1-\theta)w .
\]
The right side is at least $q\ge J_-$ at $w=0$ and at least
$s_-B_V$ at $w=B_e$. At $W=s_+P$ the two lines in
Section~\ref{sec:high-price} yield the corresponding affine lower
bound reaching $Q$ at zero and at least $s_+B_V$ at $B_e$.
Hence at both switches the last three terms contribute at least
$W(B_V-k_+)w/B_e$, using also $\kappa\le k_+$. This is true
at $W=0$ and between the switches by affinity. Beyond $s_+P$ use
$1-Y\ge(1-\theta)w\ge B_V w/B_e$, also covering $P=0$.
Adding the first term gives
\[
 (g-P)\theta(q+e)(1-w/B_e)+W(B_V-k_+)w/B_e .
\]
The endpoint checks from Section~\ref{sec:joint-discount} now
give the required saving.

Transfer the saving with the same lag indicator and apply the
first-interval variance estimate there. The joint predictor for
the two switches uses the remaining rate $R_1^*=r-C-\varepsilon_c$.
As before, the scalar charge $\ell_c\pos{S c_0 y-\mathcal C_1}$
is separately convex. The label is disjoint from the two original
active labels, so the same exceptional event and transfer bounds
suffice.
\paragraph{Joint prediction on the first interval.}
\label{sec:joint-prediction}
We refine the first interval in bands 1--64. Bands 1--39 use the
two lower labels, bands 40--50 the intermediate label and bands
51--64 the high label.
Instead of dividing the variance rate between the two hinges, keep
the common fluctuation.  The same argument works with one hinge by
assigning the lower hinge zero weight.  In this paragraph let
$h=b_1$, $F=F_1$, $s_+=Q/\kappa$, $\lambda=s_- w_-/Q$,
$D_i(t)=(1-t)a_i'+t b_i'$ on $0\le t\le1$,
and $V_*=Qh^2/R_1^*$.  With one hinge put $s_-=\lambda=0$.
Let $E_i$ be the positivity set of the actual shifted hinge argument
$D_i(t)-2\int_0^{ht}(c-x_1)$, and set
\[
 X=\lambda\mathbf1_{E_-}+(1-\lambda)\mathbf1_{E_+}.
\]
The inequality $s_-\le s_+$ and $1-2ht\ge0$ give $E_+\subseteq E_-$.
Use any bounded predictor $H(t)$ determined by $x_2,y,J$.
As in Section~\ref{sec:center}, conditional expectation permits
centering by the integral of $H$ with no change in expectation.
Reversing the two integrations for the weighted sum and completing
the square just once gives the following bound in place of the
supremum term or terms, including $F$.  After dividing by $FQh$ the
bound is
\begin{align*}
 &\int_0^1\big\{\lambda\mathbf1_{E_-}D_-+
              (1-\lambda)\mathbf1_{E_+}D_+\big\}\,dt\\
 &\quad+V_*\int_0^1\int_0^1(\min(s,t)-st)
               (X(s)-H(s))(X(t)-H(t))\,ds\,dt .
\end{align*}
Here the scaling follows by changing both integration variables
to $[0,1]$ and using $K(hs,ht)=h(\min(s,t)-st)$.
Since the kernel is nonnegative, $2ab\le a^2+b^2$ bounds the second
line by $\int_0^1 V_* t(1-t)(X-H)^2/2\,dt$.

Divide $[0,1]$ into eight equal subintervals on bands 1--39
and four on bands 40--64. Use a constant
$H$ on each.  On a subinterval with midpoint $z$, set
$W(t)=V_*(z^2+(1-2z)t)/2$.  This dominates the quadratic weight
because the difference is $V_*(t-z)^2/2$.
The integrand, with $W$ in the variance term, is bounded by
\begin{align*}
 &\lambda D_-+(\lambda-H)^2W\\
 &\qquad+\lambda\pos{(2H-\lambda)W-D_-}
         +(1-\lambda)\pos{D_++(1+\lambda-2H)W}.
\end{align*}
The first line is its value when only $E_-$ is active.  The last
line adds the positive parts of the changes to neither or both
active, so all cases are covered.  Each integral is an affine
integral or a clipped line evaluated exactly.  With the branch fixed,
the bound is convex in the three means.  Endpoint squares are unchanged.

For reproducibility split the $x_2$ domain at multiples of $1/16$.
In the branch $[j/16,(j+1)/16]$ use
$w=\min((2j+1)/32,65/32)$ and evaluate
$\widehat D_i=D_i(z)$ with $x_1=x_2=w$ and $y$ the midpoint of
the current closed band. On bands 40--64 multiply both
$\widehat D_i$ by $.35$ at this step only. Writing $[v]_a=\min(a,\max(0,v))$ and
$T=V_* z(1-z)$, set
\[
 H=\lambda+
    \left[\frac{1-\lambda}{2}+\frac{\widehat D_+}{T}\right]_{1-\lambda}
       -\left[\frac{\lambda}{2}-\frac{\widehat D_-}{T}\right]_\lambda .
\]
Check both adjacent formulas at a join. Consecutive branches with
identical predictors may be merged.

\subsection{Conclusion of the proof}\label{app:conclusion}
Use the final fast bounds for each label in \eqref{eq:bulk}. At
active lags retain the subtraction of Section~\ref{sec:joint-discount}
before passing to that inequality, including its first-interval
extension on the second label on page~\pageref{sec:double-active}. Carry the matching payment through
the tail argument. Pay the first variance allowance once and bound
the remaining net charge by \eqref{eq:discount-final}, with the
optional suffix saving on the high label. Call the resulting
averaged expression before the scalar bounds $\E\mathcal G^\circ$.
These steps start from \eqref{eq:before}, so
$\E\mathcal G^\circ\ge-\mathcal E$ directly. On the two smaller
labels use the price of Section~\ref{sec:lowhinges}, its variance
split on the second interval and the joint predictor on the first.
On bands 40--64 use the one-hinge version of that predictor on the
first interval. This covers the intermediate label and the first
fourteen high bands. On the remaining bands use the indicated
centering rules.
The expectation estimates for the fast intervals, the payment
and the tail yield $\E\mathcal G^\circ\le\E\mathcal H$, taking
the smallest of the valid price and saving bounds on the high label.
Each combination is used over a whole box before minimization.
Both exact implementations certify, on every closed box, an option whose corner maximum plus curvature allowance is at most $-10^{-6}$; hence $\mathcal H\le-10^{-6}$ for the option chosen at each time. Therefore
\[
 -8\cdot10^{-9}<-\mathcal E\le\E\mathcal G^\circ
 \le\E\mathcal H\le-10^{-6},
\]
a contradiction. All averages are finite and all LPs exact.
This proves Theorem~\ref{thm:approx}, including ties and degeneracies.

\section{Tests, earlier failed attempts and obstructions}\label{app:tests}
This annex reports how the certificate was obtained, tests of the new estimates at single points, two earlier
failed attempts and two obstructions for fixed proof parameters. None of these results is used in the proof of
Theorem~\ref{thm:approx}; Section~\ref{sec:limits} states them in brief.

\subsection{How the certificate was obtained}
The certificate of the intermediate $0.18640$ calculation used 101 bands.
The present table has 128. The four labels occupy 18, 21, 11
and 78 bands respectively. The adjusted prices at the three gain
transitions are $.11045$, $.1071$ and $.104$. Within the second
label the price drops from $.11045$ to $.10965$ immediately to the
right of $.45$. At $.45$ both prices must be treated, so the
minimum used for the subsequent separation tests is $.10965$.

The numerical search fitted the fast weights, switch positions,
comparison costs and linear adjustments. On the first two labels
the first switch parameters can differ from those on the second
interval. We kept a common predictor on the intermediate label.
The largest gain presented two different difficulties. At smaller
values of $y$ the variation in the first switch matters. At larger
values the second interval frequently extends through $W=0$.
We refined the intervals around these transitions, especially for
$1.13<y\le1.25$. The refinement only increases the size of the
proof. The algorithm selects one of four gains.

In the search a price proposal could work on a finite sample and
fail between samples. Some proposals that worked in the numerical
fit were missing from the initial list used for rational verification.
We added explicit candidate ratios and refitted the failing rows.
Every accepted ratio must satisfy the price inequalities over a
closed interval. Neither the optimization routine nor a sampled
maximum is used to establish the bound.

\subsection{Testing the new estimates separately}\label{sec:separate-tests}
\paragraph{A switch on the first interval.}
Keep band 60 fixed and take
\[
 (x_1,x_2,y)=(17195144/15159231,\,1,\,889/1000).
\]
The table gives the floor of $10^9$ times the scalar before
interpolation, minimizing over both price options. It includes
the integrated second-interval weight in both columns.
\[
\begin{array}{lrr}
 x_2\text{ predictor cell} &\text{Previous five choices}&
 \text{With Section~\ref{sec:integrated}}\\ \hline
 {[15/16,1]}&61831&-45410\\
 {[1,17/16]}&77946&-29294
\end{array}
\]
The best new length at this point is $.065$ for either predictor.
Thus the point defeats the five older first-interval choices for
this particular row, even if ties are assigned the more favourable
predictor. The program \prog{code/proof/prefix_comparison.py} checks both cells.

\paragraph{A point where both changes matter.}
Keep all parameters and all choices of the first-interval estimate fixed as
in the new certificate. In the band with right endpoint $93/80$, evaluate
the scalar test before the interpolation allowance at
$(x_1,x_2,y)=(29/20,69/50,93/80)$. Its old signed correction used only
the tangent at $.060$ and the lower bound
$\min\{b_2x_2,b_2x_2-(o_2+10^{-12})/2\}$ for the signed mass.
The following are the floors of $10^9$ times the resulting scalar,
after minimizing over the available first-interval estimates.
\[
\begin{array}{lrr}
 &\text{One tangent}&\text{Four tangents}\\
\text{Former mass bound}&85788&2521\\
\text{Integrated mass}&17521&-33451
\end{array}
\]
Only the combined change passes at this point. The exact calculation is in \prog{code/proof/suffix_comparison.py}. This tests a fixed table and says
nothing about the optimum after retuning its parameters.
\subsection{Two earlier failed attempts}\label{sec:failed-attempts}
Both tests below refer to the $0.18673$ stage of this project. The file \prog{code/proof/prior73.txt} gives its exact rows. Use its common hinges
on the two intervals, $V=.001$, $\sigma_0=.835$, four predictor
cells and $\varepsilon_0=.0000014$ here.
For the initial fit of band 15 at $r=.1866$, use
\[
 (x_1,x_2,y)=(11498233/20237392,\,1/2,\,87/200).
\]
Take the predictor that approaches $x_2=1/2$ from below. The scalar
formula exceeds $2995\cdot10^{-9}$. Both formulas are checked at
a join. By continuity from this side, assigning the endpoint to
the other interval would still leave failing points. This led to
a refit. The file \prog{code/proof/failed_low.txt} preserves the original row and \prog{code/proof/reject_low.py} checks the failure.

For the second test use the final row 15 at this same point,
with its fitted coefficients held fixed. Recompute $q$, $d$, the
history constants and
\[
 Q=Q_2=\min\{q+V,q/(1-V/(\kappa\sigma_0))\}.
\]
Recompute the predictor too. A small direct program \prog{code/proof/stress.py} uses the trial value $e=.000502$ in the
maximization defining $E_0$. This rounds the history cost down.
The resulting number $J$ is a lower bound on the \emph{scalar
upper estimate} used in this fit. Indeed the only affected terms
are a positive multiple of $E_0$ and the integrated maxima involving
$E_0/\zeta$, all nondecreasing. At this point the positive tail
integrals and the charge at $x>1.38$ vanish. Exact calculations give
\[
\begin{array}{r|rrrrr}
r&.18673&.18660&.18650&.18600&.18599\\ \hline
\lfloor10^9 J\rfloor&-139153&-20888&70125&525705&534826
\end{array}
\]
A positive entry rules out the required uniform negativity of
that particular expression. A negative entry alone certifies
nothing. The witness is a triple of proof variables and is not a
game that forces large regret. For example, changing the security
payment changes this test.

\subsection{An obstruction for a range of coefficients}
Wu and Peng (2026, Section 10) give the analogous limitation for their active-column relaxation at $0.19$.
\label{sec:obstruction}
The $0.18673$ stage of this project used identical hinge parameters
on the two fast intervals in its first regime. In this subsection
use that restriction and its original security constants.
The numerical failure above suggests a more robust question.
Could different centering rules or better prices alone suffice
to reach $.186$? A constant input to the scalar test eliminates
all three adjustable linear and covariance terms. It also removes
the need to model fluctuations.

\begin{theorem}[Restricted to the scalar test]\label{thm:scalar-obstruction}
Use $\gamma=.2617$. At $y=.435$ suppose we use the first-label
two-hinge bound of Section~\ref{sec:lowhinges} and the security
subtraction of Section~\ref{sec:security} with $\ell=.20\chi$.
No admissible choice of the parameters below can certify
uniform nonpositivity for any $0<r\le .186$.
\[
\begin{gathered}
 .30\le b_1<.50,\qquad 0<F_1\le .91,\qquad F_1\le F_2\le .985,
 \qquad 0\le\chi\le .02,\\
 \kappa\le .482,\qquad k_+\le .547,\qquad s_-\le .308,
 \qquad 0<V\le .001 .
\end{gathered}
\]
The conclusion holds even if all nonnegative price and variance
charges are removed, keeping the deterministic hinge integrals.
It concerns this proof method only.
\end{theorem}

\begin{proof}
Write $a=.435$ and take $x_1=x_2=y=a$. This lies in the
tested domain since $r/(1-r)<a<1$. The terms with $\psi,\rho,\nu$
vanish. On each fast interval take $c=a$ in the deterministic
integral. This lower bounds the scalar estimate, since in the
supremum one may select the positivity sets of the unperturbed
lines. The added quadratic is nonnegative by its representation
as a squared norm, for any fixed predictor. The same conclusion
holds for the joint bound. Equivalently the centered linear
corrections vanish at zero fluctuation. We drop the nonnegative
price, tail integral, signed-history upper charges, security step
cost and $\chi\varepsilon_0$. For the fast terms $H_1\ge H_0$,
so $E_0$ need not be estimated.

For $P>0$ and $W\ge0$ write $u=W/P$, $t=k_+$, $s=s_-$,
$z=Q/\kappa$, and $w=(Q-ts)/(z-s)$. Then the fast envelope is
\[
 H_0=P+W-PG(u),\qquad
 G(u)=
 \begin{cases}
 tu&0\le u\le s,\\
 ts+w(u-s)&s\le u\le z,\\
 Q&u\ge z .
 \end{cases}
\]
For fixed $u$ the saving $G$ is nondecreasing in each of
$Q,t,\kappa,s$ separately. In the middle interval, increasing
$Q$ increases $w$ since $t\ge\kappa$, and increasing $\kappa$
also increases $w$. The derivatives in $t$ and $s$ are
$s(z-u)/(z-s)$ and $(t-w)(z-u)/(z-s)$ respectively.
The formulas agree at joins. By \eqref{eq:head-check}, $Q\le q+V$. Raise $Q$ first to
$Q_* = .186/(1-.186)+.001$, then $t,\kappa,s$ in that order
to their displayed caps. These changes maintain $Q>ts$ and
$t\ge\kappa$, because $.547\cdot .308<Q_*$. The comparison is
algebraic and needs no price feasibility at the increased values.
The cases $P=0$ or $W<0$ follow directly. Henceforth $H_*$ denotes
this smaller envelope, unrelated to the rebate height.

Set $b=b_1$, $f=F_1$, $g=F_2$, $M=bf+(.5-b)g$ and $r_*=.186$.
Both negative terms involving $r$ have their minimum at $r_*$,
using $(1-r)(a-q)=(1-r)a-r$.
For the two intervals, define the four-tuples
$(h_i,F_i,P_i,W_i)$ by
\[
 (b,f,f,a(M+S)+\chi),\quad
 (.5-b,g,(1-b)g-bf,a((.5-2b)g+S)+\chi).
\]
At normalized position $v\in[0,1]$ write
$P_i(v)=P_i-2h_iF_i v$ and $W_i(v)=W_i-2a h_iF_i v$.
Both $P_i(v)$ are nonnegative by $g\ge f$. A lower bound for
the entire scalar estimate is now
\begin{align*}
 J={}&a\left((.5-\gamma)(.5-M)-(S+M)r_*(1+\gamma+a)\right)\\
 &+\chi((1-r_*)a-r_*-.7a)
   +a\sum_{i=1}^2 h_i\int_0^1 H_*(P_i(v),W_i(v))\,dv .
\end{align*}
Here $M<.5$ since both fast weights are less than one.

For each positive part retain its argument on a fixed interval
and use zero elsewhere. Both are lower bounds. The intervals in
normalized position $v$ are
\[
\begin{array}{c|ccc}
 & [W]_+ & [W-sP]_+ & [W-zP]_+\\ \hline
 1 &[0,1]&[0,1]&[.925,1]\\
 2 &[0,.963]&[0,.735]&\varnothing
\end{array}
\]
For instance, retaining $W_i(v)-sP_i(v)$ on $[l,u]$ gives
$(u-l)(W_i-sP_i)-h_iF_i(a-s)(u^2-l^2)$ before its weight.
The resulting integrated minorant is affine in $(f,g,\chi)$
and quadratic or lower in $b$. It therefore suffices to take
$\chi\in\{0,.02\}$ and the four vertices
\[
 (0,0),\quad(0,.985),\quad(.91,.91),\quad(.91,.985).
\]
Write $l,m,h$ for the minorant at $b=.30,.40,.50$ respectively.
Its quadratic Bernstein coefficients on the entire split interval
are $l,2m-(l+h)/2,h$. The following are those coefficients multiplied
by $10^9$ and rounded down. The polynomial is a convex combination
of its coefficients.
\[
\begin{array}{rrr|rrr}
 f&g&\chi & 10^9 l& 10^9(2m-(l+h)/2)&10^9 h\\ \hline
0&0&0&16344415&17143553&17942691\\
0&0&.02&16344456&17224293&18104131\\
0&.985&0&11176950&14806412&17942691\\
0&.985&.02&11176990&14887152&18104131\\
.91&.91&0&407611&445261&486781\\
.91&.91&.02&407652&526001&648221\\
.91&.985&0&14150&267306&486781\\
.91&.985&.02&14190&348046&648221
\end{array}
\]
The first checker evaluates all entries as rationals in
\prog{code/proof/obstruction.py}. The second checker, \prog{code/proof/obstruction_alt.py},
integrates the selected lines by trapezoids and minimizes each
quadratic at its endpoints and any interior minimum. Both calculations
give $J\ge 14150/10^9>0$.
\end{proof}

The split, weights, gain and breakpoint parameters listed in the
theorem include those of its row 15. At a different target $Q$ must
satisfy its own cap. To keep the same scalar test while crossing
$.186$ one must leave the range at $y=.435$ or change an assumption
of the estimate. The theorem imposes no lower bound on
$\varepsilon_{\rm poly}$.
\subsection{A diagonal obstruction for the new asymmetric fit}
\label{sec:diagonal}
\begin{theorem}[Restricted counterexample]\label{thm:diagonal}
Keep band 16's split, fast weights, first response parameters
$(V,\sigma_0)=(.012,.48)$, $\gamma$, and security charges.
On each interval allow $\kappa,k_+,s_-$ no larger than the
corresponding values of this row, subject to the two-switch conditions.
Allow any admissible $Q$, prices, covariance terms and predictors
in the same reduction. This class cannot prove uniform scalar
nonpositivity for $0<r\le .18605$.
\end{theorem}
\begin{proof}
Set $x_1=x_2=y=a=.44$. The three adjustable scalar terms vanish.
Take zero fluctuation as in the preceding proof. The unperturbed
positive sets are available in either supremum, so this is a lower
bound for the scalar estimate. Put $r_*=.18605$, $q_*=r_* /(1-r_*)$.
Raise $Q$ to $q_*+V$ on both intervals, then raise $k_+,\kappa,s_-$
in that order to their respective band-16 values. The preceding
monotonicity argument applies on each interval since
$k_+s_-<q_*+V$ at these caps. This can only decrease $H_0$.
The added amount in $H_1$ is nonnegative everywhere and at least
$F E_*$ for $W<0$, where for $e=.0062$ we take
\[
 E_*=\frac{e(V-e)(r_*q_*+e)}{q_*\sigma_0 r_*(q_*+e)} .
\]
Indeed this trial value uses only the first summand of $N(e)$.
It is nonincreasing in $r$ because
$(rq+e)/(rq)=1+e/(rq)$ and $1/(q+e)$ both decrease.
It lower bounds the undiscounted tail cost per unit weight as well.

Write $L_i=b_i$, $F=F_i$, $P_i(t)=A_i-2Ft$,
$W_i(t)=F o_i-2Fat$ using the shifted starts in
Section~\ref{sec:boost-heads}. Both $P_i$ stay nonnegative.
With $d_*=r_*(1+\gamma)$, $\delta=\pos{.5-b_1F_1-b_2F_2}$,
$\chi=.000625$ and the capped envelopes just defined,
a lower bound on the scalar test is
\begin{align*}
 &a\sum_i\left\{\int_0^{L_i}
 [H_{0,i}(P_i,W_i)+F_i E_*\mathbf 1_{\{W_i<0\}}]\,dt
       -F_i L_i(d_*+r_*a)\right\}\\
 &+a[(m-.5)\delta+S(E_*-d_*-r_*a)]
   +.000028+\chi\big((1-r_*)a-r_*+.0005-.7a\big).
\end{align*}
Here we drop nonnegative fees and tail positive parts.
The displayed negative terms are most adverse at $r_*$.
The program \prog{code/proof/diag.py} integrates once by clipped lines
and once by splitting at every switch and integrating the maximum
of the four affine pieces. The two exact values agree and the
result exceeds $13591/10^9$. Taking $r_*=.186$ instead yields
more than $48974/10^9$.
\end{proof}

Thus lowering the target further calls for a change, for example to
the split or the achievable hinge savings near $.44$. A useful next
test is to optimize these savings under the full price inequalities
on a narrow band around $.44$ before refitting other bands.
This calculation gives no positive lower bound for
$\varepsilon_{\rm poly}$.

\section{The running time and an exact-search test}\label{app:delay}
\subsection{A four-row test of the running time}\label{sec:delay}
The horizon of Section~\ref{sec:approx} may seem to be just an artifact of the estimate.
An example from an earlier unpublished stage of this project can be extended to the third test. For related delays see the six-by-five restart example of Wu and Peng (2026, Section 9.3) and the cycling example of hhaa0716 (2026). Here is a game that forces a large initial delay for the literal
algorithm, independently of all choices of optimal dual solutions.
\[
 R=\begin{pmatrix}2/5&2/5&2/5\\0&1&0\\0&0&1\\0&0&0\end{pmatrix},
 \qquad
 C=\begin{pmatrix}0&1&0\\0&0&1\\0&1&0\\0&0&0\end{pmatrix}.
\]
Column 1 forces the unique row security strategy $e_1$ with value
$2/5$, and row 4 makes the column security value zero. In the
transposed tests at columns $1,2,3$ take challenging columns $2,3,2$
respectively and slope $7/2$. Each unnormalized separating inequality
has minimum left side $1>(1+7/2)r$. For any slope $a\in[q,L]$,
a proposed witness distribution can be paired independently with a
mixture of the two endpoint weights having mean $a/(1+a)$. Thus
these inequalities are valid lower bounds for the actual tests.

At $e_1$ the first test has value at least $3/10$ by taking $u=e_2$
and $a=1$. Moving the query by total variation $\delta$ changes each
matrix entry, hence the value, by at most $2\delta$. For
$\delta\le1/1000$ the test still fails, and every maximizing witness
there earns at least $3/10-4\delta\ge37/125$ when evaluated back at
$e_1$. Writing $\omega=1/(1+a)$, the first two columns imply
\[
 37/125\le 1-\omega-(2/5)\omega u_2,
 \qquad 37/125\le(3/5)\omega u_2 .
\]
Elimination gives $u_2\ge(37/125)/(3/5-37/125)=37/38$.
The test at $e_2$ has value at least $1/3$ by taking $u'=e_3$ and
$b=2$. Consequently the second test at $u$ has value at least
$1/3-2/38>r$ as well.

Put $N_*=10^{37}-1$. At every $s<B^{N_*}$, independently of all
earlier responses, \eqref{eq:pred} has total variation from $e_1$ at most
\[
 h\sum_{i=1}^K\min\{1,s/B^i\}
 < h\left(N_*-1+\frac{B}{B-1}\right)<1/1000.
\]
The first $N_*-1$ summands use the bound one, and the rest form
a geometric upper bound. Throughout these rounds the first tail window has length
$B^{1+10^{40}/2}$, so $\widehat y\le q+5/B<\xi_1$. This forces the low
gain and $\theta\le .012/.48$, using $.012<rq$. The total variation
distance from $w_s$ to $e_2$ is at most $1/38+.012/.48$.
Consequently even the third LP has value at least
$1/3-2(1/38+.012/.48)>r$.
By induction none of the three tests succeeds in the
first $B^{N_*}$ rounds. This is a fixed delay of the specified
algorithm. It gives no asymptotic lower bound on other algorithms or
even on implementations that certify and skip runs of failures.

\subsection{A separate exact-search test}\label{sec:exact}
For arbitrary rational matrices $A,B$ take two nonempty candidate
sets $I,J$, without a size relation. Use probability vectors $x,y$
supported within them, auxiliary payoffs $u,v$, and impose
\[
 Ay\le u{\bf1},\quad (Ay)_i=u\ (i\in I),\qquad
 x^\top B\le v{\bf1}^\top,\quad (x^\top B)_j=v\ (j\in J).
\]
For exact supports maximize $\lambda\in[0,1]$ subject also to
$x_i,y_j\ge\lambda$ on the named actions. A feasible point of the
weak test already gives zero regrets, because each payoff average
equals its maximum. A positive optimum in the strengthened test is
equivalent to those exact supports. Every real equilibrium supplies a
pair with positive optimum, and rational LP recovers a rational witness
of polynomial bit size even on a positive-dimensional face.

Consider the algorithm testing all pairs by increasing $|I|+|J|$.
A binary mask for each set costs $m+n$ bits. Looping over all masks
for each size, counting bits and filtering costs at most
$O((m+n)^2 2^{m+n})$ elementary operations. The number of LPs is
at most $(2^m-1)(2^n-1)$. Each has $m+n+3$ variables, $O(m+n)$
constraints and bit length polynomial in the input length. Forming it,
solving it, comparing with zero and verifying the returned probabilities
and both regrets therefore costs polynomial bit time per candidate.
The algorithm terminates by finite-game Nash existence.

For $A=I_d,\ B={\bf1}{\bf1}^\top-I_d$, the row regret is
$\max_i y_i-x^\top y$ and the column regret is
$x^\top y-\min_i x_i$. If both vanish, $\max_i y_i\ge1/d\ge\min_i x_i$
forces equality throughout, hence both distributions are uniform.
Both the weak and strong tests must name all actions. Consequently
this order makes $(2^d-1)^2$ calls on an input of size $O(d^2)$.
This shows only that this enumeration order needs exponentially many calls on this family. In fact the uniform
answer in this family is immediate by inspection.

There is also no uniform positive probability threshold for inferring
exact supports. On $A=\operatorname{diag}(1,2^{-b})$, $B={\bf1}{\bf1}^\top-A$,
the unique equilibrium puts $1/(1+2^b)$ on the first action for
each player. This follows by equating the two diagonal contributions
on each side, since a pure row secures zero
and a pure column allows at least $2^{-b}$, while the common
value is $1/(1+2^b)$. At the pure
second-action pair the two regrets are zero and $2^{-b}$. Thus even
a much smaller fixed error would give no general support recovery.
The missing step is a polynomial-time construction of a successful
list or another polynomial-time exact search method. Conversely an
exact search algorithm could return just its own support pair.

\paragraph{A separate obstruction to literal iteration.}
We include a binary family from an earlier unpublished stage of this project. The property of Wang's specified map (Wang, 2026)
used here is the step cap from its Section 5, equations (5.7)--(5.10).
Write $b_*$ here for the chart bit bound, covering the denominators
of the chosen equilibrium representatives. The base includes one
player's whole strategy once both dimensions are at least five.
With $D$ base coordinates its projected increment has the form
$\Pi_P(p+d')-p$ with
\[
  4/C_*<2^{-2b_*},\qquad
  \|d'\|_\infty\le(4C_*2^{b_*}D)^{-1}.
\]
At zero scale the base stays fixed. Euclidean nonexpansiveness
and two norm comparisons give displacement in $\ell_1$ less than
$2^{-3b_*}/16$. This obstruction applies to any map meeting these
premises from a pure start.

Take $A_0=I_2$. Build $A_k$ with diagonal blocks $I_2,I_2,A_{k-1}$,
all ones one block ahead in cyclic order and all zeros one block
behind. Set $B_k={\bf1}{\bf1}^\top-A_k$. Assign a third to each
block with the local equalizing strategies, beginning with uniform
play on two actions. This is positive and equalizes at $1/2$ on
both sides. Every optimum equalizes against all actions by pairing
with that positive optimum. Averaging the equations with the local
equalizers gives $t_i/2+t_{i+1}=1/2$ for the three block masses
(reverse the indices for the opposite player). This forces all
three masses to be $1/3$. Induction gives uniqueness with smallest
mass $1/(2\cdot3^k)$ in dimension $n=4k+2$. Thus
$2^{b_*}\ge2\cdot3^k$.

Through $(2\cdot3^k)^3$ steps the base strategy remains within
$1/16$ in $\ell_1$ of the pure start. Each pure row has a zero
and each pure column has a one. Consequently
$\max_i(A_ky)_i-\min_j(x^\top A_k)_j\ge1/2-1/16$
in either orientation. This is the sum of the regrets. Hence the
larger is at least $7/32>1/n$ for $k\ge1$. This is superpolynomial
in the explicit binary matrix length. Even retaining entries of
size at least $2^{-b_*-1}$ fails through $2^{2b_*}$ steps, since
the total motion is then less than $2^{-b_*}/16$. The unique
equilibrium needs all actions. A full-support LP solves this family
immediately.

Iteration count matters separately from the cost of a single step.
For an affine/min/max circuit of bit size $s$ let $D_C$ be the
product of its literal denominators counted with occurrences.
Starting from a pure input, after $t$ rounds a common denominator
divides $D_C^t$. Process the affine gates in order, multiplying
the common denominator by each gate's literal denominators. Min
and max require no new ones. With a bounded profile at round
boundaries, the intermediate integer parts require at most
$O(s(s+\log s))$ bits per evaluation by bounding fan-in and
coefficient magnitudes. Thus $t$ explicit steps, exact regret
checks and support LPs cost $t\,\operatorname{poly}(L,s,ts)$
bit operations, where $L$ is the game length. Even a polynomial
compilation bound leaves the hitting time to prove. The example
does not constrain accelerated maps, access to an internal label
or other starting distributions.

\section{Dated sources and checks of earlier work}\label{app:sources}
The table records, for each related work, its dated public versions, what it states, and what was read or recomputed here. Versions of the same work are consolidated. Dates give the earliest public version listed and the versions used; November and December dates are in 2026. The table extends the audit of the $0.18875$ stage of this project and that of version~1.0.1 of this text; it was updated on 20 December 2026 for version~1.1.
\begingroup\small\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.15}
\begin{longtable}{>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.47\linewidth}}
\toprule
Work & Public versions & Result, and what was checked here\\
\midrule\endfirsthead
\toprule Work & Public versions & Result, and what was checked here\\\midrule\endhead
\bottomrule\endfoot
Chen and Deng, then Chen, Deng and Teng (2009) &
4 Dec 2005 ECCC, revised 20 Feb 2006. Combined 12 Apr 2007 v1, 2009 JACM &
Exact two-player search is PPAD-complete. The 2006 approximation work
concerns inverse-polynomial accuracy. Established result used as cited.\\
Rubinstein (2016) &
14 Jun 2016, v2 29 Aug 2016 &
Theorem 1.2 gives conditional quasipolynomial hardness for some
positive constant. See the hypothesis below.\\
Gao (2025) &
May 2025, volume 699. Earlier posting date unconfirmed &
Claims zero-error randomized polynomial time. Abstract reviewed,
full argument inaccessible. Even expected polynomial time with
randomness would not prove deterministic worst-case polynomial time.\\
Deligkas, Fasoulakis and Markakis (2022); Li and Li (2026) &
25 Apr 2022, v2 19 May. 4 Oct 2026, v1 &
Earlier general approximation lines, $1/3$ with slack and roughly
$0.30954$ with slack. Historical checks only.\\
Soleymani, Jaillet and Farina (2026) & Oct 2026, arXiv 2610.25524 v1 & $1-1/\sqrt2+\delta$ for symmetric games only. Abstract read; not a result for general games.\\
Gondauri (2026d) & Sep 2026, arXiv 2609.33471 v1 & $1/5$ for common-kernel games only. Abstract read; not a result for general games.\\
Cogentic (2026) &
25 Nov, commits \texttt{4a7bc8ab0bc7} and \texttt{49cfe083b61d} &
General $1/5$ with rational output. Second commit adds prior work.
PDF, LP, parameters and scalar bound inspected. The audit of the $0.18875$ stage also checked the scalar part.\\
Eriksson (2026) &
25 Nov, GitHub v1.0.0. AIRR v2 on 5 Dec &
Corrected scope covers the $1/2$ guarantee and algebraic closure for
$1/5$. No complete verification of the Cogentic algorithm inferred.\\
Gondauri (2026a) &
27 Nov v1, 28 Nov v2. RePEc 345088 &
Both target $124/625$. The v1 algorithmic implication assumes an
inherited reduction. The v2 consolidation supplies the argument.
Source replay and independent interval checks passed.\\
Gondauri (2026b, 2026c) &
28 Nov, both v1 &
Different structural hypotheses for $1/8$ and $1/6$. Full texts
consulted for scope, no replay of those algorithms.\\
Dual feedback, hhaa0716 (2026) &
27 Nov, $0.19835$ on 29 Nov, v1.2 on 4 Dec &
Earlier $0.198515$ then $3967/20000$ for general games. The
second LP uses reference weight $1/5$. History retains the first
response. Algorithm and proof statement inspected, no full replay. README of v1.2 read: it reports tests of mixtures of consecutive rounds as a practical repair, without a guarantee.\\
Atashbar (2026a) &
28 Nov \href{https://zenodo.org/records/24636374}{v1}, 14 Dec v1.4,
\href{https://github.com/tatashbar/lemke-howson-zero-sum-doubling/tree/6ca00406535b00c784d9bb5b2c10a34ef999c705}{19 Dec repository} &
Reports at least $2^k-3$ Lemke--Howson pivots in $2k$ by $2k$
zero-sum games across labels and tie rules. Restricted method,
unverified here.\\
Wang (2026) &
1 Dec v1 &
All-start convergence and polynomial cost per evaluation. The audit of the $0.18875$ stage challenged the extra fast-hitting premise for one step choice.
Full text read on arXiv.\\
Chen et al. (2026) &
7 Dec, arXiv 2612.12219 &
Approximate sparse correlated distributions with constant mixture size
at fixed accuracy. Independence would require a single product.
Abstract-level exclusion.\\
Kadlec (2026) &
9 Dec Zenodo 1.0.0, Hexagon 10 Dec v1 &
Two thresholds for a one-filter relaxation. Algebraic roots and bounds
independently checked.\\
Goel (2026) &
13 Dec \href{https://zenodo.org/records/25175115}{v1},
\href{https://hexagonmath.org/2612.01927v1}{Hexagon}, 17 Dec v2,
\href{https://github.com/david44hello/paper_one-negative-eigenvalue-strongly-polynomial-equilibria/tree/8661de29033d6b23b6baab6fc1b5933f9739a27b}{v3 dated 19 Dec} &
Reports a strongly polynomial result for rank-one bilinear games and
restricted hardness statements. Scope inspected, no verification of
the underlying strongly polynomial LP claim.\\
Wu and Peng (2026) &
18 Dec 06:07:54 UTC, v1.0.0 06:08:06 UTC, \href{https://doi.org/10.5281/zenodo.25370009}{Zenodo 25370009} &
General $969/5000$. Full analytic reduction read; finite witness checked by a program written for the repository of version~1.0.1; the saved output of the authors' program reports the same counts. Section 10 read: a limitation of their active-column relaxation at $0.19$. The closest result for general games by other authors among the works listed.
The present argument changes the stored response.\\
Ghosh, Goldberg and Hollender (2026) &
Dec, arXiv 2612.13114. First day and revision unconfirmed &
The RePEc abstract reports UPPAD-completeness under the unique
equilibrium promise and a parsimonious reduction. The arXiv
page could not be opened. This is a complexity classification.\\
Atashbar (2026b), version 1.0.1 of this text &
20 Dec, v1.0.1, \href{https://doi.org/10.5281/zenodo.25454046}{Zenodo 25454046}; first commit 07:59:01 UTC, DOI update 14:18:44 UTC &
$0.18825$. General additive guarantee. Conditional centering and a joint estimate for the long windows. Its proof and certificate are replaced by those of this version.\\
Earlier stages of this project & unpublished, 19--20 Dec & $0.19335$, $0.193$, $0.18975$, $0.1889$ and $0.18875$ before version~1.0.1 (the files of the $0.1889$ and $0.18875$ stages are kept in version~1.0.1); then $0.18780$, $0.18697$, $0.18673$ and the intermediate calculation at $0.18640$. A separate line at $0.18680$ and $0.18665$ used affine centering, signed weights and adaptive prices. No public date is asserted.\\
This version & 20 Dec, version 1.1 & $0.18630$. Integrated first interval, exact second-interval weight at zero and additional saving for two switches.\\
\end{longtable}
\endgroup

\paragraph{Versions used.} For Wu and Peng (2026) and for the dual-feedback work we used the main branches and the releases named in the references, with the commit and release information read on GitHub. The Wu--Peng Zenodo record 25370009 (version 1.0.0, MIT) was checked through the Zenodo API on 20 December. For Gondauri (2026a) the revision on Zenodo was used directly in the audit of the $0.18875$ stage; the RePEc abstract was read, but the EconStor and Zenodo files were not compared by checksum. On 20 December the GitHub interface returned the main branches of the Wu--Peng, Atashbar and dual-feedback
repositories, with latest commits \texttt{ca769579d467}, \texttt{e7a99db16892} and \texttt{6b4f21bde246}; in the
Atashbar repository the preceding commit \texttt{e01e76e05e54} describes an updated licence notice and attribution.
No claim depends on formal
verification of any earlier work. No Lean target was built.

\paragraph{The structured records.}
In Gondauri (2026b) the polytopes $X,Y$ are given by polynomial-size
rational extended formulations. All of $X\times Y$ must be safe for the
row player at error $e$ and a common column $b$ must be best on $X$.
Let $d$ be the minimum column regret there and
$K_x=\sum_i\max_{x\in X} x_i$, with $K_y$ analogous. Theorem 1 gives
$\max(e,d+2\eta)$ in time
$\exp(O(K_xK_y/\eta^2))\operatorname{poly}(\ell,\operatorname{bits}(\eta),1/\eta)$.
At $\eta=1/48$ the $1/8$ claim requires $e\le1/8$, $d\le1/12$,
and polynomial time follows for $K_xK_y=O(\log\ell)$.
For $1/6$ the corresponding budgets are $e\le1/6$ and $d\le1/8$.
A singleton Nash domain always exists but finding it would already
solve exact search. In Gondauri (2026c), Theorem 17 joins promised families
and cases with supplied or polynomially generated lists. Examples
include an equilibrium capped at a fixed multiple of uniform masses,
or a supplied logarithmic column set $J$ such that each column $C_j$
is dominated up to $\tau$ by some mixture on $J$. The latter uses
$\tau\le1/6$ or $\tau\le1/8$ for the respective guarantees. Neither
paper gives these constants universally.

\paragraph{Kadlec's quantifiers.}
For a fixed anchor $\gamma$, put $\beta=1-\gamma$, $q_s=s/(1-s)$,
$w=1-q_s$. For a cumulative filter $G$ of a probability density on
$[0,1]$ let $E=((1-\beta u)G)'$, $B=(u(1-G))'$. The relaxed test is
\[
 \int_0^1\max\{\pos E+w\beta c\pos B,\ w\pos E+\beta c\pos B\}\,du
 \le s(1+\gamma+c), \qquad c\in[q_s,1/q_s].
\]
The fixed version requires $\exists G\,\forall c$ and the more
permissive one $\forall c\,\exists G_c$, both after choosing the
anchor. The second formulation has a reported threshold near
$0.1962751785$ (Kadlec, 2026). Its slope is held constant across scales,
and it omits the joint active-column restriction and response mixture
used here. This threshold alone proves neither an algorithm at that
accuracy nor a lower bound for general algorithms.

\paragraph{Conditional lower bound.}
Rubinstein's Hypothesis 1 posits a $2^{\widetilde\Omega(s)}$ time
requirement for EndOfALine in the description size $s$ of the circuits.
Under that PPAD hypothesis, Theorem 1.2 of Rubinstein (2016) gives
\emph{some} absolute $\epsilon_0>0$ at which an approximate equilibrium
of $n$ by $n$ games requires time $n^{(\log n)^{1-o(1)}}$.
A solver guaranteeing any smaller error would also solve that task.
Thus conditionally $\varepsilon_{\rm poly}\ge\epsilon_0$, and equality
would mean nonattainment. The theorem supplies no sharp threshold
near the upper bounds in this paper.

\paragraph{Exact search.}
The PPAD-completeness result of Chen, Deng and Teng (2009) leaves deterministic
polynomial-time search logically possible. A method to list
polynomially many candidate pairs of best-response sets in
polynomial total time, guaranteed to contain a feasible pair,
would suffice by rational LP. Our fixed positive regret bound
does not provide such a method.

\paragraph{Witnesses near $0.18$.}
Version~1.0.1 of this text (Atashbar, 2026b, Section~7) describes games
where choosing arbitrary strict separating witnesses at targets
in $[.18,.180007]$ can delay success throughout that algorithm's
horizon, while near-maximizers succeed quickly. It also reports a
limit near $.18103682$ for reweighting a specified common bound.
We have not independently reproduced those particular tests in this
version. Neither statement gives a lower bound on general algorithms.
Our proof uses the failure inequalities but the algorithm specifies
optimal LP solutions. A sharper use of optimality is one direction
for closing the gap to $.18$.

\section{Full rational certificate}\label{app:bands}
This annex prints the 128 rows of \prog{code/proof/bands.txt}, taken from \prog{code/proof/table.tex}; the program
\prog{code/proof/display.py} checks that the two agree.
Each record contains four lines, with fields in Table~\ref{tab:boost}
order. All numbers are exact. Gains change at rows 19, 40 and 51.
\paragraph{Bands 1--13.}
Line one gives $u,F_1,F_2,\kappa$. Line two gives $p,\rho,\nu,\omega,Q$.
\\Line three gives $K_0,C,V,b_1,\xi_{\max},s_M,C_2$. Line four gives $\kappa_2,Q_2$ and, through band 39, $\epsilon_2,s_{-,2}$.
\par\medskip
\begingroup\fontsize{8}{9.6}\selectfont
\begin{verbatim}
  1  .25  .750064347  .950323543  .580885837
     .0898845843888544169748  .03963895  .042011426  0  120243368259/502582561741
     .231325254  .018069001  .012  .306913739  .057030226  .319799437  0
     .673318778  627196441707/2637684948293  .092127919  .260648432
  2  .29  .762740655  .961857681  .563033
     .091308617847675721032  .038410437  .009610926  0  13277601/55417399
     .251224698  .014278142  .012  .30762596  .061693255  .317732414  0
     .672523862  626455977453/2634450832547  .090481102  .264323298
  3  .31  .780242534  .933042354  .566228882
     .09073075680782437112  .038968154  .002236424  0  527442203583/2201989706417
     .272945413  .012088344  .012  .32245348  .057191968  .321883467  0
     .647595261  1206469971243/5066057638757  .139190446  .226865269
  4  .33  .796175895  .94918065  .545582376
     .092855185930961257989  .040437713  0  0  127052495811/529497349189
     .291236998  .012216236  .012  .316493734  .055957547  .331563161  0
     .623647118  580927290417/2435595799583  .159351254  .223297611

  5  .35  .814944082  .932922879  .542991292
     .0931545074161008692814  .040511163  0  0  28099799361/117080420639
     .295823979  .01076078  .012  .330907686  .048209869  .344717372  0
     .595440608  34665807897/145052350853  .203476322  .19852897
  6  .36  .818594672  .940531214  .529298943
     .0942407926112025233074  .042654793  0  0  42873214383/178412195617
     .317820488  .010685594  .012  .313981191  .04521147  .355023587  0
     .592483176  137974519611/577201325389  .194777004  .204953241
  7  .37  .827204537  .952618475  .514906348
     .0956403428738803050718  .043997653  0  0  3475617849/14443362151
     .334493699  .011248108  .012  .306635383  .040989896  .369074854  0
     .595503463  369807650523/1547395559477  .183188683  .215391846
  8  .38  .834551387  .94514588  .513034339
     .0957147705713312466385  .044254502  0  0  318594324519/1323711805481
     .34455128  .010836696  .012  .311116085  .040918863  .369167777  0
     .594825349  369386541729/1545556288271  .187014543  .213370049

  9  .39  .843654035  .948417093  .50760867
     .0963867890092025440948  .043974656  0  0  94567495221/392698674779
     .35312597  .010666154  .012  .317127818  .04202845  .368998303  0
     .590137051  366475108671/1532840061329  .195577238  .208227532
 10  .4  .853815396  .954231753  .501828434
     .0972098635571307931662  .043532832  0  0  490161/2034250
     .362672687  .010581824  .012  .325411798  .042195036  .371124709  0
     .581874338  542015945847/2265643244153  .206804306  .202638911
 11  .41  .86065743  .956767059  .494760711
     .0979966725578583915273  .044705664  0  0  490161/2034250
     .371390625  .010544036  .012  .318829261  .039119804  .379458637  0
     .572951468  266852146221/1114670273779  .193197742  .210291904
 12  .417  .864584281  .954357723  .490246126
     .0983370121006849886212  .045832956  0  0  490161/2034250
     .380391478  .010347903  .012  .312004258  .037207037  .384894949  0
     .570010921  5130098289/21423931711  .190475498  .212478137
 13  .423  .868867886  .956213823  .486570893
     .0988009611371911972298  .046403503  0  0  490161/2034250
     .385941106  .010281715  .012  .309010762  .035485398  .39042213  0
     .560150116  28987768503/120958791497  .19070912  .21205477
\end{verbatim}
\endgroup
\paragraph{Bands 14--26.}
Line one gives $u,F_1,F_2,\kappa$. Line two gives $p,\rho,\nu,\omega,Q$.
\\Line three gives $K_0,C,V,b_1,\xi_{\max},s_M,C_2$. Line four gives $\kappa_2,Q_2$ and, through band 39, $\epsilon_2,s_{-,2}$.
\par\medskip
\begingroup\fontsize{8}{9.6}\selectfont
\begin{verbatim}
 14  .429  .871728502  .955558423  .483074579
     .0991126633551048944921  .047133472  0  0  490161/2034250
     .389943188  .01019774  .012  .302458953  .033574735  .396639935  0
     .553155109  114503107563/477510902437  .19216297  .211133408
 15  .435  .875502015  .955110635  .480861508
     .099381511680853275126  .04731888  0  0  490161/2034250
     .394221058  .009865763  .012  .301512869  .031657641  .401801589  0
     .545402686  169347534003/705752775997  .193183094  .210200884
 16  .44  .87850156  .953125176  .479006718
     .0995425535303537315328  .047741138  0  0  490161/2034250
     .400838405  .00964547  .012  .299295324  .030424598  .405830095  0
     .538751607  1003694243841/4180396826159  .195306866  .208425143
 17  .445  .88446252  .970969241  .467737296
     .100812497820252817645  .048447199  0  0  490161/2034250
     .412632617  .01020896  .012  .29971485  .032263544  .405370289  0
     .560744831  1044667620153/4359355689847  .194787444  .213844148

 18  .45  .889485844  .970003995  .466498454
     .1010326958541753883388  .048286907  0  0  490161/2034250
     .417199302  .010131832  .012  .304536164  .032080173  .406853662  0
     .557983972  86627011653/361407548347  .199670459  .21128861
 19  .45  .881418914  .970530399  .468356492
     .100407013757345534206  .047441732  0  0  249149/1017125
     .422011706  .009667718  .016  .307586588  .032432774  .412479433  0
     .553621712  21487442697/88583747303  .202705386  .211700327
 20  .454  .890132484  .97564938  .467471697
     .1003184162105735293408  .046625452  0  0  249149/1017125
     .42603151  .009590705  .016  .315536069  .040235815  .391566817  0
     .518816863  966555815769/3968812814231  .207192597  .198886953
 21  .458  .8932025  .976269299  .465596939
     .1005447984554593568459  .04655788  0  0  249149/1017125
     .429489632  .009558107  .016  .317137973  .040062488  .392977893  0
     .517176735  192700051461/791093418539  .20984009  .196341807

 22  .462  .895962533  .976590963  .463647234
     .100802721249975546464  .046927335  0  0  249149/1017125
     .432346091  .009552605  .016  .315299744  .039010972  .396230489  0
     .512425955  63643303611/261120666389  .205014141  .198412471
 23  .467  .898769854  .977032138  .460903281
     .1011076111758879089904  .047553584  0  0  249149/1017125
     .435319345  .00953243  .016  .311302868  .037608195  .401113052  0
     .508933677  948143440251/3888393329749  .205455373  .197772233
 24  .472  .902415888  .978560008  .458145184
     .101516944890061588324  .048243544  0  0  249149/1017125
     .438484456  .009607097  .016  .307436531  .03581264  .40571249  0
     .500599606  466308532989/1910289497011  .196288923  .206782746
 25  .478  .905682276  .980611348  .455344518
     .1019074986075181464016  .048791734  0  0  249149/1017125
     .441104458  .009198201  .016  .304237559  .034310886  .407295487  0
     .496618027  925199384301/3788180885699  .190527131  .214490401
 26  .484  .90869657  .981979999  .450456823
     .1023613723855542551572  .049885848  0  0  249149/1017125
     .44913442  .009540775  .016  .294417604  .031999035  .421592326  0
     .495021302  17078234919/69910895081  .201826594  .19969296
\end{verbatim}
\endgroup
\paragraph{Bands 27--39.}
Line one gives $u,F_1,F_2,\kappa$. Line two gives $p,\rho,\nu,\omega,Q$.
\\Line three gives $K_0,C,V,b_1,\xi_{\max},s_M,C_2$. Line four gives $\kappa_2,Q_2$ and, through band 39, $\epsilon_2,s_{-,2}$.
\par\medskip
\begingroup\fontsize{8}{9.6}\selectfont
\begin{verbatim}
 27  .49  .9124806  .983943388  .448070081
     .1027515903648293176476  .050327583  0  0  249149/1017125
     .451723398  .009205695  .016  .292741431  .032355431  .416207391  0
     .490063871  304329663891/1244949906109  .192231476  .210208928
 28  .497  .917987559  .998418448  .43830553
     .1038663055482623612539  .050963135  0  0  249149/1017125
     .468734597  .00958548  .016  .291926003  .030598211  .429068035  0
     .502941412  234244962639/959908567361  .206202529  .202765274
 29  .504  .924035069  1.001610812  .435784003
     .1043809782706464671612  .05110061  0  0  249149/1017125
     .47524371  .009541112  .016  .295405252  .030018817  .431792474  0
     .495889435  184768403481/756450466519  .202486204  .203601468
 30  .512  .931630093  1.005376266  .4328138
     .1049396922249726746082  .050626515  0  0  249149/1017125
     .482866678  .009510568  .016  .304482602  .030426158  .431212895  0
     .494607632  19196958717/78579631283  .20516798  .201871359

 31  .521  .938571879  1.006194474  .430132437
     .1054329435693815165935  .050579556  0  0  249149/1017125
     .488967882  .009494995  .016  .307495669  .030003646  .432848327  0
     .487654578  454250239407/1857622650593  .199908559  .204273674
 32  .53  .944997181  1.006632922  .427297002
     .1059482651102052684753  .051083131  0  0  249149/1017125
     .495053613  .009439264  .016  .305835349  .028320791  .440398909  0
     .475599052  249149/1017125  .195837579  .203148049
 33  .54  .953786494  1.009991128  .424153416
     .1066818073691780183502  .051274995  0  0  249149/1017125
     .50235287  .009403047  .016  .310495059  .027754204  .44403759  0
     .461157061  249149/1017125  .188703315  .201246394
 34  .55  .961701541  1.010989626  .421526777
     .107299394621169021106  .051607313  0  0  249149/1017125
     .508343919  .009358291  .016  .311614308  .026683565  .448076137  0
     .44569389  249149/1017125  .177096205  .205340866

 35  .56  .968569289  1.014295381  .418890667
     .1079519647763538487436  .05199956  0  0  249149/1017125
     .516064786  .008999643  .016  .312148049  .024476228  .45272159  0
     .430840384  249149/1017125  .150497252  .232760577
 36  .57  .975604489  1.015577262  .415581536
     .1085519545273869036134  .052582431  0  0  249149/1017125
     .524961417  .008929886  .016  .310122574  .023462948  .457571745  0
     .421869245  249149/1017125  .125116913  .258026048
 37  .59  .994372572  .997202897  .406086102
     .1065576842255722170675  .05444486  0  0  249149/1017125
     .552559763  .008818274  .016  .309935287  .021045437  .479786126  0
     .424679939  249149/1017125  .085460939  .294023922
 38  .61  .999999965  .999999978  .401095649
     .1070999964326063152274  .054720385  0  0  249149/1017125
     .604663226  .007917223  .016  .305398394  .018296655  .49516575  0
     .417008992  249149/1017125  .067663854  .325422529
 39  .63  .999999975  .999999985  .39518537
     .107099997651753343146  .056575436  .002440276  0  249149/1017125
     .674339503  .006810281  .016  .235416138  .017717455  .498997009  0
     .416593619  249149/1017125  .040141703  .394704867
\end{verbatim}
\endgroup
\paragraph{Bands 40--52.}
Line one gives $u,F_1,F_2,\kappa$. Line two gives $p,\rho,\nu,\omega,Q$.
\\Line three gives $K_0,C,V,b_1,\xi_{\max},s_M,C_2$. Line four gives $\kappa_2,Q_2$ and, through band 39, $\epsilon_2,s_{-,2}$.
\par\medskip
\begingroup\fontsize{8}{9.6}\selectfont
\begin{verbatim}
 40  .64  .973777381  .995516221  .41699
     .105077262710754822444  .056968433  .006443147  0  854537607/3122077393
     .586382796  .00785319  .045  .287333973  .55822167  .702101802  .007108103
     .396100016  445833/1627400
 41  .66  .981634878  .981891754  .414923742
     .1028254171198921554808  .058257766  .009508261  0  445833/1627400
     .648791629  .007438805  .045  .277477274  .566871664  .72309115  .006668628
     .399649235  445833/1627400
 42  .68  1.000457457562270736  .985147013562270736  .406314813
     .10319086581395  .059478724  .010564076  0  445833/1627400
     .671211667  .007914706  .045  .263287578  .514192482  .726582491  .004868306
     .394079951  445833/1627400
 43  .699  .9994178420454076  1.0004757220454076  .401959126
     .104  .057831059  .008079072  0  445833/1627400
     .774183772  .008712792  .045  .224846885  .502807798  .761939346  .005358083
     .401777323  445833/1627400

 44  .72  1.004659044848882314  .996044967848882314  .400182498
     .104  .057338388  .00934367  0  445833/1627400
     .81345554  .008304266  .045  .229567959  .617822829  .734484431  .00547961
     .400182498  445833/1627400
 45  .74  1.0145462709299556  .9881801509299556  .401312429
     .104  .056205893  .011478802  0  445833/1627400
     .844320411  .008551549  .045  .224148435  .656754172  .723730614  .005843097
     .391750876  445833/1627400
 46  .76  1.028396793585504376  .976066101585504376  .405422246
     .104  .055988473  .010445428  0  445833/1627400
     .854246272  .008485063  .045  .228679361  .663478265  .719946815  .006002307
     .374936122  445833/1627400
 47  .78  1.042434547978306484  .964395609978306484  .408732568
     .104  .055084432  .011301984  0  445833/1627400
     .865578843  .009544389  .045  .228119391  .482731604  .723879906  .006117828
     .361104217  445833/1627400

 48  .802  1.054704084225064582  .955153171225064582  .409945033
     .104  .053880143  .012207258  0  445833/1627400
     .87759644  .009031824  .045  .225245693  .708160985  .722954323  .006525532
     .353583199  445833/1627400
 49  .816  1.055916145  .950105849  .404232699
     .1039998915476554175192  .052619569  .008629601  0  445833/1627400
     .897893157  .008858505  .045  .235767419  .713379648  .658439609  .006466989
     .349300195  445833/1627400
 50  .823  1.060665826  .947475431  .402646953
     .103999993245223102456  .051677253  .008889801  0  445833/1627400
     .897145787  .007788981  .045  .232018416  .703335537  .647484854  .006267791
     .35048922  445833/1627400
 51  .8315  1.008167671863831172  .990875165863831172  .385239319
     .104  .056533832  .004884635  0  98931/325480
     .906984929  .005426215  .075  .263837819  .518336742  .686472775  .00542253744
     .372773773  98931/325480
 52  .84  1.023464646549786166  .979239565549786166  .385215103
     .10096184  .0572425  .003719827  0  98931/325480
     .923838037  .006076641  .075  .234713357  .505406691  .722223905  .00514324344
     .370946481  98931/325480
\end{verbatim}
\endgroup
\paragraph{Bands 53--65.}
Line one gives $u,F_1,F_2,\kappa$. Line two gives $p,\rho,\nu,\omega,Q$.
\\Line three gives $K_0,C,V,b_1,\xi_{\max},s_M,C_2$. Line four gives $\kappa_2,Q_2$ and, through band 39, $\epsilon_2,s_{-,2}$.
\par\medskip
\begingroup\fontsize{8}{9.6}\selectfont
\begin{verbatim}
 53  .84998  1.026607603395414316  .976598522395414316  .385035339
     .10096184  .056208359  .004226896  0  98931/325480
     .939710477  .005455845  .075  .233972282  .514217873  .712978967  .00485648304
     .369171442  98931/325480
 54  .854  1.02950107282387472  .97418530782387472  .385239798
     .10096184  .055751379  .003192398  0  94377779293131/310500055076869
     .948594219  .005763098  .075  .233339376  .555273858  .695305302  .00536101104
     .366395879  98931/325480
 55  .85998  1.031940746437391602  .972143487437391602  .385703814
     .10096184  .055330833  .0029607  0  94491456020883/310996559389117
     .945540567  .00564247  .075  .232924661  .521529598  .70225728  .00509002896
     .365419133  98931/325480
 56  .865  1.0352455456890215  .9692897156890215  .386468387
     .10096184  .055000229  .003419699  0  21039725456667/69292147633333
     .946960357  .005364978  .075  .232809475  .537518133  .69692953  .005460786
     .361761553  98931/325480

 57  .87  1.035774725138917938  .968106682138917938  .386026339
     .10096184  .054738015  .003149092  0  189140939293491/622683332276509
     .960571931  .005443538  .075  .235660117  .563036552  .689196868  .00515225568
     .361751416  98931/325480
 58  .87498  1.04063051681421426  .96510275481421426  .387765199
     .10096184  .054346316  .004109883  0  189992926788831/626404546581169
     .955026529  .005514245  .075  .231022635  .42097826  .702493046  .00534729552
     .358525617  98931/325480
 59  .88  1.037360461597012026  .966212598597012026  .385381784
     .10096184  .054222215  .003599153  0  7867713638529/25887665191471
     .963472326  .005269505  .075  .237444949  .558647971  .692433892  .0054401124
     .363356129  98931/325480
 60  .889  1.040099653684591336  .965360890684591336  .385761643
     .10096184  .053662067  .007437108  0  189011246459067/622116874630933
     .984735367  .005169682  .075  .231734564  .5712355  .689243471  .00546341424
     .362525863  98931/325480

 61  .898  1.06009515360576  .97235426360576  .3894235
     .10096184  .05450979  .00775811  0  381610885743/1259906724257
     .98905191  .00673646  .075  .243008  .57808543  .68598359  .00554872
     .36147223  98931/325480
 62  .907  1.060084899843330208  .975792958843330208  .387325327
     .10096184  .054624614  .008529999  0  189777403144863/625463206865137
     1.004326224  .005368682  .075  .240278256  .567672198  .678423655  .00553224528
     .369558978  98931/325480
 63  .916  1.0710228218851625  .9775509468851625  .388849023
     .10093054  .055174365  .006959389  0  190523966950287/628723963539713
     1.021469444  .005843041  .075  .252747434  .58164536  .663070603  .00569945616
     .365707037  98931/325480
 64  .925  1.078101858168327372  .977361572168327372  .388004611
     .099995311  .055500261  .007190069  0  190110231247059/626916895682941
     1.033325423  .005724099  .075  .260918099  .609798545  .659901337  .0058535676
     .367676613  98931/325480
 65  .934  1.0944958022773961  .9889672322773961  .388057894
     .0997  .055790804  .004562919  0  95068169132643/313515461477357
     1.051139259  .006251971  .075  .264538635  .42033823  .641603697  .00559585632
     .376070089  98931/325480
\end{verbatim}
\endgroup
\paragraph{Bands 66--78.}
Line one gives $u,F_1,F_2,\kappa$. Line two gives $p,\rho,\nu,\omega,Q$.
\\Line three gives $K_0,C,V,b_1,\xi_{\max},s_M,C_2$. Line four gives $\kappa_2,Q_2$ and, through band 39, $\epsilon_2,s_{-,2}$.
\par\medskip
\begingroup\fontsize{8}{9.6}\selectfont
\begin{verbatim}
 66  .943  1.097517054793181008  .985703947793181008  .387528591
     .099694444  .055124482  .006420839  0  8255521574073/27212965135927
     1.047520656  .006225445  .075  .264627528  .513100181  .646786981  .00577142424
     .376890386  98931/325480
 67  .952  1.104329355349936296  .990307903349936296  .385149408
     .099679827  .055558639  .006869884  0  98931/325480
     1.062734794  .005733913  .075  .267360201  .50874528  .640221241  .00437937264
     .379330147  98931/325480
 68  .961  1.11192863316739546  .99482347416739546  .385080555
     .099679827  .055568782  .006288065  0  98931/325480
     1.096399368  .009589581  .075  .26975253  .47261914  .612772385  .00600184872
     .383705668  98931/325480
 69  .97  1.122850080209628554  .996304053209628554  .385757291
     .099505251  .055391175  .007963944  0  63003038037993/207369187072007
     1.089787026  .007578041  .075  .271675249  .421416383  .586013477  .00551626416
     .382256831  98931/325480

 70  .98  1.13293386027203859  1.00055072527203859  .385186775
     .099505251  .056130918  .008681617  0  98931/325480
     1.094734551  .005721031  .075  .271624383  .389126407  .592705957  .00494819304
     .380226995  98931/325480
 71  .99  1.14844766574056  1.00491713574056  .387919567
     .099505251  .056221964  .0079775  0  190068562323423/626734898886577
     1.11965742  .00723158  .075  .264924  .33603389  .58117359  .00580752
     .37046546  98931/325480
 72  1  1.1696503351037  1.0181301051037  .389200265
     .099505251  .057170757  .00838471  0  4237690325373/13988347384627
     1.13898922  .00736187  .075  .268905  .43691984  .56809396  .00591598008
     .38014309  98931/325480
 73  1.01  1.17724875395086  1.02574584395086  .386282671
     .099481019  .058331805  .01003505  0  189266534027199/623231890702801
     1.16428678  .0070313  .075  .270627  .46289488  .58746359  .00456502008
     .38223705  98931/325480

 74  1.02  1.1913380148982  1.0254918348982  .388309149
     .099389242  .057903154  .01268062  0  190259445426381/627568616443619
     1.17183032  .00977562  .075  .274005  .46671573  .55756599  .00612999
     .3856104  236171427597/777241512403
 75  1.03  1.20372211979796  1.03578977979796  .389383863
     .099389242  .058769636  .00769576  0  8295044433489/27385588596511
     1.19262819  .00903569  .075  .285603  .46938332  .57397487  .00476188992
     .38526932  1573083528759/5175527401241
 76  1.04  1.21265013530824  1.03557184530824  .387500696
     .099389242  .057608365  .01717918  0  2636990673867/8692201416133
     1.1986836  .00878689  .075  .272172  .46660529  .5556416  .0045444
     .385151  98931/325480
 77  1.05  1.233243781826063348  1.047745268826063348  .389182224
     .099389242  .059093978  .01222321  0  11917951569441/39339814000559
     1.192457558  .008131757  .075  .271240102  .71337968  .575447274  .0047038512
     .38533548  4720060995003/15530121814997
 78  1.06  1.23901674696206  1.05320103696206  .389409551
     .099389242  .058487682  .00721581  0  21199845365991/69991501204009
     1.2170805  .0083017  .075  .277907  .46149877  .57774246  .00471618
     .38552296  2361178739853/7770076070147
\end{verbatim}
\endgroup
\paragraph{Bands 79--91.}
Line one gives $u,F_1,F_2,\kappa$. Line two gives $p,\rho,\nu,\omega,Q$.
\\Line three gives $K_0,C,V,b_1,\xi_{\max},s_M,C_2$. Line four gives $\kappa_2,Q_2$ and, through band 39, $\epsilon_2,s_{-,2}$.
\par\medskip
\begingroup\fontsize{8}{9.6}\selectfont
\begin{verbatim}
 79  1.07  1.250262462958  1.057553302958  .388360086
     .099389242  .059844102  .01273622  0  95142201488667/313838811601333
     1.23918252  .00914476  .075  .281225  .40215007  .5643076  .00465285
     .38532096  73748174004/242646015371
 80  1.08  1.269447898233363334  1.062038321233363334  .389852125
     .099389242  .059066998  .015912996  0  1528123646673/5046965063327
     1.22975555  .00816464  .075  .268627829  .47501104  .565990233  .00633174408
     .385333404  47200355656119/155300107473881
 81  1.09  1.284503457909571824  1.071598329909571824  .389856148
     .099389242  .059445995  .013618897  0  47754356744853/157719810565147
     1.253173517  .008764547  .075  .268243821  .434668894  .560823324  .00588816048
     .385339019  62934724600137/207070815389863
 82  1.1  1.301918154306118792  1.086294292306118792  .39
     .09938  .060854054  .00846701  0  19108791/63118709
     1.269017651  .008958548  .075  .271493242  .47837459  .584150806  .0045810792
     .385239699  98931/325480

 83  1.11  1.31306504069906846  1.08876577569906846  .39
     .09938  .060840942  .009665962  0  19108791/63118709
     1.279234655  .009042509  .075  .273968618  .456093708  .555024697  .00609227928
     .385239145  98931/325480
 84  1.12  1.324150853498691346  1.093750720498691346  .39
     .09938  .061243542  .009764754  0  19108791/63118709
     1.291204856  .009151529  .075  .274684619  .435262493  .553628194  .00586299072
     .385239613  98931/325480
 85  1.125  1.332265948186961984  1.096838916186961984  .39
     .09938  .061605529  .011068663  0  19108791/63118709
     1.294000213  .008509501  .075  .274597844  .410891205  .55584409  .00607757736
     .3852399  1887556085631/6210003284369
 86  1.13  1.338609978294509506  1.100172875294509506  .39
     .09938  .061614808  .011249468  0  19108791/63118709
     1.301190328  .008451919  .075  .274762449  .435695007  .555497932  .00595013616
     .385234518  98931/325480

 87  317/280  1.369087291365040128  1.113356907365040128  .39
     .09747528  .062978644  .015498007  0  19108791/63118709
     1.322270824  .009489053  .075  .261905104  .429993885  .551982395  .00577728024
     .385239712  98931/325480
 88  397/350  1.371876186046184426  1.114680145046184426  .39
     .097452164  .063081508  .015462133  0  19108791/63118709
     1.325397421  .009567866  .075  .261915507  .430362362  .551657555  .00574501992
     .385239711  98931/325480
 89  1591/1400  1.374665021731881218  1.116003322731881218  .39
     .097429048  .063184372  .015426259  0  19108791/63118709
     1.328524018  .00964668  .075  .261925909  .43073084  .551332715  .00571275936
     .385239711  98931/325480
 90  797/700  1.377453795914225232  1.117326438914225232  .39
     .097405932  .063287236  .015390385  0  19108791/63118709
     1.331650615  .009725494  .075  .261936312  .431099317  .551007874  .00568049904
     .38523971  98931/325480
 91  1597/1400  1.38024250863150198  1.11864949463150198  .39
     .097382817  .063390099  .015354511  0  19108791/63118709
     1.334777212  .009804307  .075  .261946715  .431467794  .550683034  .00564823872
     .38523971  98931/325480
\end{verbatim}
\endgroup
\paragraph{Bands 92--104.}
Line one gives $u,F_1,F_2,\kappa$. Line two gives $p,\rho,\nu,\omega,Q$.
\\Line three gives $K_0,C,V,b_1,\xi_{\max},s_M,C_2$. Line four gives $\kappa_2,Q_2$ and, through band 39, $\epsilon_2,s_{-,2}$.
\par\medskip
\begingroup\fontsize{8}{9.6}\selectfont
\begin{verbatim}
 92  8/7  1.383031161362062752  1.119972489362062752  .39
     .097359701  .063492963  .015318637  0  19108791/63118709
     1.337903809  .009883121  .075  .261957117  .431836272  .550358194  .00561597816
     .38523971  98931/325480
 93  1.145  1.38581975110441184  1.12129542210441184  .39
     .097336585  .063595827  .015282763  0  19108791/63118709
     1.341030406  .009961934  .075  .26196752  .432204749  .550033354  .00558371784
     .385239709  98931/325480
 94  1.146875  1.388617040954364182  1.122138027954364182  .39
     .097234018  .063672514  .013549786  0  19108791/63118709
     1.342485681  .009785339  .075  .261166993  .434644904  .551175671  .00565802832
     .385179309  98931/325480
 95  1.14875  1.390855087653287478  1.123198258653287478  .39
     .097222213  .063723494  .01393221  0  19108791/63118709
     1.345571438  .009821693  .075  .261251209  .434230893  .551024252  .0056371008
     .385187807  98931/325480

 96  1.150625  1.393092735573403312  1.124258091573403312  .39
     .097210409  .063774474  .014314635  0  19108791/63118709
     1.348657194  .009858046  .075  .261335426  .433816882  .550872832  .00561617328
     .385196306  98931/325480
 97  1.1525  1.39532998874252136  1.12531752874252136  .39
     .097198604  .063825454  .014697059  0  19108791/63118709
     1.351742951  .0098944  .075  .261419642  .433402871  .550721413  .00559524576
     .385204804  98931/325480
 98  1.154375  1.397566845147830384  1.126376569147830384  .39
     .0971868  .063876435  .015079483  0  19108791/63118709
     1.354828708  .009930753  .075  .261503858  .432988859  .550569994  .005574318
     .385213302  98931/325480
 99  1.15625  1.399803304789330384  1.127435212789330384  .39
     .097174995  .063927415  .015461907  0  19108791/63118709
     1.357914465  .009967107  .075  .261588074  .432574848  .550418575  .00555339048
     .3852218  98931/325480

100  1.158125  1.402039365643274126  1.128493458643274126  .39
     .097163191  .063978395  .015844332  0  19108791/63118709
     1.361000221  .01000346  .075  .261672291  .432160837  .550267155  .00553246296
     .385230299  98931/325480
101  1.16  1.404275031754968878  1.129551308754968878  .39
     .097154  .064029375  .016226756  0  19108791/63118709
     1.364085978  .010039814  .075  .261756507  .431746826  .550115736  .00551153544
     .385238797  98931/325480
102  1.1625  1.404849248780285944  1.129909357780285944  .39
     .097153091  .063926215  .014646856  0  19108791/63118709
     1.369575596  .010131219  .075  .263996908  .433659419  .551133197  .00564284688
     .385239915  37751123182527/124200072107473
103  1.165  1.407789284515471464  1.131331647515471464  .39
     .0971426  .06400861  .014971248  0  19108791/63118709
     1.37352943  .010190547  .075  .263961564  .432557647  .551233345  .00560584512
     .385239899  62918536024377/207000108765623
104  1.1675  1.410729535379466246  1.132754152379466246  .39
     .09713211  .064091005  .015295641  0  19108791/63118709
     1.377483262  .010249874  .075  .263926219  .431455876  .551333494  .0055688436
     .385239882  94377799871829/310500144958171
\end{verbatim}
\endgroup
\paragraph{Bands 105--117.}
Line one gives $u,F_1,F_2,\kappa$. Line two gives $p,\rho,\nu,\omega,Q$.
\\Line three gives $K_0,C,V,b_1,\xi_{\max},s_M,C_2$. Line four gives $\kappa_2,Q_2$ and, through band 39, $\epsilon_2,s_{-,2}$.
\par\medskip
\begingroup\fontsize{8}{9.6}\selectfont
\begin{verbatim}
105  1.17  1.413670001822390508  1.134176872822390508  .39
     .097121618  .0641734  .015620034  0  19108791/63118709
     1.381437096  .010309201  .075  .263890874  .430354105  .551433643  .00553184208
     .385239866  398218548321/1310127121679
106  1.1725  1.416610681933977056  1.135599807933977056  .39
     .097111128  .064255795  .015944426  0  19108791/63118709
     1.385390928  .010368529  .075  .263855528  .429252333  .551533791  .00549484032
     .38523985  3775111681293/12420004428707
107  1.175  1.41955157753772508  1.13702295753772508  .39
     .097100636  .06433819  .016268819  0  19108791/63118709
     1.389344762  .010427856  .075  .263820183  .428150562  .55163394  .0054578388
     .385239834  94377788112573/310500093597427
108  1.1775  1.422492686720402584  1.138446320720402584  .39
     .097090146  .064420585  .016593212  0  19108791/63118709
     1.393298594  .010487183  .075  .263784838  .427048791  .551734089  .00542083728
     .385239817  188755567895673/621000150814327

109  1.18  1.425434009910881344  1.139869897910881344  .39
     .097079654  .06450298  .016917604  0  19108791/63118709
     1.397252427  .010546511  .075  .263749494  .425947019  .551834237  .00538383552
     .385239801  188755560056169/621000116573831
110  1.185  1.432186497183448384  1.142748633183448384  .39
     .09680573  .064532647  .015699832  0  19108791/63118709
     1.401211374  .010217298  .075  .263598972  .48937633  .553292516  .00577232952
     .385207253  98931/325480
111  1.19  1.441436294552234568  1.147087562552234568  .39
     .096446795  .064915164  .015461057  0  19108791/63118709
     1.409815851  .010160157  .075  .262293113  .4878691  .556330756  .00576451464
     .38523888  98931/325480
112  1.195  1.44939813486461463  1.14996612786461463  .39
     .096130956  .065130645  .016616526  0  19108791/63118709
     1.421896285  .010673169  .075  .262018955  .478540335  .557020532  .0057295512
     .38523907  98931/325480

113  1.2  1.456544048218254906  1.153674449218254906  .39
     .095957302  .065261356  .016390562  0  19108791/63118709
     1.436128138  .011562366  .075  .260736253  .48937633  .560884114  .0053102628
     .38523924  98931/325480
114  1.205  1.461648277773760824  1.157053675773760824  .38986
     .095596511  .06539328  .015046095  0  9550965717/31544374283
     1.448041466  .011566165  .075  .262063594  .48229055  .605742901  .00397785288
     .385196289  98931/325480
115  1.21  1.4704885438465541  1.1609019068465541  .38986
     .095264875  .065703803  .014175665  0  9550965717/31544374283
     1.45176768  .01086363  .075  .26220035  .48229055  .606444742  .00408271536
     .385239528  98931/325480
116  1.215  1.478593594137828304  1.165121558137828304  .38986
     .09502992  .065863405  .013934212  0  9550965717/31544374283
     1.459990034  .010618348  .075  .261949718  .48229055  .607158998  .00422245728
     .385222433  98931/325480
117  1.22  1.48648414892248536  1.16959092992248536  .38985
     .09492203  .066052008  .012888714  0  3820288293/12617321707
     1.471180963  .011152923  .075  .26062428  .48229055  .609785668  .00399182424
     .385228733  98931/325480
\end{verbatim}
\endgroup
\paragraph{Bands 118--128.}
Line one gives $u,F_1,F_2,\kappa$. Line two gives $p,\rho,\nu,\omega,Q$.
\\Line three gives $K_0,C,V,b_1,\xi_{\max},s_M,C_2$. Line four gives $\kappa_2,Q_2$ and, through band 39, $\epsilon_2,s_{-,2}$.
\par\medskip
\begingroup\fontsize{8}{9.6}\selectfont
\begin{verbatim}
118  1.25  1.50733496429539085  1.18307413929539085  .387324862
     .092969474  .06783923  .016733261  0  94888587654639/312731105875361
     1.529886976  .010472179  .075  .261809751  .53921451  .599143207  .00391210056
     .385228443  98931/325480
119  1.28  1.550106038528018724  1.192023409528018724  .386150183
     .09050248  .069561633  .017412795  0  266106355857/876158034143
     1.564547509  .010685568  .075  .253443222  .53189487  .612903875  .00378702408
     .385239407  98931/325480
120  1.32  1.611985765389078992  1.213326553389078992  .39
     .08875204  .069312158  .020798343  0  19108791/63118709
     1.630042178  .011981962  .075  .245667842  .483454972  .608986356  .00532221024
     .369232641  98931/325480
121  1.38  1.721540080635259426  1.267185321635259426  .389844006
     .0844231  .07323652  .01859599  0  95505738887907/315426629002093
     1.718671096  .011358962  .075  .237050393  .51022295  .617409349  .00512625888
     .348818336  98931/325480

122  1.45  1.811347150614361846  1.313197779614361846  .386456102
     .08055022  .06857098  .01063329  0  10519528324491/34644613245509
     1.788993535  .010332396  .075  .235637887  .63504261  .627394225  .00451550352
     .341918468  98931/325480
123  1.55  1.93883922744488  1.37342151744488  .3671066
     .06763122  .07177671  .00504273  0  98931/325480
     2.00275545  .00871232  .075  .244036  .41999989  .565331  .0045986
     .3665066  98931/325480
124  1.7  2.009429089536707784  1.483261491536707784  .364990687
     .03994179  .091517312  .003901687  0  98931/325480
     2.317632244  .005169387  .075  .290491746  .43598268  .576683708  .00392661408
     .340007818  98931/325480
125  1.9  2.40419061  1.61281972  .3254702
     .01522503  .06505046  .00860262  0  98931/325480
     2.45928383  .009  .075  .2400681  0  0  0
     .3254702  98931/325480

126  2.2  2.55066573  1.55706322  .3168162
     0  .00520939  .02800114  0  98931/325480
     2.64974085  .009  .075  .253149  0  0  0
     .3168162  98931/325480
127  2.7  2.97999302  2.2105834  .3265016
     0  0  .0155  0  98931/325480
     3.30551318  .009  .075  .2499946  0  0  0
     .3265016  98931/325480
128  0  2.97999327  2.21058336  .3230341
     0  0  .0065  0  98931/325480
     4.06348729  .009  .075  .2499948  0  0  0
     .3230341  98931/325480
\end{verbatim}
\endgroup

\section{Licence notice for adapted material}\label{app:licence}
Parts of this paper follow or adapt text and formulas of Wu and Peng (2026), from the file \mbox{\prog{main.tex}} of their
repository at commit \texttt{ca769579d467}: \adaptedparts. \adaptedcredit, whose complete text, with the copyright
notice and the permission notice, is reproduced here. A copy of the notice is kept in
\prog{code/proof/LICENSE-Wu-Peng.txt}.
{\small
\begin{verbatim}
MIT License

Copyright (c) 2026 Peiwei Wu and Qian Peng

Permission is hereby granted, free of charge, to any person obtaining a copy
of this software and associated documentation files (the "Software"), to deal
in the Software without restriction, including without limitation the rights
to use, copy, modify, merge, publish, distribute, sublicense, and/or sell
copies of the Software, and to permit persons to whom the Software is
furnished to do so, subject to the following conditions:

The above copyright notice and this permission notice shall be included in all
copies or substantial portions of the Software.

THE SOFTWARE IS PROVIDED "AS IS", WITHOUT WARRANTY OF ANY KIND, EXPRESS OR
IMPLIED, INCLUDING BUT NOT LIMITED TO THE WARRANTIES OF MERCHANTABILITY,
FITNESS FOR A PARTICULAR PURPOSE AND NONINFRINGEMENT. IN NO EVENT SHALL THE
AUTHORS OR COPYRIGHT HOLDERS BE LIABLE FOR ANY CLAIM, DAMAGES OR OTHER
LIABILITY, WHETHER IN AN ACTION OF CONTRACT, TORT OR OTHERWISE, ARISING FROM,
OUT OF OR IN CONNECTION WITH THE SOFTWARE OR THE USE OR OTHER DEALINGS IN THE
SOFTWARE.
\end{verbatim}
}

\setcounter{section}{7}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\theequation}{\arabic{equation}}
\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems,
\mbox{Astra~6.3} (OpenAI) and \mbox{Claude Fable~5.2} (Anthropic), along with his own AI modeling tool,
Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under
the author's direction and step-by-step guidance. The author chose the problem, directed the work at each
stage, decided which results to pursue and set the standards of verification. Under that direction
the results, their proofs, the certificate, the programs and the first version of the text were obtained with
Astra; separate checks, made with \mbox{Claude Fable~5.2}, went through the proofs, reran the programs and
led to corrections. Before this version~1.1: the bound in the proof of Lemma~\ref{lem:proj} was corrected to $10\sqrt{K+1}/K$
(the constant $D_0$ is unchanged); the degree $e^T$ of the polynomial time bound was stated; an over-count of the
$h$-charges was marked; the meaning of $W$ with and without the security shift was stated consistently; what the
two programs certify on each box was stated exactly; the condition $F_2\ge F_1$, the form of the signed-tail
constant $b$ and the further price tests used by the programs were stated; the recorded and re-run counts of price
intervals were both reported; the credit to Wu and Peng (2026), Cogentic and the dual-feedback work was stated at
least as fully as in version~1.0.1; and citations of unpublished notes were replaced by descriptions of the earlier
stages.
The author has read the statements of the results and
followed the overall structure of the proofs, but has not checked every argument line by line. The
line-by-line verification was delegated to a second AI system, \mbox{Claude Fable~5.2}, which checked the
arguments in separate readings and corrected them where needed. The author is responsible for the content
and for any errors. The results have not yet been peer reviewed.\par}

{\setlength{\emergencystretch}{8em}

\textbf{Status of the results:} The list gives every numbered statement and every example of the paper.
\begin{itemize}
\item Theorem~\ref{thm:approx} (main result): computer-assisted. Annex~\ref{app:proofs} reduces a hypothetical
run of $T$ failed rounds to a scalar inequality in three means $(x_1,x_2,y)$ and proves that it suffices to show
$\mathcal H\le-10^{-6}$ on every closed piece of the domain, since the analytic error~\eqref{eq:err} is below
$8\cdot10^{-9}$. The finite certificate is the table of 128 rows with 18 or 20 exact rational fields in
\prog{code/proof/bands.txt}, printed in Annex~\ref{app:bands}; the programs subdivide the domain of each row into
closed boxes (34,854 in each full check) and test the bound on every box. Two programs check it in exact rational
arithmetic: \prog{code/proof/certify.py} (with \prog{newprice.py}, \prog{lowprice.py}, \prog{joint.py} and
\prog{forecast.py}) and \prog{code/proof/independent_sec.py} (with \prog{price_sec.py}, \prog{low_sec.py},
\prog{joint_sec.py} and \prog{forecast_sec.py}), written separately; floating point only proposes multipliers.
\prog{code/proof/collect.py} checks that each program returned exactly one successful record per band with the
required bound, and \prog{code/proof/display.py} checks that the table \prog{code/proof/table.tex} equals
\prog{code/proof/bands.txt}. Both programs rely on the same analytic reduction, so a replay checks the finite
inequalities conditional on that reduction. The proof in Annex~\ref{app:proofs} was followed step by step in two independent AI-assisted readings, one for
each half, which re-derived most steps and recomputed the constants, the error budget and several identities in
exact arithmetic; the proofs of some price inequalities (the twelve-line bound, the held residual and fold saving,
the double-switch rebate) were read once and not re-derived. A third independent AI-assisted reading matched the
price tests of the programs with the text and re-checked every accepted price interval of eight bands with a
separately written exact program. An independent AI-assisted re-run of the published programs on the published
data passed all 128 bands in both programs with the same boxes, depth and bound as the saved logs on every band;
the collector accepted it, and large changes to the data of band 61 made both programs fail, as they should. The
number of price intervals differed from the saved logs on bands 40 to 50 (Section~\ref{sec:audit}). The second
program transcribes the same formulas in separate code, so it is a separate computation, not a separate
derivation.
\item Lemma~\ref{lem:proj} (projection error): proved; it is Lemma 5 of Wu and Peng (2026) with the constant
adjusted. Re-derived in an independent AI-assisted reading, which corrected the constant in its proof.
\item Theorem~\ref{thm:scalar-obstruction} (restricted to the scalar test) and Theorem~\ref{thm:diagonal}
(restricted counterexample): proved; the lower bounds are exact rational computations by
\prog{code/proof/obstruction.py} and \prog{code/proof/obstruction_alt.py}, and by \prog{code/proof/diag.py}. They
concern this proof method with fixed parameters, not algorithms. The lower bounds were recomputed in exact rationals from the displayed formulas by separately written
programs in an independent AI-assisted reading, and by the published programs in the re-run; whether the
displayed formulas bound the certified scalar test was not derived again from the main proof.
\item The separate tests and the earlier failed attempts (Annexes~\ref{sec:separate-tests}
and~\ref{sec:failed-attempts}): exact computations at specified points by \prog{code/proof/prefix_comparison.py},
\prog{code/proof/suffix_comparison.py}, \prog{code/proof/reject_low.py} and \prog{code/proof/stress.py}. They test a
fixed table. The numbers were reproduced with the published programs in an independent AI-assisted reading and in the
re-run; the argument of the failed attempts beyond the program outputs was not checked.
\item The four-row game with a long delay (Annex~\ref{sec:delay}): proved for the specified algorithm;
\prog{code/proof/delay.py} checks the witnesses in exact arithmetic. Re-derived in an independent AI-assisted reading by exact computation.
\item The exact-search test and the obstruction to literal iteration (Annex~\ref{sec:exact}): proved for the stated
methods; the premises of the second are those of Wang (2026), Section 5. The two families were re-derived in an independent AI-assisted reading; the premises taken from Wang (2026)
were used as cited and not checked against that paper, and the bit-size paragraph was followed only.
\item Annex~\ref{app:sources}: dated records of other work, not results of this paper.
\end{itemize}
Four independent AI-assisted readings checked the new text: the first half of Annex~\ref{app:proofs}, its
second half, the price tests of the programs against the text, and the front matter, Annexes~\ref{app:tests}
to~\ref{app:bands} and the sources. An independent AI-assisted re-run checked the digests, ran the preliminary
checks (output equal to the saved log line for line), both verifiers on all 128 bands, the collector and the
reassembly of the table from saved proposals. None found a mathematical error; their corrections are listed above.
Not run: the optional fitting paths of \prog{code/search/} and the archive of the earlier $0.18640$ calculation,
which is not included. No part of the proof has been checked by a proof assistant, and the results have not yet
been peer reviewed.

\textbf{What remains open:} The general $0.18$ guarantee is open; the gap from $1863/10000$ to $0.18$ is
$63/10000$. The value of $\varepsilon_{\rm poly}$, the best constant attainable in polynomial time, is not
decided, nor whether that infimum is attained. Whether exact Nash equilibria of bimatrix games can be found in
deterministic polynomial time is not decided here.

\textbf{Limits:} Theorem~\ref{thm:approx} is computer-assisted: its proof ends in the 128-row certificate of
Annex~\ref{app:bands}, which is checked by programs that compare exact rationals, and the two verifiers share
the same analytic reduction. The reduction of the theorem to the finite certificate
(Annex~\ref{app:proofs}) was checked by reading, not by a program. The time bound is
theoretical: the number of rounds, the window lengths, the constant factor and the degree of the polynomial are
astronomically large fixed numbers, so the literal algorithm is not practical. The programs check the finite
inequalities of the proof; they do not run the algorithm on a game. The delay of Annex~\ref{sec:delay}
concerns the specified algorithm only. The obstructions of Annex~\ref{app:tests} concern specific proof methods
and coefficients, not all algorithms. No part of the proof has been checked by
a proof assistant, and the paper makes no claim of first publication.

{\sloppy\textbf{Programs and saved outputs:} The programs and data are in the folder \prog{code/} of
\url{https://github.com/tatashbar/beyond-019-toward-018-bimatrix-nash-approximation}. The command
\texttt{sh}~\prog{proof/check.sh}, run inside \prog{code/}, first runs \prog{proof/prelim} (the printed table, the
exact regrets, the delay example, the failed attempts, the obstructions, the comparisons of Annex~\ref{app:tests}
and the regression tests of the price, predictor and integral formulas) and then \prog{proof/runfast}, which runs
the two verifiers of the certificate with four workers each, with the parameters listed in \prog{proof/params}, and
the collector. It needs a POSIX shell and Python~3 with its standard library only. The saved worker outputs are in
\prog{code/proof/logs/}, with the per-band summaries \prog{code/proof/certify.log} and
\prog{code/proof/independent.log} and the auxiliary checks in \prog{code/proof/tests.log}; they were recorded with
CPython~3.12.16. The optional command \texttt{sh}~\prog{search/replay.sh} reassembles the 128 rows from saved
proposals; it certifies nothing. \prog{code/SHA256SUMS} lists the digests of the files.
\prog{THIRD_PARTY.md} names the files that come from other authors. Parts of this paper follow or adapt
text and formulas of Wu and Peng (2026): \adaptedparts. \adaptedcredit, which is reproduced in full in
Annex~\ref{app:licence}; the notice is also kept in \prog{code/proof/LICENSE-Wu-Peng.txt}.\par}

\textbf{Earlier work:} The algorithm and its proof build on public work. The security tests, the fixed-row
linear-programming test with its repair to $1/5$, and the averaging of failure inequalities over a history of
strategies are those of Cogentic (2026). The averaging method with transposed tests at each pure column, and
the decomposition into two groups of short windows and one group of long windows, are those of Wu and Peng
(2026). In Section~\ref{sec:approx} and Annex~\ref{app:proofs} the security test, the repair and the
fixed-row linear program are those of Cogentic (2026, Lemma 2.3); the transposed tests with their cut and
active-column inequalities, the reference trace, the aligned-projection estimate (Lemma~\ref{lem:proj}, their
Lemma 5), the monotonicity lemma for nested projections (their Lemma 7) and the interpolation argument, with their
proofs, are those of Wu and Peng (2026), restated in our notation; our conditional centering extends their
conditioning on coarser block projections (their Lemma 7 and Section 6.1). Related delay and cycling constructions
are the restart example of Wu and Peng (2026, Section 9.3) and Theorem 2 of hhaa0716 (2026). The dual-feedback
algorithm of hhaa0716 (2026) queries a second linear program at a first response, and
Gondauri (2026a) gives a revised scalar certificate and error budget. Exact rational linear programming is used
as in Gr\"otschel, Lov\'asz and Schrijver (1988). The proof also builds on earlier unpublished stages of this
project, listed in Section~\ref{sec:lit}: the stages with the constants $0.19335$, $0.193$ and $0.18975$; the
$0.1889$ stage, from which the deterministic shift on the long windows is taken, and the $0.18875$ stage, from
which the three-test algorithm, the security estimate and the auxiliary function $G_{c'}$ are taken (the programs,
data and logs of both are kept in version~1.0.1); version~1.0.1 of this text (Atashbar, 2026b), from which the
conditional centering and the charge of the security loss at the stored row are taken; and the stages with the
constants $0.18780$, $0.18697$, $0.18673$ and $0.18640$, whose text, algorithm and programs the present version
adapts. Section~\ref{sec:lit} and Annex~\ref{app:sources} record the other related work.

}

{\sloppy}

\end{document}